\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={A Kellerer-type theorem without marginal moments and Newtonian excess measures}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\title[Martingales without marginal moments]{A Kellerer-type theorem without marginal moments and Newtonian excess measures}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{21 December 2026}

\begin{document}
\begin{abstract}
We prove a Kellerer-type realization theorem in every separable real
Banach space, without marginal moments or the Radon--Nikodym property.
For an arbitrary family of laws on a compact time interval, a uniform
bound on the minimum finite-grid terminal displacement cost is
equivalent to a realization with norm-regulated paths whose
displacement from the initial state is a closed martingale.
The bound forces both one-sided marginal limits in extended $W_1$.
A single relative convex expectation detects every fixed discontinuity.
Within the class satisfying the uniform finite-grid bound, weak right continuity characterizes when the paths can be
chosen norm-c\`adl\`ag, with class-D displacement. The minimum equals
the supremum of the grid minima, also for lower-semicontinuous endpoint
costs dominating a positive multiple of the displacement norm up to a
constant. With weak right continuity any nested dense grid sequence
suffices.

A superlinear convex remainder of fixed expectation gives compactness
of conditionally centred couplings under a first-moment bound on
displacement, even when uniform integrability fails. We compute the
cost of simultaneous background cancellation in a planar example.

For every probability measure $\mu$ on $\mathbb R^d$, $d\ge2$,
the map $x\mapsto x-t(K_d*\mu)(x)$ sends Lebesgue measure to
$dx+t\nu_t[\mu]$, where $\nu_t[\mu]$ is a probability measure.
For $d\ge3$ we realize the whole family from $\mu$ by one
c\`adl\`ag process with purely discontinuous martingale displacement.
On $[s,t]$ the weak-$L^{d/(d-1)}$ bound for its maximum increment
has scale $t^{1/(d-1)}-s^{1/(d-1)}$ in the tail probability.
We determine its quadratic jump energy and prove sharp density
and Hardy--Littlewood--Sobolev bounds without marginal second
moments.

At a fixed time one coupling controls every convex displacement
cost by a dimension-dependent dilation of the point-source law
for $d\ge3$. For radial sources the factor is one in every
dimension $d\ge2$, with sharp power constants and time asymptotics.
For positive affine excess under compensated integrability we characterize compatibility
at time zero by the grid criterion and construct a strong Markov
trace on smooth injective positive-time intervals.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt

\vspace{-\baselineskip}
{\fontsize{9.2}{10.4}\selectfont\tableofcontents}

\section*{Table of results}
Here \(\beta=d/(d-1)\), \(s_d=|S^{d-1}|\), \(D=Y-X\) denotes a coupling increment, and \(C_{d,p}\) is the point-source moment constant in \eqref{eq:m:2.2}.
\renewcommand{\arraystretch}{1.14}
\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.263\textwidth}>{\raggedright\arraybackslash}p{.48\textwidth}>{\raggedleft\arraybackslash}p{.20\textwidth}@{}}
\toprule
\textbf{Hypotheses} & \textbf{Conclusion} & \textbf{Result and proof}\\
\midrule
\endfirsthead
\toprule
\textbf{Hypotheses} & \textbf{Conclusion} & \textbf{Result and proof}\\
\midrule
\endhead

Arbitrary Banach-valued laws on $[0,T]$ & A uniform grid bound gives norm-regulated paths and one-sided $W_1$ limits. One convex expectation detects every fixed jump. & \hyperref[th:regulated]{Theorem~\ref*{th:regulated}}\\
Weakly right-continuous Banach-valued marginals; uniformly bounded finite-grid terminal $L^1$ costs & One norm-c\`adl\`ag class-D displacement process; exact minimum cost equals the supremum of grid minima, with attainment & \hyperref[thirteenth:nt:finite-grid-L1]{Theorem~\ref*{thirteenth:nt:finite-grid-L1}}\\
Fixed probability laws on any separable Banach space; bounded $\mathbb E|Y-X|$ and conditional centring & Weak compactness without marginal moments or global displacement uniform integrability & \hyperref[thirteenth:nt:coupling-compactness]{Theorem~\ref*{thirteenth:nt:coupling-compactness}}\\
Lower-semicontinuous endpoint cost $c(x,y)\ge a|y-x|-b$, $a>0$ & Optimal cost equal to the supremum over grids, with attainment under the same marginal assumptions & \hyperref[thirteenth:nt:coercive-cost]{Corollary~\ref*{thirteenth:nt:coercive-cost}}\\
Three finite planar probability laws and one common added atom & Simultaneous cancellation raises the cost; positive Euclidean gap $(21-13\sqrt2)/180$ & \hyperref[thirteenth:nt:cancellation-counterexample]{Theorem~\ref*{thirteenth:nt:cancellation-counterexample}}\\

Positive affine excess over any Radon background; $\int\min(|V|^2,|V|)dm<\infty$ & Automatic initial probability $-\operatorname{div}(Vm)$; one purely discontinuous martingale realization on $(0,\infty)$ & \hyperref[tenth:nt:automatic-initial-law]{Lemma~\ref*{tenth:nt:automatic-initial-law}}; \hyperref[tenth:nt:orlicz-process]{Theorem~\ref*{tenth:nt:orlicz-process}}\\
The same family; $\int|V|\log(1+|V|)dm<\infty$ & One all-time displacement martingale, maximal $L^1$ and tail bounds from the exact reference budget, and integrable jump activity & \hyperref[tenth:nt:orlicz-process]{Theorem~\ref*{tenth:nt:orlicz-process}}\\
The base compensated condition and one marginal in $\mathcal P_1$ & One all-time c\`adl\`ag purely discontinuous martingale of class D, without logarithmic field integrability; all positive-time jump budgets remain valid & \hyperref[eleventh:nt:integrable-endpoint-process]{Theorem~\ref*{eleventh:nt:integrable-endpoint-process}}\\

Weakly continuous laws without marginal first moments & An Orlicz bound suffices. Uniform continuity of the two-time costs alone can fail to give a common realization & \hyperref[twelfth:nt:finite-grid]{Theorem~\ref*{twelfth:nt:finite-grid}}; \hyperref[twelfth:nt:pairwise-obstruction]{Proposition~\ref*{twelfth:nt:pairwise-obstruction}}\\
Positive affine probability excess and base compensated integrability alone & Positive matrix Fokker--Planck flux with finite weighted space-time mass through zero; exact obstruction to independently tagged affine counterexamples & \hyperref[twelfth:nt:matrix-flux]{Proposition~\ref*{twelfth:nt:matrix-flux}}; \hyperref[twelfth:nt:tagged-affine]{Proposition~\ref*{twelfth:nt:tagged-affine}}\\

An explicit weighted radial background with source $\delta_0$ & Positive affine excess at every time, divergent logarithmic field integral, and exact field/output tails $1/[R(\log R)^2]$; finite first moments and no higher moments & \hyperref[eleventh:nt:nonlog-example]{Proposition~\ref*{eleventh:nt:nonlog-example}}\\
Positive affine excess at two positive times over any Radon background; $\int\min(|V|^2,|V|)dm<\infty$ & A centred integrable coupling exists; every such coupling has quadratic cost $(t-s)\int\|BV\|^2dm$, including infinite values & \hyperref[tenth:nt:affine-quadratic]{Theorem~\ref*{tenth:nt:affine-quadratic}}\\
Bounded $C^2$ square-integrable field, $T\|DV\|_\infty<1$; positive probability excess on $[s,T]$, $s>0$ & Explicit time-inhomogeneous strong Markov trace and exact $L^2$ displacement energy; optional weak-power control gives its stated maximal bound & \hyperref[tenth:nt:smooth-markov-trace]{Theorem~\ref*{tenth:nt:smooth-markov-trace}}\\
Smooth compactly supported Newtonian source at regular small times & Raw nonzero-jump flux can charge a whole ball where the excess law is zero, so direct state-rate disintegration fails & \hyperref[tenth:nt:raw-flux-obstruction]{Proposition~\ref*{tenth:nt:raw-flux-obstruction}}\\
Every probability source, $d\ge3$, and the complete time family & One c\`adl\`ag displacement martingale with maximal weak-$L^\beta$ control on every interval; all moments below $\beta$ & \hyperref[tenth:nt:newtonian-alltime]{Corollary~\ref*{tenth:nt:newtonian-alltime}}\\
Positive affine-excess family with weak-$L^\alpha$ field, $1<\alpha<2$ & All-time martingale realization with temporal budget $H_\alpha(s,t)=\int_s^t u^{\alpha-2}\,du$ & \hyperref[tenth:nt:affine-process]{Theorem~\ref*{tenth:nt:affine-process}}\\
Martingale coupling with common Radon background and finite aggregate $\int\min(|z|^2,|z|)$ & Background cancellation, full terminal mass, uniformly integrable displacement, and exact off-diagonal jump occupation & \hyperref[tenth:nt:background-cancellation]{Theorem~\ref*{tenth:nt:background-cancellation}}\\
The all-time affine-excess process, $1<\alpha<2$ & Purely discontinuous displacement martingale; expected jump-count bound and an integrable bound on jumps on every interval & \hyperref[tenth:nt:purely-discontinuous]{Corollary~\ref*{tenth:nt:purely-discontinuous}}\\
The all-time Newtonian process, $d\ge3$ & Simultaneous convex displacement comparison on every interval with the dilation $\Lambda_d^{\rm time}\kappa_{\vartheta(s,t)}$ & \hyperref[tenth:nt:alltime-convex]{Corollary~\ref*{tenth:nt:alltime-convex}}\\
Any integrable conditionally centred coupling from $\nu_s$ to $\nu_t$, $d\ge2$ & Every linear-image quadratic cost equals $(t-s)\int\|Bg_\mu\|^2$, with extended values and no marginal moments & \hyperref[tenth:nt:interval-quadratic]{Theorem~\ref*{tenth:nt:interval-quadratic}}\\
Finite field energy, $d\ge3$; no source moment assumption & One all-time $L^2$ displacement martingale; exact increment covariance and maximal bound $4T\int|g_\mu|^2$ & \hyperref[tenth:nt:finite-energy-process]{Corollary~\ref*{tenth:nt:finite-energy-process}}\\
The same all-time Newtonian process, $d\ge3$ & Expected quadratic jump sum $\mathbb E\sum_{s<u\le t}\|B\Delta D_u\|^2=(t-s)\int\|Bg_\mu\|^2$, including infinite values & \hyperref[tenth:nt:exact-jump-energy]{Corollary~\ref*{tenth:nt:exact-jump-energy}}\\
Arbitrary probability, $d\ge3$, with no source moments & One conditionally centred coupling controls every convex displacement cost by $\Lambda_d\kappa_t$; weak-$L^\beta$ tail and all $0<p<\beta$ moments & \hyperref[ninth:nt:universal]{Theorem~\ref*{ninth:nt:universal}}\\
Bounded $C^1$ field with bounded derivative, positive excess and weak-$L^\alpha$ bound, $1<\alpha<2$ & A stopped compensated jump process has occupation density one where the field is nonzero, prescribed killing law, and a uniform maximal displacement bound & \hyperref[ninth:nt:occupation]{Theorem~\ref*{ninth:nt:occupation}}\\
Any integrable conditionally centred coupling, $d\ge2$, with no source moments & Every linear-image quadratic cost equals $t$ times field energy, allowing infinite values; finite-energy criterion for transport when $d\ge3$ & \hyperref[ninth:nt:quadratic-identity]{Theorem~\ref*{ninth:nt:quadratic-identity}}; \hyperref[ninth:nt:quadratic-cost]{Corollary~\ref*{ninth:nt:quadratic-cost}}\\
Probability density bounded by $M$, or in $L^{2d/(d+2)}$, $d\ge3$ & Sharp density-cap and HLS martingale displacement bounds; equality for uniform balls and HLS densities, respectively, including infinite marginal second moments & \hyperref[ninth:nt:density-cap]{Corollary~\ref*{ninth:nt:density-cap}}; \hyperref[ninth:nt:hls-transport]{Corollary~\ref*{ninth:nt:hls-transport}}\\
Arbitrary probability, \(d\ge2\) & Positive excess of mass \(t\); convex integral comparisons; joint source and inverse-time Jensen inequality &
\hyperref[thm:main]{Theorem \ref*{thm:main}}; \hyperref[sec:construction]{construction}; \hyperref[sec:comparison]{comparison}\\
Radial probability, with no source moments & One coupling has \(D\in L^1\), \(\mathbb E[D\mid X]=0\), and \(\mathcal L(D)\le_{\rm cx}\kappa_t\); every convex displacement cost is controlled, and \(W_p^p\le C_{d,p}(t/s_d)^{p/d}\) for \(1\le p<\beta\) &
\hyperref[thm:radial-principal]{Theorem \ref*{thm:radial-principal}}; \hyperref[fifth:radial-sampler]{sampler}; \hyperref[fifth:radial]{proof}\\
Radial sources; outward stochastic order of radii & Convex-order comparison of the constructed increments; normalized increments increase with time and converge in \(L^p\), \(1\le p<\beta\) &
\hyperref[fifth:radial-source-order]{Corollary \ref*{fifth:radial-source-order}}; \hyperref[fifth:radial-asymptotic]{Corollary \ref*{fifth:radial-asymptotic}}\\
Radial probability; \(1\le p<\beta\); \(m_0\) is its central atom mass & Exact small-time coefficient \(C_{d,p}s_d^{-p/d}m_0^{1+p/d}\) and large-time coefficient \(C_{d,p}s_d^{-p/d}\); constructed coupling asymptotically optimal &
\hyperref[fifth:radial-smalltime]{Corollary \ref*{fifth:radial-smalltime}}; \hyperref[fifth:radial-asymptotic]{Corollary \ref*{fifth:radial-asymptotic}}\\
Arbitrary probability, \(d\ge2\) & \(W_1(\nu_t[\mu],\mu)\le C_dt^{1/d}\), with no source moment assumption &
\hyperref[thm:transport]{Theorem \ref*{thm:transport}}; \hyperref[sec:transport]{proof}\\
Any nonzero linear image & Every \(d\)-th and higher output moment is infinite; exact criterion at each \(p>1\); all moment orders are invariant in positive time &
\hyperref[thm:moments]{Theorem \ref*{thm:moments}}; \hyperref[sec:high-moments]{proof}\\
Source with at least one atom & Infinite \(d/(d-1)\)-th moment in every nonzero linear image, with no condition on the remaining source &
\hyperref[cor:atomic-moments]{Corollary \ref*{cor:atomic-moments}}\\
Convex Lipschitz test; averaged Laplacian bound & Sharp bound attained by the radial Huber function and a point source &
\hyperref[thm:curvature]{Theorem \ref*{thm:curvature}}; \hyperref[sec:curvature]{proof}\\
\(0<q<d/(d-1)\) & Exact point-source moment; sharp additive increment for \(q\ge1\) &
\hyperref[sec:gamma]{gamma formula}; \hyperref[sec:sharp-moments]{increment}\\
Arbitrary source; or finite \(q\)-moment & Joint weak continuity and universal scaling limit; convergence in moment topology when available &
\hyperref[sec:continuity]{weak topology}; \hyperref[sec:moment-topology]{moments}\\
Arbitrary probability; \(f\in C_c^2\) & \(t\mapsto\nu_t[\mu](f)\) is \(C^1\) on \((0,\infty)\); locally finite positive matrix flux, without source moments or finite field energy &
\hyperref[thm:weak-evolution]{Theorem \ref*{thm:weak-evolution}}\\
Finite sources and convex polyhedral costs & Exact scalar dual criterion equivalent to one sharp martingale coupling for every convex cost and every probability source &
\hyperref[thm:martingale-dual-reduction]{Theorem \ref*{thm:martingale-dual-reduction}}; \hyperref[eq:martingale-dual-criterion]{criterion}\\
Exact point kernel; radial source insertion & The sandwich alone permits failure of the displacement bound; a positive source insertion can have a signed excess derivative &
\hyperref[prop:point-kernel-sandwich-obstruction]{Proposition \ref*{prop:point-kernel-sandwich-obstruction}}; \hyperref[prop:source-insertion-obstruction]{Proposition \ref*{prop:source-insertion-obstruction}}\\
Finite second moment and field energy & Covariance increment and prescribed finite-grid martingale couplings &
\hyperref[sec:quadratic]{quadratic identity and proof}\\
Finite positive source or constant positive definite elliptic matrix & Mass scaling and affine form of all principal comparisons &
\hyperref[sec:affine]{formulas and proof}\\
\bottomrule
\end{longtable}
\normalsize
\renewcommand{\arraystretch}{1}

\section{The construction and the principal results}\label{sec:introduction}

Kellerer's theorem \cite{Kellerer1972} associates a real Markov
martingale to a family of integrable laws increasing in convex order,
usually called a peacock. The existence of a martingale with those
laws extends to $\mathbb R^d$ \cite{eleventhHirschRoynette2013}.
We ask for one realization when even the mean of the initial state
may be undefined. We centre successive displacements conditionally
on the whole past. In this setting pairwise martingale feasibility
need not control the cost of a common realization. Theorems
\ref{thirteenth:nt:finite-grid-L1} and \ref{th:regulated} give a
necessary and sufficient condition and the optimal cost. The
Kellerer-type assertion concerns the prescribed marginals and
martingale property. Markov structure is a separate issue, treated
for smooth injective intervals of the Newtonian construction below.

A Newtonian field can fold a region, reverse a radial direction, or collapse an open set. Its pushforward of Lebesgue measure nevertheless has a positive excess whose mass is determined by the source. Normalizing that excess produces a probability transform with quantitative convexity and transport properties.

Write \(s_d=|S^{d-1}|\), put \(\beta=d/(d-1)\), and normalize the Newtonian kernel by
\[
K_d(x)=\frac{x}{s_d|x|^d},\qquad \operatorname{div}K_d=\delta_0.
\]
For a probability measure \(\mu\), define
\[
g_\mu=K_d*\mu,\qquad T_t^\mu=\operatorname{Id}-tg_\mu.
\]
The field is absolutely defined at Lebesgue-almost every point; values on its exceptional null set do not affect a pushforward of \(dx\).
We write \(\mathcal P_q\) for the probabilities with finite \(q\)-th absolute moment, and \(\alpha\le_{\rm cx}\gamma\) for convex order on \(\mathcal P_1\).

\begin{theorem}[Positive excess and convex comparisons]\label{thm:main}
Let \(d\ge2\). For every probability measure \(\mu\) and every \(t>0\), there is a probability measure \(\nu_t[\mu]\) such that
\[
(T_t^\mu)_\#dx=dx+t\nu_t[\mu].
\]
Put \(\nu_0[\mu]=\mu\) and \(\kappa_t=\nu_t[\delta_0]\). The following assertions hold.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For every nonnegative lower semicontinuous convex function \(f\), with extended integrals,
\[
\mu(f)\le\nu_s[\mu](f)\le\nu_t[\mu](f)
\le(\mu*\kappa_t)(f),\qquad0\le s\le t.
\]
On \(\mathcal P_1\), this is ordinary convex order and all laws have the source barycentre. The convolution law is optimal: a law \(\lambda\in\mathcal P_1\) is a universal convolution upper bound precisely when \(\kappa_t\le_{\rm cx}\lambda\).
\item Let \((\lambda_i)\) be a probability vector, let \(t_i>0\), and set
\[
\mu_*=\sum_i\lambda_i\mu_i,\qquad
t_*=\left(\sum_i\frac{\lambda_i}{t_i}\right)^{-1}.
\]
Then
\[
\nu_{t_*}[\mu_*](f)\le
\sum_i\lambda_i\nu_{t_i}[\mu_i](f).
\]
The same conclusion holds for arbitrary probability mixtures with finite positive mean inverse time.
\item For a convex Lipschitz function \(f\), the compensated remainder
\[
\mathcal R_t(\mu,f)=\frac1t\int
[f(x-tg_\mu(x))-f(x)+t\nabla f(x)\cdot g_\mu(x)]\,dx
\]
is finite and satisfies the sharp bound
\[
0\le\mathcal R_t(\mu,f)\le
\frac{2d}{d+1}\left(\frac t{s_d}\right)^{1/d}\operatorname{Lip}(f).
\]
For \(f\ge0\), \(\nu_t[\mu](f)=\mu(f)+\mathcal R_t(\mu,f)\) as an extended equality. The same equality holds as a finite difference whenever \(f\) is integrable under \(\mu\).
\item The map \((t,\mu)\mapsto\nu_t[\mu]\) is jointly weakly continuous on \([0,\infty)\times\mathcal P(\mathbb R^d)\), and
\[
(x\mapsto t^{-1/d}x)_\#\nu_t[\mu]\Rightarrow\kappa_1
\qquad(t\to\infty).
\]
\end{enumerate}
\end{theorem}

The finite-difference assertion in (iii) uses the transport theorem below to cover signed tests whose integrability does not require a full first moment.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\textwidth]{newtonian_mechanism.pdf}
\caption{The point source and the unit-ball source in dimension three at \(t=4\pi\). For the point source, the radial map is \(h(r)=r-r^{-2}\). A target ball pulls back to the annulus between the roots of \(h(r)=\pm R\), which gives the excess distribution explicitly. The radial remainder for \(f(x)=|x|\) integrates to \(3/2\), the sharp convex Lipschitz constant at this scale. The lower panel compares the point-source tail with the uniform-ball tail: their moment thresholds are \(3/2\) and \(3\), respectively. The latter is the universal upper threshold proved in Theorem~\ref{thm:moments}.}
\label{fig:mechanism}
\end{figure}

For arbitrary probability measures and \(p\ge1\), define the extended transport cost by
\[
W_p(\alpha,\gamma)^p=\inf_{\pi\in\Pi(\alpha,\gamma)}
\int|x-y|^p\,\pi(dx,dy).
\]
It may be finite when both marginal \(p\)-moments are infinite. Put
\(C_{d,p}=s_d^{p/d}\int|z|^p\,\kappa_1(dz)\) for \(1\le p<\beta\); the explicit gamma-function formula is \eqref{eq:m:2.2}, and \(C_{d,1}=2d/(d+1)\).

\begin{theorem}[Radial martingale transport and its time asymptotics]\label{thm:radial-principal}
Let \(\mu\) be any probability measure that is rotation-invariant about \(a\in\mathbb R^d\), and put \(m_0=\mu(\{a\})\). No source moment is assumed. For every \(t>0\), there is an explicit coupling \(X\sim\mu\), \(Y_t\sim\nu_t[\mu]\) with increment \(D_t=Y_t-X\) such that
\begin{equation}\label{eq:radial-principal-coupling}
\boxed{\qquad
D_t\in L^1,\qquad \mathbb E[D_t\mid X]=0,\qquad
\mathcal L(D_t)\le_{\rm cx}\kappa_t.
\qquad}
\end{equation}
Thus the same coupling controls every convex displacement cost by its point-source value. For \(1\le p<\beta\),
\begin{equation}\label{eq:radial-principal-cost}
W_p(\mu,\nu_t[\mu])^p\le\mathbb E|D_t|^p
\le C_{d,p}\left(\frac t{s_d}\right)^{p/d},
\end{equation}
with optimal constants attained by \(\mu=\delta_a\). If \(\mu\in\mathcal P_1\), the coupling is an ordinary martingale coupling. For arbitrary sources the conditional expectation in \eqref{eq:radial-principal-coupling} concerns the integrable increment.

The explicit coupling is asymptotically optimal at both ends of the time range:
\begin{align}
\lim_{t\downarrow0}t^{-p/d}W_p(\mu,\nu_t[\mu])^p
&=C_{d,p}s_d^{-p/d}m_0^{1+p/d},\label{eq:radial-principal-small}\\
\lim_{t\to\infty}t^{-p/d}W_p(\mu,\nu_t[\mu])^p
&=C_{d,p}s_d^{-p/d}.\label{eq:radial-principal-large}
\end{align}
The same limits hold for \(t^{-p/d}\mathbb E|D_t|^p\) and for the infimum restricted to couplings with an integrable conditionally centred increment. In particular, \(\mu(\{a\})=0\) implies \(W_p(\mu,\nu_t[\mu])=o(t^{1/d})\) as \(t\downarrow0\), including sources with spherical atoms away from \(a\).
\end{theorem}

The signed sampler is given in \eqref{fifth:radial-sampler}. Its conditional increment is a centred lower truncation of a point-source variable, which forces the convex-order comparison; Figure~\ref{fifth:radial-figure} displays that step. The proof and both time limits appear in Section~\ref{fifth:radial}.

\begin{theorem}[Uniform finite transport]\label{thm:transport}
For every \(d\ge2\), there is an explicit finite constant \(C_d\) such that
\[
W_1(\nu_t[\mu],\mu)\le C_dt^{1/d}
\]
for every probability source and every \(t\ge0\). Constants \(C_d^{\rm ball}\) and, for \(d\ge3\), \(C_d^{\rm test}\) are given in \eqref{eq:n:12.17} and \eqref{eq:n:13.2}. The time exponent is sharp, since
\[
W_1(\kappa_t,\delta_0)=
\frac{2d}{d+1}\left(\frac t{s_d}\right)^{1/d}.
\]
If \(g_\mu-g_\eta\in L^1\), then also
\[
W_1(\nu_t[\mu],\nu_t[\eta])\le\|g_\mu-g_\eta\|_1.
\]
\end{theorem}

\begin{theorem}[Moment criteria and positive-time invariance]\label{thm:moments}
Let \(B:\mathbb R^d\to\mathcal H\) be linear, where \(\mathcal H\) is a real Hilbert space. For each \(p>1\), \(a\in\mathbb R^d\), and \(t>0\),
\[
\nu_t[\mu](\|B(\,\cdot-a)\|^p)<\infty
\]
if and only if the corresponding source moment is finite and
\[
\int
\bigl(\|B(x-a)\|+\|Bg_\mu(x)\|\bigr)^{p-2}
\|Bg_\mu(x)\|^2\,dx<\infty.
\]
The integrand is zero where both norms vanish. For \(p\ge2\), this condition is equivalent to finiteness of
\[
\int\left[
\|B(x-a)\|^{p-2}\|Bg_\mu(x)\|^2+\|Bg_\mu(x)\|^p
\right]dx.
\]
For every fixed source and linear map, the set of finite output moment orders \(q>0\) is identical at every positive time. Every nonzero \(B\) has infinite output moment of every order \(q\ge d\). If \(\mu\) has an atom, every order \(q\ge d/(d-1)\) is infinite in each nonzero linear image. Bounded compact source densities have finite output moments of every order \(0<q<d\), while point sources have finite output moments precisely for \(0<q<d/(d-1)\).
\end{theorem}

Every moment order strictly below \(d/(d-1)\) is preserved for arbitrary sources having that moment. At the upper end, every positive-time output has infinite \(d\)-th moment, and bounded compact source densities attain every lower order.

For the next result, \(\Delta f\) is the positive distributional Laplacian measure of a convex function, and \(\overline F_t(r)=\kappa_t\{|z|>r\}\).

\begin{theorem}[Sharp bounds from averaged Laplacians]\label{thm:curvature}
Let \(f\) be convex and \(L\)-Lipschitz. Suppose
\[
A_{\mu,f}(r):=\frac1{s_dr^{d-1}}
\int\Delta f(B(y,r))\,\mu(dy)\le Hr
\]
for almost every \(r>0\). Then
\[
\mathcal R_t(\mu,f)\le
B_d(t;L,H):=\int_0^\infty\overline F_t(r)\min(Hr,L)\,dr.
\]
This bound is sharp for each \(d,t,L,H\); a point source and
\(f(x)=\int_0^{|x|}\min(Hs,L)\,ds\) attain it. The global condition
\(\Delta f\le dH\,dx\) is sufficient for the averaged hypothesis. The bound applies to every probability source.
\end{theorem}

The geometric input in the construction is a minimum-point Jacobian comparison. Determinant control by the trace also appears in ABP arguments \cite{CabreRosOtonSerra}, and the planar minimum-image argument appears in gravitational lensing \cite{Wucknitz}. The finite excess identity and its compensated convex remainder are proved below directly, with the singular part of the pushforward retained throughout.

\section{Martingale compactness and optimal realization without marginal moments}
\label{thirteenth:nt:local-compactness}

Throughout this section \(E\) is a separable real Banach space,
and \(|x|\) denotes its norm.  Weak convergence of probability laws
means weak convergence for the \emph{norm topology} on \(E\).
Conditional expectations of integrable \(E\)-valued displacements
are Bochner conditional expectations.  For a finite convex function
\(\psi\) and an explicitly chosen subgradient
\(\ell_x\in\partial\psi(x)\), write
\[
 B_\psi(y,x)=\psi(y)-\psi(x)
                 -\ell_x(y-x)
\]
for its nonnegative convex remainder.  The same subgradient choice
is used throughout every approximation below.  On a Hilbert space
the radial potentials used below are \(C^1\), and this is their
ordinary Bregman remainder.
An integrable centred displacement coupling of two probability laws
\(\alpha,\beta\) means a coupling \((X,Y)\) for which
\(Y-X\in L^1\) and \(\mathbb E[Y-X\mid X]=0\).
The separate marginal first moments need not exist.

\begin{lemma}[Same-law rigidity in a separable Banach space]
\label{thirteenth:nt:Banach-rigidity}
If \(A,B\) have the same probability law on \(E\), \(B-A\in L^1(E)\),
and \(\mathbb E[B-A\mid A]=0\), then \(A=B\) almost surely.
\end{lemma}
\begin{proof}
Choose a countable family \((e_j^*)\) in the dual unit ball that
separates points of \(E\).  For example, take a dense sequence of
unit vectors and a norming Hahn--Banach functional for each.
The function
\[
 \Phi(x)=\sum_{j\ge1}2^{-j}\sqrt{1+e_j^*(x)^2}
\]
is finite, strictly convex, and \(1\)-Lipschitz.  It is continuously
Fr\'echet differentiable, since its derivative series
\[
 \Phi'(x)=\sum_{j\ge1}2^{-j}
 \frac{e_j^*(x)}{\sqrt{1+e_j^*(x)^2}}\,e_j^*
\]
converges uniformly in dual norm.  In particular
\(\|\Phi'(x)\|_{E^*}\le1\).
Equality of the expectations of the bounded functions
\(\min(\Phi,L)\), followed by dominated convergence with dominator
\(|B-A|\), gives
\(\mathbb E[\Phi(B)-\Phi(A)]=0\).
Conditional centring removes
\(\mathbb E[\Phi'(A)(B-A)]\).  The nonnegative strictly convex
remainder has expectation zero and vanishes only when \(A=B\).
\end{proof}

\begin{lemma}[An endpoint-calibrated convex potential]
\label{thirteenth:nt:calibrated-potential}
Suppose \(\alpha,\beta\) admit one integrable centred displacement
coupling \(\pi\).  There is a finite radial continuous convex function
\(\psi:E\to[0,\infty)\), with a measurable subgradient choice,
\(\psi(x)/|x|\to\infty\), and a constant \(K<\infty\), such that
every integrable centred displacement coupling \(\gamma\) of the
same endpoint laws satisfies
\begin{equation}\label{thirteenth:nt:invariant-Bregman}
 \int B_\psi(y,x)\,\gamma(dx,dy)=K.
\end{equation}
Consequently, for each \(R<\infty\), the variables
\[
 |Y-X|\mathbf1_{\{|X|\le R\}}
\]
are uniformly integrable over all these couplings.
\end{lemma}
\begin{proof}
First, if \(f\) is Lipschitz and a coupling has integrable
displacement, then the finite relative expectation
\(\mathbb E[f(Y)-f(X)]\) is determined by the two marginal laws.
Indeed, clip \(f\) to \([-L,L]\).  The clipped difference is bounded
by \(\operatorname{Lip}(f)|Y-X|\), while its expectation is a
difference of bounded marginal integrals.  Dominated convergence
proves the assertion.  In particular, for convex Lipschitz \(f\)
with a measurable bounded subgradient choice \(a(x)\), conditional
centring gives
\[
 \mathbb E[f(Y)-f(X)-a(X)(Y-X)]
 =\mathbb E[f(Y)-f(X)],
\]
so this expected nonnegative remainder is the same for every
integrable centred coupling of the endpoints.  The conditional
identity can be evaluated using a regular conditional law of
\((X,Y-X)\): at each initial state \(x\), apply the fixed functional
\(a(x)\) to the zero conditional vector mean.  Boundedness of
\(a\) makes the resulting scalar variable integrable.

Here is a measurable norming functional suitable for every cap
used below.  The dual unit ball \(\mathcal K\), with its weak-star topology,
is compact and metrizable because \(E\) is separable.  The sets
\[
 J(x)=\{j\in\mathcal K:j(x)=|x|\}
\]
are nonempty and compact.  To select \(j(x)\in J(x)\) explicitly,
fix a compatible metric and a countable dense set of centres in
\(\mathcal K\).  At stage \(n\), choose the first closed ball of radius
\(2^{-n}\) whose intersection with \(J(x)\) and all previously
chosen balls is nonempty.  For any fixed compact intersection
\(F\subset\mathcal K\), the feasibility set is Borel: when \(F\ne\varnothing\)
it is given by
\[
 \max_{j\in F}j(x)=|x|,
\]
and the maximum is a continuous function of \(x\) in norm.
The resulting nonempty compact intersections are nested and their
diameters tend to zero.  Their unique common point is the desired
Borel selection \(j(x)\), as is also seen by convergence of the
selected centres.  Put \(j(0)=0\).  Evaluation is jointly continuous
on \(\mathcal K\times E\), so \((x,v)\mapsto j(x)(v)\) is Borel.

Under the reference coupling \(\pi\), set
\(r=|x|+|y|\) and \(d\eta=|y-x|\,d\pi\).  The measure \(\eta\)
is finite.  Choose an increasing sequence \(R_j\to\infty\) so that
\[
 \sum_{j\ge1}R_j^{-1}<\infty,\qquad
 \int\frac r{r+R_j}\,d\eta\le2^{-j}.
\]
Such a choice follows from dominated convergence.  Define
\[
 q(r)=\sum_{j\ge1}\frac r{r+R_j},\qquad
 p(r)=\int_0^r q(s)\,ds,\qquad \psi(x)=p(|x|).
\]
The function \(q\) is finite, increasing, concave and unbounded,
with \(q(0)=0\) and bounded derivative.  Thus \(\psi\) is finite,
radial, continuous, convex and superlinear.  Choose
\[
 \ell_x=q(|x|)j(x)\in\partial\psi(x).
\]
The subgradient assertion follows by combining the scalar tangent
inequality for \(p\) with \(j(x)(y)\le|y|\) and \(j(x)(x)=|x|\).
Also
\[
 0\le B_\psi(y,x)\le
       2|y-x|q(|x|+|y|),
\]
because every point on the segment from \(x\) to \(y\) has norm at
most \(|x|+|y|\).  The right side is \(\pi\)-integrable by the
choice of \(R_j\).  Put \(K=\int B_\psi\,d\pi<\infty\).

For integers \(n\ge1\), define
\[
 q_n=\min(q,n),\qquad
 \psi_n(x)=\int_0^{|x|}q_n(s)\,ds.
\]
Each \(\psi_n\) is convex and \(n\)-Lipschitz; use the subgradient
\(\ell_{n,x}=q_n(|x|)j(x)\).
Moreover \(\psi_{n+1}-\psi_n\) is convex: its radial derivative
\(\min(q,n+1)-\min(q,n)\) is nonnegative and nondecreasing in
the radius.  A subgradient of this difference is
\[
 (q_{n+1}(|x|)-q_n(|x|))j(x).
\]
Therefore
\[
 0\le B_{\psi_n}(y,x)\uparrow B_\psi(y,x).
\]
The identity for Lipschitz relative expectations gives
\[
 \int B_{\psi_n}\,d\gamma=\int B_{\psi_n}\,d\pi.
\]
Monotone convergence proves
\eqref{thirteenth:nt:invariant-Bregman}.

Finally, for \(|x|\le R\), writing \(u=|y-x|\), one has
\[
 B_\psi(y,x)\ge
 p((u-R)_+)-p(R)-q(R)u.
\]
Since \(p\) is superlinear, there is a finite constant \(A_R\)
such that the increasing convex superlinear function
\[
 h_R(u)=\tfrac12p((u-R)_+)
\]
satisfies
\begin{equation}\label{thirteenth:nt:local-Orlicz}
 h_R(|y-x|)\le B_\psi(y,x)+A_R
 \qquad (|x|\le R).
\end{equation}
Its expected value on \(\{|X|\le R\}\) is at most \(K+A_R\).
This proves the stated uniform integrability.
\end{proof}

\begin{theorem}[Weak compactness with an \(L^1\) displacement bound]
\label{thirteenth:nt:coupling-compactness}
For fixed probability laws \(\alpha,\beta\) on \(E\)
and \(C<\infty\), the set of their integrable centred displacement
couplings satisfying
\[
 \mathbb E|Y-X|\le C
\]
is weakly compact.  No marginal moment assumption and no uniform
integrability assumption on the unlocalized displacements are needed.
The minimum of \(\mathbb E|Y-X|\) is attained whenever an integrable
centred displacement coupling exists.
\end{theorem}
\begin{proof}
If the set is empty, compactness is immediate.  Otherwise use any
of its elements as the reference in
Lemma~\ref{thirteenth:nt:calibrated-potential}.
Fixed marginals give tightness.  For a weak limit \(\gamma\) of
couplings in the set, lower semicontinuity gives
\(\int|y-x|\,d\gamma\le C\).
Fix one of the separating functionals \(e_j^*\), a bounded
continuous scalar function \(f\) on \(E\),
and a continuous radial cutoff \(\chi_R\) equal to one on the
ball of radius \(R\) and zero outside the ball of radius \(R+1\).
The local uniform integrability in that lemma permits passage to
the limit in
\[
 \int \chi_R(x)f(x)e_j^*(y-x)\,d\gamma_n=0.
\]
To justify the passage explicitly, truncate \(y-x\) continuously,
use weak convergence for the bounded truncated integrand, and then
remove the truncation.  On the bounded support of \(\chi_R\),
the tail error is uniformly small.  Dominated convergence under
the limiting law then lets \(R\to\infty\).
For each \(j\), the finite signed measure
\[
 A\longmapsto
 \int\mathbf1_A(x)e_j^*(y-x)\,\gamma(dx,dy)
\]
thus annihilates all bounded continuous tests on the Polish space
\(E\) and is zero.  Apply this to the countable separating family
to obtain conditional centring under \(\gamma\).
The cost bound is closed by lower semicontinuity, proving compactness.
A minimizing sequence lies in one such compact sublevel set, and
lower semicontinuity gives a minimizer.
\end{proof}

\begin{proposition}[Global uniform integrability is unnecessary]
\label{thirteenth:nt:UI-not-necessary}
There are fixed probability laws on \(\mathbb R\), both with
infinite first moment, and integrable centred displacement
couplings \((\gamma_k)\) of those laws, with uniformly bounded
first-moment costs, such that \(\gamma_k\) converges in total
variation while its displacements are not uniformly integrable.
Its cost drops strictly at the limit.
\end{proposition}
\begin{proof}
Let \(\alpha_n\) be uniform on \(\{1,\ldots,n\}\), and let
\(\beta_n\) be the law of \(U_n+\varepsilon\), with an independent
symmetric sign.  Let \(C_n\) be the explicit inexpensive centred
coupling from \eqref{twelfth:nt:lattice-cheap}, of cost \(2/(n+1)\),
and let \(N_n\) be the nearest-neighbour coupling
\((U_n,U_n+\varepsilon)\), of cost one.
For \(k\ge1\), set \(w_k=2^{-k}\), \(a_k=2^k\), \(n_k=2^k\),
and scale both coordinates of \(C_{n_k},N_{n_k}\) by \(a_k\).
Call the resulting couplings \(\widetilde C_k,\widetilde N_k\).
Put
\[
 \gamma_0=\sum_{j\ge1}w_j\widetilde C_j,\qquad
 \gamma_k=\sum_{j\ne k}w_j\widetilde C_j+w_k\widetilde N_k.
\]
All these couplings have the same endpoints and are conditionally
centred.  Their costs are
\[
 C_0=\int|y-x|\,d\gamma_0
       =\sum_{j\ge1}\frac2{2^j+1}<\infty,\qquad
 \int|y-x|\,d\gamma_k
       =C_0+1-\frac2{2^k+1}.
\]
Both endpoint laws are supported in \([0,\infty)\), and their
component means give
\[
 \sum_k w_ka_k(n_k+1)/2=\infty.
\]
The difference of \(\gamma_k\) and \(\gamma_0\) has total variation
norm at most \(2w_k\), so it tends to zero.  On the changed component,
however, the displacement has absolute value \(a_k=2^k\) and
expected contribution \(w_ka_k=1\).  Thus for every \(R\),
\[
 \sup_k\int |y-x|\mathbf1_{\{|y-x|>R\}}\,d\gamma_k\ge1.
\]
Uniform integrability fails, and the displayed costs tend to
\(C_0+1>C_0\).
\end{proof}

\begin{theorem}[Exact finite-grid criterion with only \(L^1\) cost]
\label{thirteenth:nt:finite-grid-L1}
Let \((\rho_t)_{0\le t\le T}\) be weakly right-continuous probability
laws on \(E\), where \(T>0\).  The following are equivalent.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item There is a process whose paths are c\`adl\`ag in norm and
 whose marginals are these laws, for which
 \(D_t=X_t-X_0\) is a martingale of class D, in a filtration
 containing \(X_0\) at time zero.
\item There is \(C<\infty\) such that every finite grid containing
 \(0,T\) admits a martingale displacement realization with
\begin{equation}\label{thirteenth:nt:grid-L1}
 \mathbb E|X_T-X_0|\le C.
\end{equation}
\end{enumerate}
It suffices in \textup{(ii)} to use a nested sequence of finite grids
with dense union.

For a finite grid \(G\) containing \(0,T\), let \(c_G\) be the
infimum of \(\mathbb E|X_T-X_0|\) over its martingale displacement
realizations, with \(c_G=+\infty\) if there are none.  Then
\begin{equation}\label{thirteenth:nt:exact-process-cost}
 \inf_{\substack{\text{c\`adl\`ag realizations}\\D\text{ of class D}}}
       \mathbb E|X_T-X_0|
 =\sup_G c_G.
\end{equation}
Whenever this value is finite, both the process infimum and every
finite-grid infimum are attained.  The supremum can be taken over
any nested sequence of grids with dense union.
\end{theorem}
\begin{proof}
Necessity follows by restricting a process and taking
\(C=\mathbb E|D_T|\).

For sufficiency choose nested grids \(G_n\) with dense countable
union \(Q\), and grid laws satisfying \eqref{thirteenth:nt:grid-L1}.
Their endpoint laws are always \(\rho_0,\rho_T\); fix one grid's
endpoint coupling as a reference.  Lemma
\ref{thirteenth:nt:calibrated-potential} supplies one potential
\(\psi\), one constant \(K\), and, for every \(R\), one increasing
convex superlinear \(h_R\) with \(h_R(0)=0\), such that
\[
 \mathbb E\!\left[h_R(|D_T|)\mathbf1_{\{|X_0|\le R\}}\right]
 \le K+A_R
\]
for all grid laws.  Since
\(D_t=\mathbb E[D_T\mid\mathcal F_t]\), conditional Jensen and the
\(\mathcal F_0\)-measurability of \(\{|X_0|\le R\}\) give
\begin{equation}\label{thirteenth:nt:localized-grid-control}
 \mathbb E\!\left[h_R(|D_t|)\mathbf1_{\{|X_0|\le R\}}\right]
 \le K+A_R,\qquad t\in G_n.
\end{equation}
In addition \(\mathbb E|D_t|\le C\).  Thus the displacements at
any fixed finite set of times are uniformly integrable after
restriction to a bounded initial state, even though global uniform
integrability across the approximating grids is not asserted.

Extend each grid law to \(E^Q\) by giving unused
coordinates their prescribed laws independently.  This countable
product is Polish.  Its fixed coordinate marginals imply tightness:
choose compact coordinate sets whose failure probabilities have
summable total less than a given \(\varepsilon\), and take their
compact product.  Pass to a weakly convergent subsequence.  For
each fixed \(q\in Q\), all sufficiently late grids contain \(q\);
lower semicontinuity consequently gives
\[
 \mathbb E|D_q|\le C.
\]

Let \(s<t\) belong to \(Q\), let \(F\) be a bounded continuous
function of finitely many coordinates at times at most \(s\), and
let \(\chi\) be a continuous radial cutoff with bounded support in
the initial coordinate.  For each separating functional \(e_j^*\),
the identities
\[
 \mathbb E[\chi(X_0)F\,
                 e_j^*(D_t-D_s)]=0
\]
pass to the limit: truncate the increment continuously and use
\eqref{thirteenth:nt:localized-grid-control} to remove the
truncation uniformly.  Here a continuous cutoff equal to one on
the support of \(\chi\) also passes the local Orlicz bound to the
limit by lower semicontinuity, so the limiting tail error vanishes.
Now let initial-coordinate cutoffs increase to one.  The limiting
increment is integrable, so dominated convergence removes the
cutoff.  A monotone-class argument then gives every bounded Borel
test of the past.  Hence \(D\) is a martingale on \(Q\), and, since
\(T\in Q\),
\[
 D_q=\mathbb E[D_T\mid\mathcal F_q],\qquad q\in Q.
\]
It is therefore closed by the single integrable variable \(D_T\).

For completeness, norm-c\`adl\`ag regularization in \(E\) follows
directly from terminal approximation.  Choose finite-valued
\(E\)-valued variables \(Z_n\) with
\(\mathbb E|D_T-Z_n|\le2^{-3n}\).
Each closed martingale
\(\mathbb E[Z_n\mid\mathcal F_q]\), \(q\in Q\), takes values in a
finite-dimensional subspace.  Coordinatewise upcrossing gives a c\`adl\`ag right regularization \(M^n\) in the completed
right-continuous filtration, with
\[
 M^n_t=\mathbb E[Z_n\mid\mathcal F_{t+}]\quad(t<T),
 \qquad M^n_T=Z_n.
\]
Doob's weak \(L^1\) inequality, first on \(Q\) and then on right
limits, gives
\[
 \mathbb P\!\left\{\sup_{0\le t\le T}
       |M^{n+1}_t-M^n_t|>2^{-n}\right\}
 \le 2^n\mathbb E|Z_{n+1}-Z_n|
 \le 2^n(2^{-3n}+2^{-3(n+1)}).
\]
These probabilities are summable.  Hence \(M^n\) converges
uniformly almost surely to an \(E\)-valued norm-c\`adl\`ag process
\(M\).  Conditional-expectation convergence identifies
\[
 M_t=\mathbb E[D_T\mid\mathcal F_{t+}]\quad(t<T),
 \qquad M_T=D_T.
\]
For \(q_j\in Q\) decreasing to \(t<T\), reverse
conditional-expectation convergence gives \(D_{q_j}\to M_t\)
in \(L^1(E)\).  Weak right continuity of the prescribed laws therefore
identifies the law of \(X_0+M_t\) as \(\rho_t\).

At \(q\in Q\), the states \(X_0+D_q\) and
\(X_0+M_q\) have the same law, their difference is integrable, and
its conditional expectation given \(\mathcal F_q\) is zero.
Lemma~\ref{thirteenth:nt:Banach-rigidity} gives \(M_q=D_q\);
in particular \(M_0=D_0=0\).
At \(T\) the value is \(D_T\) by construction. The left
limit is \(\mathbb E[D_T\mid\mathcal F_{T-}]\), which coincides
with \(D_T\) if the marginals are also left continuous there, by
the same rigidity argument.  Thus \(X=X_0+M\)
has all prescribed marginals, and its displacement is closed by
\(D_T\), hence of class D.  This regularization uses a given
Bochner-integrable terminal variable.  Its conditional expectation
exists in every Banach space by approximation with simple variables
and the \(L^1\) contraction; no Radon--Nikodym property is needed.

The argument for a fixed finite grid is identical through the
passage of its finitely many martingale constraints.  Thus each
finite-grid feasible set with a terminal \(L^1\) cost bound is
weakly compact, and every finite \(c_G\) is attained.
For nested dense grids, their values \(c_{G_n}\) increase.
If \(C_*=\sup_n c_{G_n}<\infty\), take a minimizing law on each.
The preceding limit construction has terminal cost at most \(C_*\).
Every all-time realization has cost at least every \(c_G\), and
therefore at least \(C_*\).  Its cost is consequently \(C_*\), and
all finite grids satisfy \(c_G\le C_*\).  This proves
\eqref{thirteenth:nt:exact-process-cost}, its attainment, and the
assertion about any nested dense sequence.  If \(C_*=\infty\),
no class-D displacement realization exists, by necessity.
\end{proof}

\begin{corollary}[Coercive lower-semicontinuous endpoint costs]
\label{thirteenth:nt:coercive-cost}
Let \(c:E\times E\to(-\infty,\infty]\) be lower semicontinuous
for the norm topology, and suppose that for constants \(a>0\),
\(b<\infty\),
\[
 c(x,y)\ge a|y-x|-b.
\]
For two fixed probability laws, the infimum of \(\int c\,d\gamma\)
over integrable centred displacement couplings is attained whenever
one such coupling has finite cost.

For a weakly right-continuous family as in
Theorem~\ref{thirteenth:nt:finite-grid-L1}, let \(c_G^{\,c}\) be the
infimum of \(\mathbb E c(X_0,X_T)\) over its finite-grid martingale
displacement realizations.  Then
\begin{equation}\label{thirteenth:nt:exact-coercive-process-cost}
 \inf_{\substack{\text{norm-c\`adl\`ag realizations}\\
                  D\text{ of class D}}}
       \mathbb E c(X_0,X_T)
   =\sup_G c_G^{\,c}.
\end{equation}
If this value is finite, the process infimum and every finite-grid
infimum are attained.  Any nested dense sequence of grids gives
the same supremum.
\end{corollary}
\begin{proof}
The lower bound on \(c\) converts a uniform upper cost bound into
a uniform \(L^1\) terminal-displacement bound.  Theorem
\ref{thirteenth:nt:coupling-compactness} therefore gives compactness
for an endpoint minimizing sequence, and the bounded-below
lower-semicontinuous cost passes to the limit by Portmanteau.
The same localized compactness argument in
Theorem~\ref{thirteenth:nt:finite-grid-L1} applies to each finite
grid, so its finite infimum is also attained.
On nested dense grids, take minimizing laws.  When their costs
have finite supremum, the same proof constructs a class-D
displacement process, and Portmanteau bounds its cost by that
supremum.  Restriction of any all-time realization to every grid
gives the reverse inequality, proving
\eqref{thirteenth:nt:exact-coercive-process-cost} and attainment.
An infinite supremum forces the process infimum to be infinite
by the same restriction argument.
\end{proof}

\subsection{Arbitrary time dependence and fixed discontinuities}

A path is \emph{regulated} if it has both one-sided limits in norm
wherever the corresponding side is available. Its value can be
distinct from either limit. The extended distance \(W_1\) is the
infimum of the expected norm of the difference over all couplings,
allowing infinite values. Use the strictly convex Lipschitz
function \(\Phi\) from Lemma~\ref{thirteenth:nt:Banach-rigidity}.

\begin{theorem}[Realization without time regularity]\label{th:regulated}
Let \((\rho_t)_{0\le t\le T}\) be any family of Borel probability laws
on a separable real Banach space. The following are equivalent.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The grid costs in \eqref{thirteenth:nt:exact-process-cost}
satisfy \(\sup_G c_G<\infty\).
\item There is a jointly measurable realization with regulated paths
such that \(D_t=X_t-X_0=\mathbb E[D_T\mid\mathcal F_t]\) with
\(D_T\in L^1(E)\) and \(X_0\) known at time zero.
\end{enumerate}
For regulated realizations the minimum cost again equals the supremum
of grid minima, with attainment at finite value, also for every cost
in Corollary~\ref{thirteenth:nt:coercive-cost}.

Under \textup{(i)}, all marginals have one-sided limits in extended
\(W_1\). The finite nondecreasing function
\begin{equation}\label{eq:relative-clock}
 A(t)=\lim_{m\to\infty}\int(\Phi\wedge m)\,d(\rho_t-\rho_0)
\end{equation}
detects every discontinuity. On either side of a fixed \(t\),
continuity of \(A\), weak continuity of the laws and \(W_1\)
continuity of the laws are equivalent. They are also equivalent to
almost sure equality of the corresponding path limit with \(X_t\)
in every regulated realization as in \textup{(ii)}. Thus there are
at most countably many exceptional times. A norm-c\`adl\`ag
class-D displacement realization exists exactly when \(A\) is
right continuous.
\end{theorem}

\begin{proof}
Restriction proves necessity. We prove sufficiency and optimality
together. Let \(c\) be the norm displacement cost or a cost in the
corollary, and suppose \(B=\sup_G c_G^{\,c}<\infty\). For each grid
containing the endpoints take all admissible laws with expected
cost at most \(B\). This is a nonempty compact set by the finite-grid
part of the proof above. In the product of these compact sets impose
the closed conditions of consistency under restriction. Finitely
many conditions hold simultaneously by taking any law on the union
grid and projecting. Compactness gives consistency for all grids.
The extension theorem for standard Borel spaces now gives coordinate
variables \(X_t\) on one probability space. In the completed natural
filtration \(\mathcal F_t\), the finite-dimensional tests and a
monotone class argument give
\(D_t=\mathbb E[D_T\mid\mathcal F_t]\).
The terminal cost is \(B\) by restriction. This argument includes
the case where there was initially no measurability assumption on
the map \(t\mapsto\rho_t\).

Forward and reverse conditional-expectation convergence give the
one-sided \(L^1(E)\) limits
\[
 D_{t-}=\mathbb E[D_T\mid\mathcal F_{t-}],\qquad
 D_{t+}=\mathbb E[D_T\mid\mathcal F_{t+}],
\]
where the fields are generated by the earlier fields and intersected
over the later fields, respectively. One may first prove convergence
for finite-valued terminal variables and then use contractivity.
Every monotone sequence approaching \(t\) on the chosen side gives
the same field and limit. Coupling by the common \(X_0\) proves
one-sided convergence in extended \(W_1\).

Dominated convergence identifies \(A(t)\) with
\(\mathbb E[\Phi(X_t)-\Phi(X_0)]\), since the clipped difference is
bounded by \(|D_t|\). For \(s<t\), conditional centring gives
\[
 A(t)-A(s)=\mathbb E B_\Phi(X_t,X_s)\ge0.
\]
The same identity holds for either ordered pair of adjacent
variables \(X_{t-},X_t\) or \(X_t,X_{t+}\), where
\(X_{t\pm}=X_0+D_{t\pm}\), by the tower property and the Lipschitz
bound. Strict convexity detects almost sure equality. If the two
laws coincide, Lemma~\ref{thirteenth:nt:Banach-rigidity} gives
this equality as well. This proves the continuity assertions for
the variables at fixed times and their one-sided limits in probability.

To obtain a single version, adjoining all discontinuities of \(A\)
and both endpoints to a countable dense set gives a countable set
\(Q\). On \(Q\) the paths of \(D\) have both one-sided limits
simultaneously. Indeed approximate \(D_T\) by finite-valued \(Z_n\)
with \(L^1\) errors at most \(2^{-3n}\). Coordinatewise upcrossing
and the maximal inequality give one-sided limits on \(Q\) for
each finite-dimensional martingale of conditional expectations.
Doob's inequality gives
\[
 \mathbb P\left(\sup_{q\in Q}
 |D_q-\mathbb E[Z_n\mid\mathcal F_q]|>2^{-n}\right)\le 2^{-2n},
\]
so the convergence on \(Q\) is uniform almost surely.
Keep the original values on \(Q\) and take right limits from \(Q\)
elsewhere. A function with one-sided limits on a dense set retains
those limits under this extension, since bounds on an open one-sided
interval pass to all its interior right limits. The extension is
jointly measurable by deterministic step approximations from the
right and the countable corrections on \(Q\). On the exceptional
null set use the zero displacement throughout. At each fixed
\(t\notin Q\) the extension equals \(D_t\) almost surely by continuity
of \(A\). Thus it is adapted to the completed filtration and
preserves every finite-dimensional distribution. In any regulated
realization the path limits agree almost surely at fixed times with
the limits in probability already identified.

If \(A\) is right continuous, the original values at all points of
\(Q\) strictly before \(T\) equal their right limits simultaneously
almost surely. The norm-c\`adl\`ag assertion also follows from
Theorem~\ref{thirteenth:nt:finite-grid-L1}, which gives class D.
Conversely right-continuous paths imply weak right continuity.
\end{proof}

\begin{corollary}[A countable set of determining times]\label{cor:clockgrid}
Under condition \textup{(i)} of Theorem~\ref{th:regulated}, any
nested sequence of grids whose dense union contains both endpoints
and every right discontinuity of \(A\) gives the all-time optimal cost
for every endpoint cost in Corollary~\ref{thirteenth:nt:coercive-cost}.
\end{corollary}
\begin{proof}
Given any finite grid, approximate each missing time from above by
times of the union, keeping the other times fixed and preserving
order. For a finite bound on the nested minima, project minimizing
laws on sufficiently late grids to these approximating times.
Weak right continuity at each missing time gives tightness and the
required limiting marginals. The endpoint laws have remained fixed,
so \eqref{thirteenth:nt:localized-grid-control} passes the martingale
constraints to the limit. Lower semicontinuity bounds the grid
minimum by the nested supremum. The opposite inequality follows by
inclusion, which also settles an infinite nested supremum.
\end{proof}

\begin{remark}\label{thirteenth:nt:affine-reduced-target}
For the positive affine excess under the base compensated field
condition, the remaining all-time existence problem has therefore
been reduced to a uniform \emph{first-moment} bound for the terminal
displacement of compatible finite-grid realizations.  The existence
of a common superlinear increment bound need not be established in
advance.  The endpoint-calibrated Bregman potential gives all the
localized uniform integrability needed for compactness.  The
harmonic finite-grid lower bound in
\eqref{twelfth:nt:harmonic-grid} remains a genuine obstruction for
general weakly continuous families.
\end{remark}

\subsection{A common background can reduce the cost of simultaneous refinement}
\label{thirteenth:nt:multitime-cancellation}

For three positive measures of the same finite mass on
\(\mathbb R^2\), let
\(\mathcal C_q(\rho_0,\rho_1,\rho_2)\) be the infimum of
\[
 \int\|x_2-x_0\|_q\,dP(x_0,x_1,x_2)
\]
over finite path measures with these marginals and the martingale
conditions at both transitions.  The cost is not normalized by the
common mass.  Define the corresponding two-time cost in the same way.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{multitime-common-background.pdf}
\caption{The finite supports in the simultaneous cancellation obstruction.
Blue points and labels give the three original probability laws.
The orange circle marks the same added unit atom $a=(1,2)$ at every
time. The augmented path law has one removable unit at $(a,a)$ in
its endpoint projection, while its prescribed middle marginal prevents
removing that unit as a stationary path. The exact Euclidean cost gap
is $(21-13\sqrt2)/180$; the path table and predictable dual inequalities
prove both optima.}
\label{thirteenth:nt:cancellation-figure}
\end{figure}

\begin{theorem}[Failure of simultaneous background cancellation]
\label{thirteenth:nt:cancellation-counterexample}
There are three finitely supported probability laws
\(\rho_0,\rho_1,\rho_2\) on \(\mathbb R^2\) and a point \(a\) such that
\begin{align}
 \mathcal C_2(\rho_0,\rho_1,\rho_2)
   &=\frac{159\sqrt2+22\sqrt5+21}{180},
       \label{thirteenth:nt:Euclidean-original-cost}\\
 \mathcal C_2(\rho_0+\delta_a,\rho_1+\delta_a,\rho_2+\delta_a)
   &=\frac{172\sqrt2+22\sqrt5}{180}.
       \label{thirteenth:nt:Euclidean-augmented-cost}
\end{align}
The latter value is also the two-time minimum for both
\((\rho_0,\rho_2)\) and
\((\rho_0+\delta_a,\rho_2+\delta_a)\).
Thus adding one common atom decreases the unnormalized three-time
Euclidean endpoint cost by
\begin{equation}\label{thirteenth:nt:Euclidean-cancellation-gap}
 \frac{21-13\sqrt2}{180}>0.
\end{equation}
For the same laws and the maximum norm,
\[
 \mathcal C_\infty(\rho_0,\rho_1,\rho_2)=\frac{56}{45},
 \qquad
 \mathcal C_\infty(\rho_0+\delta_a,\rho_1+\delta_a,\rho_2+\delta_a)
 =\frac65,
\]
and both two-time endpoint minima are \(6/5\).  The decrease is
\(2/45\).  Every displayed minimum is attained.
\end{theorem}
\begin{proof}
Use the following points:
\[
 \begin{gathered}
 a=(1,2),\quad b=(2,1),\quad
 u=(0,2),\quad v=(0,3),\quad w=(1,1),\\
 z=(2,2),\quad r=(3,0),\quad c=(0,1),\quad g=(3,3).
 \end{gathered}
\]
The marginal laws are
\begin{align*}
 \rho_0&=\tfrac35\delta_a+\tfrac25\delta_b,\\
 \rho_1&=\tfrac3{10}\delta_u+\tfrac1{15}\delta_v
       +\tfrac1{15}\delta_w+\tfrac{11}{30}\delta_z
       +\tfrac15\delta_r,\\
 \rho_2&=\tfrac{11}{60}\delta_c+\tfrac{19}{60}\delta_v
       +\tfrac1{10}\delta_b+\tfrac5{18}\delta_r
       +\tfrac{11}{90}\delta_g.
 \end{align*}

The tables give optimal path measures for both norms in units of
\(1/360\).  Their total masses are one and two, respectively;
omitted entries are zero.
\begin{equation}\label{thirteenth:nt:cancellation-primal-table}
\begin{array}{ccc|r@{\qquad\qquad}ccc|r}
 \multicolumn{4}{c}{\text{Original marginals}}&
 \multicolumn{4}{c}{\text{Each marginal plus }\delta_a}\\
 x_0&x_1&x_2&360P&x_0&x_1&x_2&360Q\\ \hline
 a&u&c&45&a&u&c&54\\
 a&u&v&45&a&u&v&54\\
 a&v&v&24&a&v&v&24\\
 a&z&v&29&a&w&c&12\\
 a&z&b&3&a&w&a&6\\
 a&z&r&28&a&w&r&6\\
 a&z&g&30&a&a&a&288\\
 a&r&r&12&a&z&a&66\\
 b&u&c&9&a&z&r&22\\
 b&u&v&9&a&z&g&44\\
 b&w&c&12&b&a&v&36\\
 b&w&b&12&b&a&b&36\\
 b&z&v&7&b&r&r&72\\
 b&z&b&21&&&&\\
 b&z&g&14&&&&\\
 b&r&r&60&&&&
\end{array}
\end{equation}
Summing the entries gives the stated marginals.  Within every
initial-state block, the middle barycentre is the initial state.
Within every two-state prefix block, the terminal barycentre is the
middle state.  Thus these are martingale path measures.
Direct evaluation of their endpoint costs gives the four claimed
values.  The lower bounds below prove optimality.

Write \(S_1=\{u,v,w,z,r\}\),
\(S_2=\{c,v,b,r,g\}\), and
\(G_q(\zeta)=\|\zeta-a\|_q\).
For \(q=\infty,2\), define the following scalar \(F_q\), vector
\(L_q\), and vectors \(H_q(y)\):
\[
\begin{array}{c|c|c}
 &q=\infty&q=2\\ \hline
 F_q&-\frac13&\frac14-\frac{7\sqrt2}{12}\\
 L_q&(-\frac23,0)&
       (-\frac12-\frac{\sqrt2}{6},-\frac14+\frac{\sqrt2}{4})\\
 H_q(u)=H_q(v)&(-1,0)&(-1,-1+\sqrt2)\\
 H_q(w)=H_q(r)&(-1,-1)&(-1,-1)\\
 H_q(z)&(-\frac13,\frac23)&(-\frac{\sqrt2}{3},\frac{2\sqrt2}{3})
\end{array}
\]
For every \(x\in\{a,b\}\), \(y\in S_1\), and \(\zeta\in S_2\),
\begin{align}
 \|\zeta-x\|_q\ \ge\;&G_q(\zeta)
       +F_q\bigl(\mathbf1_{\{x=b\}}+\mathbf1_{\{y=w\}}\bigr)
       \notag\\
 &+\mathbf1_{\{x=b\}}
       \bigl[L_q\cdot(y-b)+H_q(y)\cdot(\zeta-y)\bigr].
       \label{thirteenth:nt:cancellation-original-dual}
\end{align}
This is a finite pointwise inequality on the displayed supports.
It can be checked directly by substituting the five possible
terminal points.  The following derivation also explains the
middle-state constraint responsible for it.

For the maximum norm, put
\[
 h_\infty(c,v,b,r,g)=(0,1,0,0,2).
\]
At the middle states \(u,v,w,z,r\), the affine lower bounds for
the expected value of this terminal test are respectively
\[
 \tfrac12,\quad1,\quad0,\quad\tfrac56,\quad0.
\]
For \(u,v\), the affine minorant is
\((\zeta_2-1)/2\); for \(w,r\), use zero; and for \(z\), use
\[
 -\tfrac32+\tfrac13\zeta_1+\tfrac56\zeta_2.
\]
Each minorant is below \(h_\infty\) at every terminal point.
The resulting middle-state values equal
\[
 -\tfrac12+\tfrac16y_1+\tfrac12y_2
       -\tfrac16\mathbf1_{\{y=w\}}.
\]
Combine these facts with
\[
 \|\zeta-b\|_\infty-G_\infty(\zeta)
      =2h_\infty(\zeta)+2-\zeta_1-\zeta_2,
\]
and bound
\(-\mathbf1_{\{x=b,y=w\}}/3\ge-\mathbf1_{\{y=w\}}/3\).
This proves \eqref{thirteenth:nt:cancellation-original-dual}
for \(q=\infty\).

For the Euclidean norm, put
\[
 h_2(c,v,b,r,g)=(0,2\sqrt2,0,0,3+\sqrt2).
\]
The affine minorants are
\(\sqrt2(\zeta_2-1)\) at \(u,v\), zero at \(w,r\), and
\[
 -3+(1-\tfrac{\sqrt2}{3})\zeta_1
       +(1+\tfrac{2\sqrt2}{3})\zeta_2
\]
at \(z\).  Their values at the respective middle points are
\[
 \sqrt2,\quad2\sqrt2,\quad0,\quad
       1+\tfrac{2\sqrt2}{3},\quad0.
\]
These five values dominate \(A(y)-k\mathbf1_{\{y=w\}}\), where
\[
 \begin{aligned}
 A(y)&=-\tfrac32+\tfrac{\sqrt2}{2}
       +(\tfrac12-\tfrac{\sqrt2}{6})y_1
       +(\tfrac34+\tfrac{\sqrt2}{4})y_2,\\
 k&=\tfrac{7\sqrt2-3}{12}>0.
 \end{aligned}
\]
Equality holds except possibly at \(v\), where the difference is
\(3(\sqrt2-1)/4>0\).  Combine these inequalities with
\[
 \|\zeta-b\|_2-G_2(\zeta)
       =h_2(\zeta)+3-\sqrt2-\zeta_1-\zeta_2,
\]
and use
\(-k\mathbf1_{\{x=b,y=w\}}\ge-k\mathbf1_{\{y=w\}}\).
The result is again
\eqref{thirteenth:nt:cancellation-original-dual}.

Integrate \eqref{thirteenth:nt:cancellation-original-dual} against
any admissible original path measure.  The two predictable linear
terms vanish by the martingale conditions, leaving the bound
\[
 \rho_2(G_q)+F_q\bigl(\rho_0\{b\}+\rho_1\{w\}\bigr).
\]
Now
\[
 \rho_0\{b\}+\rho_1\{w\}=\tfrac7{15},\qquad
 \rho_2(G_\infty)=\tfrac75,\qquad
 \rho_2(G_2)=\tfrac{52\sqrt2}{45}+\tfrac{11\sqrt5}{90}.
\]
The resulting lower bounds are \(56/45\) and
\((159\sqrt2+22\sqrt5+21)/180\), matching the original table.

For the endpoint minima, let
\[
\begin{array}{c|c|c|c}
 q&R_q&S_q&K_q\\ \hline
 \infty&\frac13&\frac23&(-\frac23,0)\\
 2&\frac{\sqrt2}{3}&\frac{2\sqrt2}{3}&
       (-1+\frac{\sqrt2}{3},-1+\sqrt2)
\end{array}
\]
For \(x\in\{a,b\}\) and \(\zeta\in S_2\cup\{a\}\), direct
substitution gives
\begin{equation}\label{thirteenth:nt:cancellation-endpoint-dual}
 \|\zeta-x\|_q\ge
 G_q(\zeta)-R_q\mathbf1_{\{x=b\}}-S_q\mathbf1_{\{\zeta=b\}}
 +\mathbf1_{\{x=b\}}K_q\cdot(\zeta-b).
\end{equation}
The extra atom \(a\) contributes zero to both marginal tests.
Integration therefore gives the same endpoint lower bound before
and after adding it:
\[
 \rho_2(G_q)-\tfrac25R_q-\tfrac1{10}S_q
 =
 \begin{cases}
 6/5,&q=\infty,\\
 (172\sqrt2+22\sqrt5)/180,&q=2.
 \end{cases}
\]
These bounds also apply to every three-time augmented path measure.
The augmented table attains them.  Its endpoint projection has
exactly one unit of mass at \((a,a)\); removing this diagonal mass
gives an original two-time martingale coupling with the same cost.
Thus both endpoint minima are attained at these values.
Finally \(21-13\sqrt2>0\), since \(21^2>2\cdot13^2\), and the
maximum-norm difference is \(56/45-6/5=2/45\).
\end{proof}

\begin{remark}\label{thirteenth:nt:affine-cancellation-gap}
This obstruction has finite support and finite moments of every
order.  It rules out the general assertion that a common background
can be cancelled simultaneously from a martingale family without
increasing its terminal first-moment cost.  The obstruction does
not decide the base-only affine realization problem.

The raw affine survival process has an additional property absent
from this example.  Starting from \(T_sx=x+sV(x)\), it follows
\(x+tV(x)\) with survival probability \(s/t\), makes one backward
jump to \(x\) at death, and then stays there.  Every one of its
sample paths lies on one affine line.  Its marginals are
\(m/s+\nu_t\), and its direct terminal \emph{compensated} jump
budget is controlled by the base field integral even when the
expected large-jump variation across time contains the logarithmic
term.  A successful cancellation theorem for the affine
target must exploit this stronger path structure, or another
consequence of the affine excess identity; common background and
martingale marginals alone do not preserve the terminal cost.
\end{remark}

\section{Construction for arbitrary probability sources}\label{sec:construction}

\subsection{Field estimates without moment assumptions}\label{sec:n1}

We first allow a finite positive source of mass \(M\). The kernel belongs locally to \(L^p\) whenever \(1\le p<\beta\). Splitting it at radius one gives a near part in global \(L^p\) and a bounded far part. Minkowski's inequality therefore proves that its absolute convolution is finite almost everywhere and that \(g_\mu\in L^p_{\mathrm{loc}}\). Its distributional divergence is \(\mu\), because \(\operatorname{div}K_d=\delta_0\).

There is an explicit global distribution estimate: \begin{equation}\label{eq:n:1.1}
\bigl|\{x:|g_\mu(x)|>\ell\}\bigr|
\le A_d M^\beta\ell^{-\beta},\qquad
A_d=2\left(\frac2{s_d}\right)^{1/(d-1)}.
\end{equation} Indeed, set \(r=(2M/(s_d\ell))^{1/(d-1)}\). The convolution of the part of the kernel outside \(B_r\) is at most \(\ell/2\). Since \[
\int_{B_r}|K_d(x)|\,dx=r,
\] the convolution of the near part has \(L^1\)-norm at most \(Mr\). Chebyshev's inequality gives \eqref{eq:n:1.1}.

If probabilities \(\mu_j\) converge weakly to \(\mu\), then \begin{equation}\label{eq:n:1.2}
g_{\mu_j}\longrightarrow g_\mu
\quad\hbox{in }L^p(B_R),\qquad 1\le p<\beta.
\end{equation} For a complete justification, the map \[
y\longmapsto K_d(\,\cdot-y\,)|_{B_R}
\] is bounded and continuous into \(L^p(B_R)\), and tends to zero in that Banach space as \(|y|\to\infty\). Translation continuity proves continuity near finite \(y\), and the estimate \(|K_d(x-y)|\le [s_d(|y|-R)^{d-1}]^{-1}\) proves decay. Its range, with zero added, is compact. A finite cover of that range and a continuous partition of unity uniformly approximate the map by finite sums of fixed vectors multiplied by bounded continuous scalar functions. Weak convergence of the source measures gives convergence of the integrals of those approximants, and then \eqref{eq:n:1.2}.

The distribution estimate also controls all remote preimages. For \(L>R\), \begin{equation}\label{eq:n:1.3}
\begin{split}
&\bigl|\{x:|x|>L,\ |T_t^\mu(x)|\le R\}\bigr|\\
&\hspace{15mm}\le A_d\left(\frac{tM}{L-R}\right)^\beta.
\end{split}
\end{equation} The inclusion follows from \(t|g_\mu(x)|\ge|x|-|T_t^\mu(x)|>L-R\). In particular, \((T_t^\mu)_\#dx\) is locally finite.

If \(t_j\to t>0\) and \(\mu_j\Rightarrow\mu\), \eqref{eq:n:1.2} gives convergence in measure of the maps on each fixed ball. A bounded continuous target test then converges in \(L^1\) over that ball. Estimate \eqref{eq:n:1.3} controls the remaining inputs uniformly. Hence \begin{equation}\label{eq:n:1.4}
(T_{t_j}^{\mu_j})_\#dx\longrightarrow(T_t^\mu)_\#dx
\quad\hbox{vaguely}.
\end{equation}

\subsection{Positivity before the mass calculation}\label{sec:n2}

First let \(\mu=\rho\,dx\), where \(\rho\ge0\) is smooth and compactly supported. Use \[
\Gamma_2(x)=\frac1{2\pi}\log|x|,
\qquad \Gamma_d(x)=-\frac{|x|^{2-d}}{(d-2)s_d}\quad(d\ge3),
\] so that \(\Delta\Gamma_d=\delta_0\). Let \(u=\Gamma_d*\rho\); then \(\nabla u=g_\mu\). For a target \(y\), the function \[
F_y(x)=\tfrac12|x-y|^2-tu(x)
\] is coercive. The potential decays at infinity in dimension at least three and grows at most logarithmically in the plane. At a global minimum, \[
T_t^\mu(x)=y,
\qquad DT_t^\mu(x)=I-tD^2u(x)\succeq0.
\] If \(y\) is a regular value, the latter matrix is positive definite. Its trace is \(d-t\rho(x)\le d\), so the arithmetic-geometric mean inequality yields \begin{equation}\label{eq:n:2.1}
0<\det DT_t^\mu(x)\le1.
\end{equation} Sard's theorem makes the set of critical target values null. The area formula expresses the density contributed by regular preimages as a sum of reciprocals of absolute Jacobians. At least one summand is at least one by \eqref{eq:n:2.1}; mass from critical preimages is positive. Consequently \begin{equation}\label{eq:n:2.2}
(T_t^\mu)_\#dx\ge dx.
\end{equation}

Approximate an arbitrary probability weakly by smooth compactly supported probabilities. Equation \eqref{eq:n:1.4} passes \eqref{eq:n:2.2} to the limit. Thus \begin{equation}\label{eq:n:2.3}
\sigma_t[\mu]:=(T_t^\mu)_\#dx-dx
\end{equation} is a positive Radon measure for every probability source. Its total mass has not yet been assumed or calculated.

\subsection{Two elementary remainder bounds}\label{sec:n3}

Let \(z\ge0\) be a measurable function with \[
|\{z>\ell\}|\le A\ell^{-\beta}.
\] If \(1<\beta<2\), splitting at \(b/a\) gives \begin{equation}\label{eq:n:3.1}
\int\min(az^2,bz)\,dx
\le C_\beta A a^{\beta-1}b^{2-\beta},
\end{equation} where, for example, \(C_\beta=2/(2-\beta)+\beta/(\beta-1)\) suffices. The two estimates used here are \begin{equation}\label{eq:n:3.2}
\int_{z\le r}z^2\,dx\le\frac{2A}{2-\beta}r^{2-\beta},
\qquad
\int_{z>r}z\,dx\le\frac{A\beta}{\beta-1}r^{1-\beta}.
\end{equation}

At the endpoint \(\beta=2\), let \(E\) have volume \(V<\infty\). Using the bound \(\min(V,A\ell^{-2})\) for the distribution function on \(E\) gives \begin{equation}\label{eq:n:3.3}
\int_E\min(az^2,bz)\,dx
\le C A a\left[1+\log_+\left(\frac{b\sqrt V}{a\sqrt A}\right)\right].
\end{equation} To see this directly when \(b/a\ge\sqrt{A/V}\), integrate \(2\ell\min(V,A\ell^{-2})\) up to \(b/a\), and use the second estimate in \eqref{eq:n:3.2}, with \(\beta=2\), for the remaining tail. When \(b/a<\sqrt{A/V}\), the bound \(b\int_Ez\le2b\sqrt{AV}\le2Aa\) proves \eqref{eq:n:3.3}.

For a compactly supported Lipschitz test \(h\), define \begin{equation}\label{eq:n:3.4}
R_t^\mu[h](x)=h(x-tg_\mu(x))-h(x)
+t\nabla h(x)\cdot g_\mu(x)
\end{equation} at differentiability points. Every term in the compact-test identity \begin{equation}\label{eq:n:3.5}
\int h\,d\sigma_t[\mu]
=t\int h\,d\mu+\int R_t^\mu[h](x)\,dx
\end{equation} is finite. Indeed, the two composition terms are integrable by local finiteness of the pushforward, and the gradient term is integrable by local integrability of the field. The equation follows from \(\operatorname{div}g_\mu=\mu\). To extend that distributional equation to compact Lipschitz tests, mollify them: the functions converge uniformly, while their gradients are uniformly bounded and converge almost everywhere. Dominated convergence applies against the locally integrable field.

\subsection{Exact mass with no source moment}\label{sec:n4}

Choose a smooth radial \(\theta\) with values in \([0,1]\), equal to one on \(B_1\), zero outside \(B_2\), and nonincreasing in the radius. Put \(\theta_R(x)=\theta(x/R)\), so that \(\theta_R\uparrow1\). Taylor's theorem and the Lipschitz bound give \begin{equation}\label{eq:n:4.1}
|R_t^\mu[\theta_R](x)|
\le C\min\left(\frac{t^2|g_\mu(x)|^2}{R^2},
\frac{t|g_\mu(x)|}{R}\right).
\end{equation}

For \(d>2\), \eqref{eq:n:1.1} and \eqref{eq:n:3.1} imply \begin{equation}\label{eq:n:4.2}
\int|R_t^\mu[\theta_R]|\,dx
\le C_d(t/R)^\beta\longrightarrow0.
\end{equation} For \(d=2\), use \eqref{eq:n:3.3} on \(B_{3R}\). The bound there is \begin{equation}\label{eq:n:4.3}
\frac{C_dt^2}{R^2}
\left[1+\log_+\left(\frac{R^2}{t}\right)\right].
\end{equation} Outside \(B_{3R}\), the cutoff and its gradient vanish. A nonzero remainder requires \(|T_t^\mu(x)|\le2R\), hence \(|g_\mu(x)|>R/t\). The remaining integral is at most \(A_d(t/R)^2\) by \eqref{eq:n:1.1}. Thus the integral of the remainder tends to zero in the plane as well.

Apply \eqref{eq:n:3.5} with \(h=\theta_R\) and use monotone convergence on its first two terms. The result is \begin{equation}\label{eq:n:4.4}
\sigma_t[\mu](\mathbb R^d)=t.
\end{equation} Therefore \begin{equation}\label{eq:n:4.5}
\boxed{\quad
(T_t^\mu)_\#dx=dx+t\nu_t[\mu],\qquad
\nu_t[\mu]\in\mathcal P(\mathbb R^d).
\quad}
\end{equation} This proves the construction in Theorem~\ref{thm:main}. For every finite-volume Borel set \(E\), it also gives \begin{equation}\label{eq:n:4.6}
0\le |(T_t^\mu)^{-1}E|-|E|
=t\nu_t[\mu](E)\le t.
\end{equation}

\section{The convex remainder and joint source--time comparison}\label{sec:comparison}

\subsection{The convex identity before any first-moment estimate}\label{sec:n5}

Let \(f\ge0\) be convex and globally Lipschitz. Its remainder \eqref{eq:n:3.4} is nonnegative. Set \(f_R=\theta_Rf\). The exact product identity is \begin{equation}\label{eq:n:5.1}
\begin{split}
R_t^\mu[f_R](x)={}&\theta_R(x)R_t^\mu[f](x)\\
&+[\theta_R(T_t^\mu x)-\theta_R(x)]
[f(T_t^\mu x)-f(x)]\\
&+f(x)[\theta_R(T_t^\mu x)-\theta_R(x)
+t\nabla\theta_R(x)\cdot g_\mu(x)].
\end{split}
\end{equation} Denote the sum of the last two lines by \(E_R(x)\). Since \(|f(x)|\le C_f(1+|x|)\), on \(B_{3R}\), for \(R\ge1\), \begin{equation}\label{eq:n:5.2}
|E_R(x)|\le C_f
\min\left(\frac{t^2|g_\mu(x)|^2}{R},\ t|g_\mu(x)|\right).
\end{equation} The first error uses \(|\theta_R(Tx)-\theta_R(x)|\le\min(Ct|g|/R,1)\); the second uses \eqref{eq:n:4.1} and \(|f(x)|\le C_fR\).

Outside \(B_{3R}\), the two errors combine exactly to \begin{equation}\label{eq:n:5.3}
E_R(x)=\theta_R(T_t^\mu x)f(T_t^\mu x).
\end{equation} This is at most \(C_fR\), and it can be nonzero only if \(|g_\mu(x)|>R/t\). The exterior error integral is consequently at most \begin{equation}\label{eq:n:5.4}
C_fA_dt^\beta R^{1-\beta}.
\end{equation} For \(d>2\), \eqref{eq:n:3.1} bounds the integral in \eqref{eq:n:5.2} by the same order \(C_{d,f}t^\beta R^{1-\beta}\). For \(d=2\), \eqref{eq:n:3.3} instead gives \begin{equation}\label{eq:n:5.5}
\frac{C_{d,f}t^2}{R}
\left[1+\log_+\left(\frac{R^2}{t}\right)\right].
\end{equation} Both tend to zero. Thus \(\|E_R\|_1\to0\).

Use \eqref{eq:n:3.5} for \(f_R\). All of \(\theta_Rf\), \(\theta_RR_t^\mu[f]\), and the positive measures increase in the required monotone-convergence arguments. Equations \eqref{eq:n:5.1}--\eqref{eq:n:5.5} prove the extended identity \begin{equation}\label{eq:n:5.6}
\boxed{\quad
\int f\,d\nu_t[\mu]
=\int f\,d\mu+\frac1t\int R_t^\mu[f](x)\,dx.
\quad}
\end{equation} At this stage the nonnegative integrals may be infinite. There is no subtraction of two infinite integrals.

\subsection{One point source controls every convex Lipschitz remainder}\label{sec:n6}

Set \(\kappa_t=\nu_t[\delta_0]\). This law is rotationally invariant. For \(f(x)=|x|\) and \(a=t/s_d\), direct calculation gives \[
R_t^{\delta_0}[f](x)=2(a|x|^{1-d}-|x|)_+.
\] Its support is the ball of radius \(a^{1/d}\). Equation \eqref{eq:n:5.6} and polar integration yield \begin{equation}\label{eq:n:6.1}
\boxed{\quad
\int|z|\,\kappa_t(dz)
=\frac{2d}{d+1}\left(\frac t{s_d}\right)^{1/d}.
\quad}
\end{equation} In particular, \(\kappa_t\in\mathcal P_1\), and rotational invariance gives barycentre zero. This derives the first-moment fact needed below directly from the extended identity.

For a nonnegative convex \(L\)-Lipschitz test and any \(y\), translation covariance and \eqref{eq:n:5.6} now imply \begin{equation}\label{eq:n:6.2}
\int R_t^{\delta_y}[f](x)\,dx
=t\left[\int f(y+z)\,\kappa_t(dz)-f(y)\right]
\le tL\int|z|\,\kappa_t(dz).
\end{equation} At a differentiability point of \(f\), the function \[
h\longmapsto f(x-h)-f(x)+\nabla f(x)\cdot h
\] is nonnegative and convex. Since \(g_\mu(x)=\int K_d(x-y)\,\mu(dy)\), Jensen's inequality and Tonelli's theorem give \begin{equation}\label{eq:n:6.3}
0\le\int R_t^\mu[f]\,dx
\le\int\mu(dy)\int R_t^{\delta_y}[f]\,dx
\le tL\int|z|\,\kappa_t(dz).
\end{equation} Thus the remainder in \eqref{eq:n:5.6} is finite for \textbf{every} probability source. If merely \(\mu(f)<\infty\), without a full first moment, then \begin{equation}\label{eq:n:6.4}
\boxed{\quad
0\le\nu_t[\mu](f)-\mu(f)
\le\frac{2d}{d+1}\left(\frac t{s_d}\right)^{1/d}L.
\quad}
\end{equation} The constant is sharp, with equality for \(\mu=\delta_0\) and \(f=L|x|\).

For \(\mu\in\mathcal P_1\), applying \eqref{eq:n:5.6} to \(|x|\) first gives \(\nu_t[\mu]\in\mathcal P_1\). The cutoff argument then also applies to every convex Lipschitz test of either sign, by dominated convergence on the measure integrals. Affine tests have zero remainder, so all output laws have the barycentre of \(\mu\).

For an arbitrary probability source and a convex Lipschitz function of either sign, subtract an affine supporting function. The resulting function is nonnegative and has the same remainder, so that remainder is finite. Jensen's inequality applied to the original function, together with the point-source identity, then gives the bound with its original Lipschitz constant \(L\). This proves the compensated form of Theorem~\ref{thm:main}(iii).

\subsection{All nonnegative convex comparisons and arbitrary mixtures}\label{sec:n7}

For fixed \(x\), the function \(t\mapsto R_t^\mu[f](x)\) is convex, nonnegative, and zero at zero. Its quotient by \(t\) is increasing. Equation \eqref{eq:n:5.6} gives \begin{equation}\label{eq:n:7.1}
\mu(f)\le\nu_s[\mu](f)\le\nu_t[\mu](f),
\qquad 0\le s\le t,
\end{equation} where \(\nu_0[\mu]=\mu\). Equation \eqref{eq:n:6.3}, with its exact point-source identity, gives \begin{equation}\label{eq:n:7.2}
\nu_t[\mu](f)\le(\mu*\kappa_t)(f).
\end{equation}

Let \(\alpha\mapsto\mu_\alpha\) be a measurable probability kernel on a probability parameter space \((A,\pi)\), and set \(\bar\mu=\int\mu_\alpha\,\pi(d\alpha)\). Absolute integrability of the kernel at almost every spatial point gives \[
g_{\bar\mu}(x)=\int g_{\mu_\alpha}(x)\,\pi(d\alpha).
\] The same displacement Jensen inequality therefore proves \begin{equation}\label{eq:n:7.3}
\boxed{\quad
\nu_t[\bar\mu](f)
\le\int\nu_t[\mu_\alpha](f)\,\pi(d\alpha).
\quad}
\end{equation} There is no integrability condition on source first moments. Measurability of the output kernel follows either from the weak continuity proved in Section~\ref{sec:n9}, or directly by applying Tonelli to nonnegative compact target tests in the defining pushforward formula. All uses of Tonelli here concern nonnegative remainders; source expectations are added in the extended sense.

Every nonnegative lower semicontinuous convex function is the increasing limit of finite nonnegative maxima of affine minorants. Those approximants are convex and globally Lipschitz. Monotone convergence therefore extends \eqref{eq:n:7.1}--\eqref{eq:n:7.3} to every such function, including extended-valued convex functions. Consequently, for every probability source and every nonnegative lower semicontinuous convex \(f\), \begin{equation}\label{eq:n:7.4}
\boxed{\quad
\mu(f)\le\nu_s[\mu](f)\le\nu_t[\mu](f)
\le(\mu*\kappa_t)(f),\qquad0\le s\le t.
\quad}
\end{equation} On \(\mathcal P_1\), subtracting an affine lower support extends this to the usual convex order. The optimality of the convolution law is preserved: a law \(\lambda\in\mathcal P_1\) can replace \(\kappa_t\) for all \(\mathcal P_1\) sources precisely when \(\kappa_t\le_{\rm cx}\lambda\). Necessity uses \(\delta_0\), and sufficiency uses preservation of convex order under convolution.

\subsection{A joint inequality in the source and inverse time}\label{sec:n8}

The same remainder gives a stronger mixture statement. Let \(\lambda_i\ge0\), \(\sum_i\lambda_i=1\), let \(t_i>0\), and define \[
\mu_* =\sum_i\lambda_i\mu_i,
\qquad
t_* =\left(\sum_i\frac{\lambda_i}{t_i}\right)^{-1}.
\] Then, for every nonnegative lower semicontinuous convex test, \begin{equation}\label{eq:n:8.1}
\boxed{\quad
\nu_{t_*}[\mu_*](f)
\le\sum_i\lambda_i\nu_{t_i}[\mu_i](f)
\le\sum_i\lambda_i(\mu_i*\kappa_{t_i})(f).
\quad}
\end{equation}

To prove the first inequality for Lipschitz \(f\), write \(\tau_i=1/t_i\) and \[
\mathcal R_x(v)=f(x-v)-f(x)+\nabla f(x)\cdot v.
\] The perspective \((v,\tau)\mapsto\tau\mathcal R_x(v/\tau)\) is jointly convex for \(\tau>0\). Therefore \begin{equation}\label{eq:n:8.2}
\tau_*\mathcal R_x\left(\frac{\sum_i\lambda_i g_{\mu_i}(x)}{\tau_*}\right)
\le\sum_i\lambda_i\tau_i\mathcal R_x\left(\frac{g_{\mu_i}(x)}{\tau_i}\right),
\quad \tau_*=\sum_i\lambda_i\tau_i.
\end{equation} Integrating \eqref{eq:n:8.2} and adding the linear source expectation proves \eqref{eq:n:8.1} through \eqref{eq:n:5.6}. Increasing approximation gives all stated convex tests. The second inequality is \eqref{eq:n:7.2} componentwise.

The proof also gives arbitrary probability mixtures with measurable \(t_\alpha>0\), provided \[
0<\int t_\alpha^{-1}\,\pi(d\alpha)<\infty.
\] No source-moment assumption or upper bound on the times is required; the right side is allowed to be infinite. Measurability follows from the joint weak continuity in Section~\ref{sec:n9}.

Taking all sources equal shows that \[
\tau\longmapsto\nu_{1/\tau}[\mu](f)
\] is convex on \((0,\infty)\), in the extended sense. Taking all times equal recovers source Jensen. Equation \eqref{eq:n:8.1} permits different component times and gives convolution bounds with component-dependent scales.

For example, whenever each component has a valid convex Lipschitz gap bound \(c_i t_i^{1/d}\), minimizing \(\sum_i\lambda_i c_i t_i^{1/d}\) subject to \(\sum_i\lambda_i/t_i=1/t\) gives \begin{equation}\label{eq:n:8.3}
t^{1/d}\left(\sum_i\lambda_i c_i^{d/(d+1)}\right)^{(d+1)/d}.
\end{equation} For positive \(c_i\), the optimizer satisfies \(t_i^{-1}\propto c_i^{d/(d+1)}\); zero coefficients are obtained by a limiting argument. This is a consequence of the joint inequality whenever such component-specific estimates are available.

\section{Weak continuity and the universal scaling limit}\label{sec:continuity}

\subsection{Joint weak continuity and universal scaling}\label{sec:n9}

At positive times, \eqref{eq:n:1.4} and the exact mass imply \begin{equation}\label{eq:n:9.1}
\nu_{t_j}[\mu_j]\Rightarrow\nu_t[\mu]
\quad\hbox{if }t_j\to t>0\hbox{ and }\mu_j\Rightarrow\mu.
\end{equation} Indeed, vague convergence of probability measures to a probability is weak convergence.

At zero, fix \(h\in C_c^2\). Equation \eqref{eq:n:3.5} gives \begin{equation}\label{eq:n:9.2}
\nu_t[\mu](h)-\mu(h)=\frac1t\int R_t^\mu[h](x)\,dx.
\end{equation} For \(d>2\), the global bound \[
|R_t^\mu[h]|\le
\min\left(\tfrac12\|D^2h\|_\infty t^2|g_\mu|^2,
2\operatorname{Lip}(h)t|g_\mu|\right)
\] and \eqref{eq:n:3.1} bound the right side of \eqref{eq:n:9.2} by \(C_{d,h}t^{\beta-1}\), uniformly in the source. In the plane, apply \eqref{eq:n:3.3} on a fixed ball containing the support with a surrounding margin. Outside it, a nonzero composition term requires \(|g_\mu|>c_h/t\). The combined bound is \begin{equation}\label{eq:n:9.3}
|\nu_t[\mu](h)-\mu(h)|
\le C_h t[1+\log_+(1/t)],\qquad0<t\le1.
\end{equation} Both bounds tend to zero uniformly in \(\mu\). Thus \(t_j\to0\) and \(\mu_j\Rightarrow\mu\) imply vague, hence weak, convergence to \(\mu\). This proves joint weak continuity on the whole stated domain.

For \(D_r(x)=rx\), homogeneity and a change of variables in \eqref{eq:n:4.5} yield \begin{equation}\label{eq:n:9.4}
\nu_t[(D_r)_\#\mu]=(D_r)_\#\nu_{t/r^d}[\mu].
\end{equation} Consequently \begin{equation}\label{eq:n:9.5}
(D_{t^{-1/d}})_\#\nu_t[\mu]
=\nu_1[(D_{t^{-1/d}})_\#\mu].
\end{equation} Every probability satisfies \((D_r)_\#\mu\Rightarrow\delta_0\) as \(r\downarrow0\), by dominated convergence against bounded continuous tests. Joint weak continuity therefore proves \begin{equation}\label{eq:n:9.6}
\boxed{\quad
(D_{t^{-1/d}})_\#\nu_t[\mu]\Rightarrow\kappa_1
\quad(t\to\infty)
\quad\hbox{for every }\mu\in\mathcal P(\mathbb R^d).
\quad}
\end{equation}

\section{The point-source law}\label{sec:kernel}

\subsection{The point-source kernel in every dimension}\label{sec:radial-kernel}

Put \(a=t/s_d\). The point-source map is \[
T_t(x)=\left(1-\frac a{|x|^d}\right)x.
\] Its radial function \(h(r)=r-ar^{1-d}\) is strictly increasing from \(-\infty\) to \(+\infty\), since \[
h'(r)=1+(d-1)ar^{-d}>0.
\] For \(R>0\), let \(r_+(R),r_-(R)>0\) be the unique solutions of \[
h(r_+)=R,\qquad h(r_-)=-R.
\] The inverse image of the ball \(B_R\) is the annulus \(r_-<|x|<r_+\). Hence \begin{equation}\label{eq:e:1.1}
\boxed{\quad
\kappa_t(B_R)=\frac{r_+(R)^d-r_-(R)^d-R^d}{da}.
\quad}
\end{equation} This gives a one-dimensional description of the universal kernel. It is rotationally invariant, has mean zero, and satisfies \[
\kappa_t=(x\mapsto t^{1/d}x)_\#\kappa_1.
\]

The large-radius expansions are \[
r_+^d=R^d+da-\frac{d(d-1)}2a^2R^{-d}+O(R^{-2d}),
\] and \[
r_-^d=a^{d/(d-1)}R^{-d/(d-1)}(1+o(1)).
\] Consequently, for \(d>2\), \begin{equation}\label{eq:e:1.2}
\kappa_t(\mathbb R^d\setminus B_R)
\sim \frac1d a^{1/(d-1)}R^{-d/(d-1)}.
\end{equation} For \(d=2\), the two contributions have the same order and their sum is \begin{equation}\label{eq:e:1.3}
\kappa_t(\mathbb R^2\setminus B_R)\sim aR^{-2}.
\end{equation} Thus \begin{equation}\label{eq:e:1.4}
\int |x|^q\,\kappa_t(dx)<\infty
\quad\Longleftrightarrow\quad
0\le q<\frac d{d-1}.
\end{equation} The endpoint moment diverges.

\subsection{Closed form in the plane}\label{sec:planar-kernel}

For \(d=2\), \(a=t/(2\pi)\), and \[
r_\pm(R)=\frac{\sqrt{R^2+4a}\pm R}{2}.
\] Thus \begin{equation}\label{eq:e:3.1}
\boxed{\quad
\kappa_t(B_R)
=\frac{R\sqrt{R^2+4a}-R^2}{2a}.
\quad}
\end{equation} The radial survival function is \begin{equation}\label{eq:e:3.2}
1-\kappa_t(B_R)
=\frac{(\sqrt{R^2+4a}-R)^2}{4a}.
\end{equation} The probability density with respect to planar Lebesgue measure, for \(y\ne0\), is \begin{equation}\label{eq:e:3.3}
\boxed{\quad
\frac1{2\pi a}
\left(\frac{|y|^2+2a}{|y|\sqrt{|y|^2+4a}}-1\right).
\quad}
\end{equation} There is no atom at zero. This density integrates to one; its first radial moment is \(4\sqrt a/3\), and its second moment is infinite. The unnormalized first term in parentheses is the familiar point-lens total magnification formula. The use here is as the optimal universal convolution bound for the excess transform.

\section{Exact moments and sharp moment increments}\label{sec:moments}

\subsection{Exact moments of the universal law}\label{sec:gamma}

For \(1\le q<\beta\), define \begin{equation}\label{eq:m:2.1}
C_{d,q}=\frac{\Gamma(q+1)}d
\left[
\frac{\Gamma(1-q+q/d)}{\Gamma(2+q/d)}
+\frac{\Gamma(-1-q/d)}{\Gamma(q-q/d)}
\right].
\end{equation} Both displayed summands are positive. Equivalently, with \(b=q/d\) and \(\alpha=q-q/d\), \begin{equation}\label{eq:m:2.2}
C_{d,q}=
\frac{\Gamma(q+1)\Gamma(1-\alpha)}{d\Gamma(2+b)}
\left(1+\frac{\sin(\pi\alpha)}{\sin(\pi b)}\right).
\end{equation} Then \begin{equation}\label{eq:m:2.3}
\boxed{\displaystyle
\int |y|^q\,\kappa_t(dy)
=C_{d,q}\left(\frac t{s_d}\right)^{q/d}.}
\end{equation} For \(q=1\), this reduces to \(C_{d,1}=2d/(d+1)\). In the plane, \begin{equation}\label{eq:m:2.4}
C_{2,q}=\frac{\Gamma(q+1)\Gamma(1-q/2)}{\Gamma(2+q/2)}.
\end{equation}

\subsubsection{Proof of the integral}\label{proof-of-the-integral}

The convex-remainder identity applies directly to Lipschitz convex tests. For \(1\le q<\beta\), apply it first to the convex Lipschitz approximants \[
f_R(x)=\begin{cases}
|x|^q,&|x|\le R,\\
qR^{q-1}|x|-(q-1)R^q,&|x|>R.
\end{cases}
\] They increase to \(|x|^q\). For \(S>R\), the difference \(f_S-f_R\) is convex: as a radial function it is zero up to radius \(R\), has nonnegative increasing radial derivative between \(R\) and \(S\), and has constant nonnegative radial derivative beyond \(S\). Therefore its convex remainder is nonnegative, so the remainders of \(f_R\) increase. The same conclusion for \(q=1\) is immediate. Thus the identity holds for \(|x|^q\).

Put \(a=t/s_d\). Polar coordinates give \begin{equation}\label{eq:m:2.5}
t\int |y|^q\,\kappa_t(dy)
=s_d\int_0^\infty
\left[|r-ar^{1-d}|^q-r^q+qa r^{q-d}\right]r^{d-1}\,dr.
\end{equation} The substitution \(u=r^d/a\) yields \[
\int |y|^q\,\kappa_t(dy)
=\frac{a^{q/d}}d I_{d,q},
\] where \begin{equation}\label{eq:m:2.6}
I_{d,q}=\int_0^\infty
\left[|u-1|^q u^{-\alpha}-u^b+q u^{b-1}\right]du.
\end{equation} On \((0,1)\), the integral is \begin{equation}\label{eq:m:2.7}
B(1-\alpha,q+1)-\frac1{b+1}+\frac qb.
\end{equation} In the remaining integral substitute \(v=1/u\). It becomes \begin{equation}\label{eq:m:2.8}
\int_0^1[(1-v)^q-1+qv]v^{-b-2}\,dv.
\end{equation} Twice integrating by parts gives, initially for \(q>1\), \begin{equation}\label{eq:m:2.9}
\begin{aligned}
\eqref{eq:m:2.8}
&=\frac1{b+1}-\frac qb
+\frac{q(q-1)}{b(b+1)}B(1-b,q-1)\\
&=\frac1{b+1}-\frac qb+B(-b-1,q+1).
\end{aligned}
\end{equation} The boundary terms at zero vanish because \(b<1\); the terms at one have the indicated finite values. For \(q=1\), \eqref{eq:m:2.8} vanishes and the right side of \eqref{eq:m:2.9} does too. Here the beta function with a negative first argument denotes its gamma-function expression; the first line of \eqref{eq:m:2.9} uses only a convergent ordinary beta integral. Adding \eqref{eq:m:2.7} and \eqref{eq:m:2.9} proves \eqref{eq:m:2.1} and \eqref{eq:m:2.3} throughout \(1\le q<\beta\). Formula \eqref{eq:m:2.2} follows from Euler's reflection identity.

The point-source formula \[
C_{d,q}=\frac{\Gamma(q+1)}d
\left[
\frac{\Gamma(1-q+q/d)}{\Gamma(2+q/d)}
+\frac{\Gamma(-1-q/d)}{\Gamma(q-q/d)}
\right]
\] extends to every \(0<q<\beta\), and \begin{equation}\label{eq:n:18.11}
\int|x|^q\,\kappa_t(dx)
=C_{d,q}\left(\frac t{s_d}\right)^{q/d}.
\end{equation} Both sides are holomorphic in the connected strip \(0<\operatorname{Re}q<\beta\). For the Mellin integral, compact substrips are dominated near infinity by a slightly higher finite moment, and near zero by a slightly smaller positive power; the same bounds handle logarithmic derivatives. The gamma expression has no poles in this strip. Since the formulas agree on \(1<q<\beta\) by the calculation above, the identity theorem proves \eqref{eq:n:18.11}. This continuation concerns the exact point-source moment. The additive convex moment inequality below has the hypothesis \(q\ge1\).

\subsection{A sharp additive moment inequality}\label{sec:sharp-moments}

Let \(1\le q<\beta\), let \(\mu\in\mathcal P_q(\mathbb R^d)\), and let \(a\in\mathbb R^d\). Then \begin{equation}\label{eq:m:3.1}
\boxed{\displaystyle
0\le
\int |x-a|^q\,\nu_t[\mu](dx)
-\int |x-a|^q\,\mu(dx)
\le C_{d,q}\left(\frac t{s_d}\right)^{q/d}.}
\end{equation} The upper bound is attained by \(\mu=\delta_a\), so its constant is optimal for each \(d,q,t\). For every nonzero linear map \(B:\mathbb R^d\to\mathcal H\) into a real Hilbert space, the sharper direction-sensitive version is \begin{equation}\label{eq:m:3.2}
\boxed{\displaystyle
0\le
\int \|B(x-a)\|^q\,\nu_t[\mu](dx)
-\int \|B(x-a)\|^q\,\mu(dx)
\le C_{d,q}\left(\frac t{s_d}\right)^{q/d}
\int_{S^{d-1}}\|B\theta\|^q\,d\bar\sigma(\theta),}
\end{equation} where \(\bar\sigma\) is uniform probability on the sphere. Equality again holds for the point source at the centre.

To prove these bounds, let \(X\sim\mu\) and \(Z\sim\kappa_t\) independently. The lower bounds follow from convex order. Since \(q\le2\), concavity of \(r\mapsto r^{q/2}\) and the parallelogram identity give \begin{equation}\label{eq:m:3.3}
\frac{\|u+v\|^q+\|u-v\|^q}2
\le(\|u\|^2+\|v\|^2)^{q/2}
\le\|u\|^q+\|v\|^q.
\end{equation} The law of \(Z\) is symmetric. Apply \eqref{eq:m:3.3}, condition on \(X\), and use the upper convex-order comparison in \eqref{eq:n:7.4}. The radial and angular variables of \(Z\) are independent, so \eqref{eq:m:2.3} then proves \eqref{eq:m:3.2}, including \eqref{eq:m:3.1} as \(B=I\).

\section{Martingale transport for arbitrary sources in dimensions at least three}
\label{ninth:nt:section}

Positive excess provides an occupation bound for a stopped compensated jump
process. In dimensions at least three, the weak field estimate then gives
one coupling which controls every convex displacement cost by a
dimension-dependent dilation of the point-source law.

Put \(\beta=d/(d-1)\), and define
\begin{equation}\label{ninth:nt:constants}
 C_\beta=\frac8{2-\beta}+1+\frac{2\beta}{\beta-1},
 \qquad
 a_d=2C_\beta^{1/\beta},
 \qquad
 m_d=\frac{\Gamma(d/2)}{\sqrt\pi\,\Gamma((d+1)/2)},
 \qquad
 \Lambda_d=\frac{2\beta d a_d}{m_d}.
\end{equation}

\begin{theorem}[Universal martingale displacement]\label{ninth:nt:universal}
Let \(d\ge3\), let \(\mu\) be any probability measure on \(\mathbb R^d\),
and let \(t>0\). There is one coupling
\(X\sim\mu\), \(Y\sim\nu_t[\mu]\), with \(D=Y-X\), such that
\begin{equation}\label{ninth:nt:universal-cx}
 D\in L^1,\qquad
 \mathbb E[D\mid X]=0,\qquad
 \mathcal L(D)\le_{\rm cx}
 (z\mapsto\Lambda_dz)_\#\kappa_t.
\end{equation}
The same coupling satisfies
\begin{equation}\label{ninth:nt:universal-tail}
 \mathbb P(|D|>r)
 \le
 \min\left\{1,
 \left(\frac{a_d(t/s_d)^{1/d}}r\right)^\beta\right\}
 \qquad(r>0),
\end{equation}
and, for every \(0<p<\beta\),
\begin{equation}\label{ninth:nt:universal-moment}
 \mathbb E|D|^p
 \le
 \frac{\beta}{\beta-p}a_d^p
 \left(\frac t{s_d}\right)^{p/d}.
\end{equation}
No moment of \(\mu\) is assumed. If \(\mu\in\mathcal P_1\), the coupling
is an ordinary martingale coupling. For \(1\le p<\beta\), both extended \(W_p\) and the
infimum over couplings with a conditionally centred increment obey the
bound in \eqref{ninth:nt:universal-moment}. The time exponent and the
range \(p<\beta\) are optimal uniformly over sources.
\end{theorem}

The constants in \eqref{ninth:nt:constants} are explicit bounds.
The radial theorem gives coefficient one in
\eqref{ninth:nt:universal-cx}. The unrestricted coefficient-one question
remains after the present construction.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{newtonian-martingale-occupation.pdf}
\caption{Positive excess fixes the occupation and terminal laws.
The flow and compensated jumps have zero combined drift. The renewal
equation gives occupation density $f\le1$; the residual equation
forces $nf=n$ and $f=1$ wherever $F\ne0$.
The symbol $T_*$ in the diagram denotes pushforward.
The weak field estimate then controls the stopped increment.}
\label{fig:ninth:newtonian-occupation}
\end{figure}

\subsection{A general occupation construction}

\begin{theorem}[Occupation bound for a compensated jump process]
\label{ninth:nt:occupation}
Let \(F:\mathbb R^d\to\mathbb R^d\) be bounded and continuously
differentiable with bounded derivative. Suppose
\[
 \operatorname{div}F=\rho\ge0,\qquad \int\rho\,dx=1.
\]
Fix \(t>0\), set \(T(x)=x-tF(x)\), and assume that
\[
 T_\#dx=dx+tn(x)\,dx,\qquad n\ge0,\qquad \int n\,dx=1,
\]
where \(n\) is locally integrable. Suppose also that, for some
\(1<\alpha<2\),
\begin{equation}\label{ninth:nt:abstract-weak}
 |\{x:|F(x)|>\lambda\}|\le A\lambda^{-\alpha}
 \qquad(\lambda>0).
\end{equation}
There is a process which starts with law \(\rho\,dx\), follows the
flow of \(F\), jumps \(x\mapsto x-tF(x)\) at rate \(1/t\), and is killed
at rate \(n(x)\). Its killing time \(\tau\) is finite almost surely,
its killing law is \(n\,dx\), and its expected occupation measure
before killing is \(f\,dx\) for a density \(0\le f\le1\). Moreover,
\(f=1\) almost everywhere on \(\{F\ne0\}\). Thus, for every nonnegative
Borel function \(H\) vanishing on \(\{F=0\}\), with extended integrals,
\begin{equation}\label{ninth:nt:field-occupation}
 \mathbb E\int_0^\tau H(M_s)\,ds=\int H(x)\,dx.
\end{equation}

The displacement \(D_s=M_{s\wedge\tau}-M_0\) is a uniformly integrable
martingale. With
\[
 C_\alpha=\frac8{2-\alpha}+1+\frac{2\alpha}{\alpha-1},
 \qquad B=A C_\alpha t^{\alpha-1},
\]
it satisfies
\begin{equation}\label{ninth:nt:abstract-max}
 \mathbb P\left(\sup_{s\ge0}|D_s|>r\right)
 \le\min\{1,Br^{-\alpha}\}.
\end{equation}
Consequently the terminal increment has conditional mean zero given
the initial point, and
\[
 \mathbb E|M_\tau-M_0|^p
 \le\frac{\alpha}{\alpha-p}B^{p/\alpha}
 \qquad(0<p<\alpha).
\]
\end{theorem}

\begin{proof}
Let \(\phi_s\) be the global flow of \(F\). The generator before killing
is
\begin{equation}\label{ninth:nt:generator}
 \mathcal L h(x)
 =F(x)\cdot\nabla h(x)
   +\frac{h(x-tF(x))-h(x)}t.
\end{equation}
Its coordinate drift is zero. If \(N\) is a Poisson process of rate
\(1/t\), the process before killing is equivalently
\[
 dM_s=-tF(M_{s-})\,d\widetilde N_s.
\]
Boundedness and Lipschitz continuity of \(F\) give a global process
with finitely many jumps on each bounded time interval.

The integral of \(n\) along the flow is locally finite for almost
every initial point. Indeed, integration over a compact set of initial
points, followed by the change of variables \(y=\phi_sx\), reduces this
claim to local integrability of \(n\) and boundedness of the flow
Jacobian on bounded sets and times. Choose a finite Borel representative
of \(n\) outside its null set and use the integrated hazard to define
killing. Every successive flight starts from an absolutely continuous
law: flow transport preserves absolute continuity, and
\(T_\#dx\ll dx\) implies \(T_\#(b\,dx)\ll dx\) for every density \(b\).
Thus exceptional flow trajectories have probability zero at every
stage.

Put \(a=1/t+n\). For a nonnegative density \(b\), the expected occupation
density during its first flight, stopped at a jump or killing, is
\begin{equation}\label{ninth:nt:flight}
 (Gb)(y)=\int_0^\infty b(\phi_{-s}y)
 \exp\left\{-\int_0^s
   (a+\rho)(\phi_{-r}y)\,dr\right\}ds.
\end{equation}
The extra \(\rho=\operatorname{div}F\) in the exponent is the
inverse-flow Jacobian. For \(0\le h\le1\), define the jump-start density
\[
 Jh=\frac1t\,\frac{dT_\#(h\,dx)}{dx}.
\]
Then \(J\) is positive and
\[
 J1=\frac1t+n=a.
\]
Since \(a+\rho\ge1/t\), integration of the derivative of the exponential
in \eqref{ninth:nt:flight} gives
\begin{equation}\label{ninth:nt:renewal-one}
 G\rho+GJ1=G(a+\rho)=1.
\end{equation}
The terminal backward-flight term is zero.

Set \(K=GJ\). Starting from density \(\rho\), the expected occupation
through the first \(N+1\) flights is
\[
 f_N=\sum_{j=0}^N K^jG\rho
     =1-K^{N+1}1.
\]
The first equality follows by renewing after each jump; the second
uses \eqref{ninth:nt:renewal-one}. Therefore
\begin{equation}\label{ninth:nt:occupation-cap}
 0\le f_N\uparrow f\le1.
\end{equation}
Monotone convergence identifies \(f\,dx\) with the occupation before
killing, allowing an infinite lifetime at this stage. The killing law
on finite killing times has density \(nf\) and total mass at most one.

The flight equation is, in distributions,
\[
 \operatorname{div}(F Gb)+aGb=b.
\]
It follows by differentiating along characteristics, or by integrating
the first-flight transport equation against a compactly supported
test. Its terminal transport term vanishes: every density used here is
bounded by \(1/t+n+\rho\); under surviving transport the constant part
decays pointwise at least as fast as \(e^{-s/t}\), while the \(L^1\)
part \(n+\rho\) has total mass at most \(2e^{-s/t}\). The inverse-flow
Jacobian uses \(\rho\ge0\). Thus the terminal term tends to zero in
\(L^1_{\rm loc}\), and all terms in the flight equation are locally
integrable. Applying it to the renewal series gives
\[
 \mathcal L^*f-nf=-\rho.
\]
The pushforward identity and \(\operatorname{div}F=\rho\) also give
\(\mathcal L^*1=n-\rho\). Consequently the residual \(r_0=1-f\) satisfies
\begin{equation}\label{ninth:nt:residual}
 0\le r_0\le1,\qquad
 \mathcal L^*r_0-nr_0=0.
\end{equation}

To determine its killing mass, choose smooth compactly supported
\(\chi_R\) with \(0\le\chi_R\le1\), \(\chi_R\to1\),
\(\|\nabla\chi_R\|_\infty\le c/R\), and
\(\|D^2\chi_R\|_\infty\le c/R^2\).
The compensated expression \eqref{ninth:nt:generator} yields
\[
 |\mathcal L\chi_R(x)|
 \le
 \begin{cases}
 ct|F(x)|^2/R^2,&t|F(x)|\le R,\\
 2/t+c|F(x)|/R,&t|F(x)|>R.
 \end{cases}
\]
Layer-cake integration of \eqref{ninth:nt:abstract-weak} gives
\begin{equation}\label{ninth:nt:truncated-field}
 \int_{|F|\le h}|F|^2\,dx
 \le\frac{2A}{2-\alpha}h^{2-\alpha},
 \qquad
 \int_{|F|>h}|F|\,dx
 \le\frac{\alpha A}{\alpha-1}h^{1-\alpha}.
\end{equation}
It follows that
\[
 \int|\mathcal L\chi_R|\,dx
 \le C_{\alpha,c}A t^{\alpha-1}R^{-\alpha}\longrightarrow0.
\]
Testing \eqref{ninth:nt:residual} and using Fatou now gives
\[
 0\le\int nr_0\,dx
 \le\liminf_{R\to\infty}
 \left|\int r_0\mathcal L\chi_R\,dx\right|=0.
\]
Thus \(nf=n\) almost everywhere. Its integral is one, so killing occurs
almost surely and the killing law is \(n\,dx\).

The occupation density is one wherever the field is nonzero.
Indeed, boundedness of \(F\) and
\eqref{ninth:nt:truncated-field} give \(F\in L^2\).
The residual equation is now \(\mathcal L^*r_0=0\).
Put \(\psi(x)=\sqrt{1+|x|^2}\) and test with \(\psi\chi_R\).
Their Hessians are bounded uniformly in \(R\), since the cutoff
cross terms are \(O(1/R)\) on the annulus. Compensated Taylor
expansion bounds
\[
 |\mathcal L(\psi\chi_R)(x)|\le Ct|F(x)|^2.
\]
Dominated convergence yields \(\int r_0\mathcal L\psi\,dx=0\).
Strict convexity gives \(\mathcal L\psi(x)>0\) whenever \(F(x)\ne0\).
Hence \(f=1\) there, proving \eqref{ninth:nt:field-occupation}.

It remains to control the stopped displacement. Split the compensated
jump integral at a threshold \(h>0\). By
\eqref{ninth:nt:occupation-cap} and
\eqref{ninth:nt:truncated-field}, the small-jump martingale has expected
quadratic variation at most
\[
 \frac1t\int f(x)|tF(x)|^2
             \mathbf1_{\{|tF(x)|\le h\}}\,dx
 \le\frac{2A}{2-\alpha}t^{\alpha-1}h^{2-\alpha}.
\]
The expected number of larger jumps is at most
\(At^{\alpha-1}h^{-\alpha}\), while the expected total variation of
their compensator is at most
\[
 \frac{\alpha A}{\alpha-1}
 t^{\alpha-1}h^{1-\alpha}.
\]
The small compensated integral is bounded in \(L^2\). The large
compensated integral has integrable total variation, bounded in
expectation by twice the preceding display. Both are uniformly
integrable martingales.

If no jump larger than \(h\) occurs, the displacement is the
small-jump martingale minus the large-jump compensator. With \(h=r\),
the event that its maximum exceeds \(r\) is contained in the union of
a large jump, a small-martingale maximum above \(r/2\), and compensator
variation above \(r/2\). The weak \(L^2\) maximal inequality and
Markov's inequality give
\[
 \mathbb P\left(\sup_s|D_s|>r\right)
 \le At^{\alpha-1}r^{-\alpha}
 \left(\frac8{2-\alpha}+1+
             \frac{2\alpha}{\alpha-1}\right).
\]
This proves \eqref{ninth:nt:abstract-max}. Integrating the bound capped
at one proves the moment estimate. Finally \(D_s\) is, at finite times,
a square-integrable martingale starting at zero in a filtration
containing \(M_0\). Uniform integrability permits passage to the
terminal increment, giving conditional mean zero. This argument uses
no integrability of the initial position.
\end{proof}

\subsection{Passage to arbitrary Newtonian sources}

For \(d\ge3\), the established field bound is
\begin{equation}\label{ninth:nt:newtonian-weak}
 |\{|g_\mu|>\lambda\}|
 \le A_d\lambda^{-\beta},
 \qquad
 A_d=2(2/s_d)^{1/(d-1)}
     =2^\beta s_d^{1-\beta}.
\end{equation}
For a smooth compact source \(\mu=\rho\,dx\), the field is smooth and
bounded with bounded derivative and divergence \(\rho\). For almost
every \(t>0\), \(\det(I-tDg_\mu(x))\ne0\) at almost every \(x\).
At a fixed \(x\), this determinant is a polynomial in \(t\), equal to
one at zero, and has finitely many roots. Fubini proves the assertion.
The area formula then implies \((T_t^\mu)_\#dx\ll dx\). Positivity and
the mass theorem identify its excess as \(t n\,dx\) for a probability
density \(n\). Theorem~\ref{ninth:nt:occupation} applies with
\(\alpha=\beta\) and \(A=A_d\).

Now take any probability source \(\mu\) and \(t>0\). Choose smooth
compact probabilities \(\mu_j\Rightarrow\mu\) and regular times
\(t_j\to t\). The resulting laws of \((X_j,D_j)\) are tight. Choose
\(1<p<\beta\); their increment \(p\)-moments are uniformly bounded.
Along a weakly convergent subsequence, the first marginal is \(\mu\),
and joint weak continuity of the Newtonian transform shows that
\(X+D\) has law \(\nu_t[\mu]\). For every bounded continuous \(h\),
\[
 \mathbb E[h(X_j)D_j]=0
 \longrightarrow\mathbb E[h(X)D]=0,
\]
because the increments are uniformly integrable. The conditional mean
identity follows by a monotone-class argument. Portmanteau passes the
tail estimate to the limit, and lower semicontinuity passes the moment
estimate. Substitution of
\eqref{ninth:nt:newtonian-weak} gives
\eqref{ninth:nt:universal-tail} and
\eqref{ninth:nt:universal-moment}. The point source proves optimality
of the time exponent and moment range.

\subsection{From the radial tail to every convex displacement cost}

Let \(S=|Z|\) for \(Z\sim\kappa_{s_d}\), and let \(U\) be independent
and uniform on \(S^{d-1}\). The point-source radial formula gives
\begin{equation}\label{ninth:nt:point-tail}
 \mathbb P(S>r)\ge\frac1d(1+r)^{-\beta}
 \qquad(r\ge0).
\end{equation}
Indeed, let \(r_+\ge1\) and \(r_-\le1\) solve
\[
 r_+-r_+^{1-d}=r,\qquad r_-^{1-d}-r_-=r.
\]
The tail is \(1-(r_+^d-r_-^d-r^d)/d\).
Bernoulli's inequality gives \(r_+^d-r^d\le d\), so the tail is at
least \(r_-^d/d\). The relation
\(r_-=(r+r_-)^{-1/(d-1)}\ge(1+r)^{-1/(d-1)}\)
proves \eqref{ninth:nt:point-tail}.

\begin{lemma}[Radial and vector convex comparison]
\label{ninth:nt:tail-to-convex}
Suppose \(D\) is a centred random vector and
\[
 \mathbb P(|D|>r)\le\min\{1,(a/r)^\beta\}.
\]
Then
\[
 \mathcal L(D)\le_{\rm cx}
 \mathcal L\left(\frac{2\beta da}{m_d}SU\right).
\]
\end{lemma}
\begin{proof}
Write \(R=|D|\). Its stop-loss expectations satisfy
\[
 \mathbb E(R-s)_+
 \le
 \begin{cases}
 a\beta/(\beta-1)-s,&0\le s\le a,\\
 a^\beta s^{1-\beta}/(\beta-1),&s\ge a.
 \end{cases}
\]
On the other hand,
\eqref{ninth:nt:point-tail} gives
\[
 \mathbb E(S-s)_+
 \ge\frac1{d(\beta-1)}(1+s)^{1-\beta}.
\]
These inequalities imply \(R\le_{\rm icx}\beta daS\).
To check the constants, scale \(a\) to one and put \(C=\beta d\).
For \(0\le s\le1\), the tangent-line bound gives
\[
 C\mathbb E(S-s/C)_+
 \ge\frac{\beta}{\beta-1}-\frac{s}{d}
 \ge\frac{\beta}{\beta-1}-s.
\]
For \(s\ge1\), the desired comparison follows from
\[
 \frac Cd=\beta
 \ge(1+1/C)^{\beta-1}
 \ge(1/s+1/C)^{\beta-1}.
\]
The first inequality uses concavity of the power \(\beta-1\in(0,1)\)
and \(C\ge1\).

Let \(\varphi\ge0\) be convex with \(\varphi(0)=0\).
Uniform measure on the hemisphere \(u\cdot e\ge0\) has barycentre
\(m_de\), where \(m_d=\mathbb E|U_1|\). Thus, for \(x\ne0\),
\[
 \varphi(x)
 \le2\mathbb E\!\left[
 \mathbf1_{\{U\cdot x\ge0\}}\varphi(|x|U/m_d)\right]
 \le2\mathbb E\varphi(|x|U/m_d)
 \le\mathbb E\varphi(2|x|U/m_d).
\]
The radial average \(r\mapsto\mathbb E\varphi(rU)\) is convex and
nondecreasing on \([0,\infty)\). Applying increasing convex order to
the radius proves
\[
 \mathbb E\varphi(D)
 \le\mathbb E\varphi((2\beta da/m_d)SU).
\]
For a general finite convex function, subtract a supporting affine
function at zero. The centring of both laws cancels the affine terms.
This also permits extended convex expectations.
\end{proof}

Apply Lemma~\ref{ninth:nt:tail-to-convex} to
\eqref{ninth:nt:universal-tail}. Since
\(\kappa_t=\mathcal L((t/s_d)^{1/d}SU)\), it yields
\eqref{ninth:nt:universal-cx} and completes the proof of
Theorem~\ref{ninth:nt:universal}.

\begin{remark}[The planar endpoint and the sharp constant]
\label{ninth:nt:planar}
In dimension two the field exponent is two, and the global small-jump
quadratic integral used in \eqref{ninth:nt:truncated-field} diverges
logarithmically at spatial infinity. For smooth compact planar sources,
the renewal construction and absorption argument still follow from
the \(O(|x|^{-1})\) far field and spatially localized cutoffs. They do
not give the source-independent increment estimate above.
Theorem~\ref{ninth:nt:universal} therefore applies to \(d\ge3\).
The unrestricted planar coupling and replacement of \(\Lambda_d\) by
one in every dimension remain part of the sharp displacement question.
\end{remark}

\subsection{Quadratic displacement without marginal moment assumptions}
\label{ninth:nt:quadratic-section}

The field determines every quadratic cost of an integrable,
conditionally centred increment, even when both marginal second moments
are infinite.

\begin{theorem}[Quadratic increment identity]
\label{ninth:nt:quadratic-identity}
Let \(d\ge2\), let \(\mu\) be any probability measure, and let \(t>0\).
Suppose \(X\sim\mu\), \(Y\sim\nu_t[\mu]\), and
\[
 D=Y-X\in L^1,\qquad \mathbb E[D\mid X]=0.
\]
For every linear map \(B:\mathbb R^d\to\mathcal H\) into a real Hilbert
space,
\begin{equation}\label{ninth:nt:quadratic-energy}
 \boxed{\qquad
 \mathbb E\|BD\|^2
 =t\int_{\mathbb R^d}\|Bg_\mu(x)\|^2\,dx .
 \qquad}
\end{equation}
The equality permits infinite values and requires no source moment.
\end{theorem}

\begin{proof}
We first identify a finite difference for Lipschitz tests. If \(f\) is
Lipschitz and a coupling has integrable increment, then
\(\mathbb E[f(Y)-f(X)]\) is well defined and depends only on its
marginals. Indeed, bounded clipping of \(f\) preserves its Lipschitz
constant, and dominated convergence applies to the differences, bounded
by \(\operatorname{Lip}(f)|D|\).

For a nonnegative convex Lipschitz \(f\) with \(f(0)=0\), the cutoffs
\(f_R=\theta_Rf\) used in Section~\ref{sec:n5} have a common Lipschitz
bound. Hence their finite marginal differences converge to
\(\mathbb E[f(Y)-f(X)]\). On the remainder side, the product identity
\eqref{eq:n:5.1}, the error estimates
\eqref{eq:n:5.2}--\eqref{eq:n:5.5}, and the finite remainder bound in
Theorem~\ref{thm:main}(iii) give
\[
 \int R_t^\mu[f_R]\,dx
 \longrightarrow\int R_t^\mu[f]\,dx.
\]
This includes dimension two, where \eqref{eq:n:5.5} gives the
vanishing logarithmic error. Passing in the compact-test identity
\eqref{eq:n:3.5} therefore proves the finite transport identity
\begin{equation}\label{ninth:nt:finite-lipschitz-difference}
 \mathbb E[f(Y)-f(X)]
 =\frac1t\int R_t^\mu[f](x)\,dx.
\end{equation}
Neither marginal integral of \(f\) needs to be finite.

For \(R>0\), apply this identity to
\[
 f_R(x)=2R^2\left(\sqrt{1+\|Bx\|^2/R^2}-1\right).
\]
These functions are smooth, convex and \(2R\|B\|\)-Lipschitz.
In the variable \(z=Bx\), the radial Hessian eigenvalue is
\(2(1+\|z\|^2/R^2)^{-3/2}\), and the tangential eigenvalues are
\(2(1+\|z\|^2/R^2)^{-1/2}\). Their eigenspaces are independent of \(R\)
at fixed \(z\), so
\[
 0\preceq D^2f_R(x)\uparrow2B^*B.
\]
Conditional centring and boundedness of \(\nabla f_R\) imply
\[
 \mathbb E[f_R(Y)-f_R(X)]
 =\mathbb E\int_0^1(1-s)
 D^{\mathsf T}D^2f_R(X+sD)D\,ds
 \uparrow\mathbb E\|BD\|^2.
\]
The compensated remainder on the other side satisfies
\[
 \frac1t\int R_t^\mu[f_R]\,dx
 =\frac1t\int_{\mathbb R^d}\int_0^t(t-s)
 g_\mu(x)^{\mathsf T}D^2f_R(x-sg_\mu(x))g_\mu(x)\,ds\,dx
 \uparrow t\int\|Bg_\mu(x)\|^2\,dx.
\]
Monotone convergence proves \eqref{ninth:nt:quadratic-energy}.
\end{proof}

\begin{corollary}[Finite-energy criterion for quadratic martingale transport]
\label{ninth:nt:quadratic-cost}
Let \(d\ge3\). For every probability source and every positive time,
the set of couplings with an integrable conditionally centred increment
is nonempty, and
\begin{equation}\label{ninth:nt:quadratic-infimum}
 \inf_{\substack{X\sim\mu,\ Y\sim\nu_t[\mu]\\
                 Y-X\in L^1,\ \mathbb E[Y-X\mid X]=0}}
 \mathbb E\|B(Y-X)\|^2
 =t\int\|Bg_\mu(x)\|^2\,dx .
\end{equation}
Every coupling in this set has the displayed value. In particular,
there is such a coupling with a square-integrable increment if and only
if \(g_\mu\in L^2\); when this holds,
\[
 W_2(\mu,\nu_t[\mu])^2\le t\|g_\mu\|_2^2,
\]
even when both marginal second moments are infinite.
\end{corollary}

\begin{proof}
Theorem~\ref{ninth:nt:universal} proves nonemptiness.
Theorem~\ref{ninth:nt:quadratic-identity} determines the value for every
admissible coupling. Taking \(B\) to be the identity proves the
finite-energy equivalence and the extended \(W_2\) bound.
\end{proof}

The increasing-Hessian approximation is relevant here. Arbitrary
nonintegrable convex Jensen gaps can depend on the martingale coupling,
even with integrable increments; Beiglb\"ock--Hasenbichler--Pammer
\cite[Lemma~3.1 and Corollary~3.2]{ninthBHP26} give such examples and
identify the failure of decomposition into Lipschitz convex summands.
The regularized quadratics above have convex successive differences,
so the bounded-gradient cancellation passes through a nonnegative
monotone decomposition. No general nonlinear cancellation is asserted.

\subsection{Sharp density and Sobolev bounds for martingale displacement}
\label{ninth:nt:sharp-density-section}

The quadratic identity transfers sharp Newtonian energy inequalities
to every admissible martingale coupling. Write
\(\omega_d=|B_1|=s_d/d\).

\begin{lemma}[Newtonian energy]\label{ninth:nt:riesz-energy}
For \(d\ge3\) and every finite positive measure \(\mu\),
\begin{equation}\label{ninth:nt:riesz-energy-formula}
 \int_{\mathbb R^d}|g_\mu|^2\,dx
 =\frac1{(d-2)s_d}
   \iint|x-y|^{2-d}\,d\mu(x)\,d\mu(y),
\end{equation}
with extended nonnegative values.
\end{lemma}

\begin{proof}
Let \(h_s(x)=(4\pi s)^{-d/2}e^{-|x|^2/(4s)}\). Direct integration
gives
\[
 G_d(x):=\frac{|x|^{2-d}}{(d-2)s_d}
       =\int_0^\infty h_s(x)\,ds.
\]
Tonelli, the heat semigroup identity and Plancherel therefore give
\[
 \iint G_d(x-y)\,d\mu(x)\,d\mu(y)
 =\int_0^\infty\|h_{s/2}*\mu\|_2^2\,ds
 =(2\pi)^{-d}\int
   \frac{|\widehat\mu(\xi)|^2}{|\xi|^2}\,d\xi.
\]
The Fourier convention is
\(\widehat\mu(\xi)=\int e^{-i\xi\cdot x}\,d\mu(x)\).
Since \(K_d=-\nabla G_d\), the distributional transform of \(g_\mu\)
is \(-i\xi|\xi|^{-2}\widehat\mu(\xi)\). This follows first for smooth
compact sources and then by weak approximation against Schwartz tests;
the multiplier is locally integrable and the transforms of the
approximating measures are uniformly bounded.
If the displayed integral is finite, Plancherel identifies this
distribution with an \(L^2\) field. Conversely, if \(g_\mu\in L^2\),
Plancherel gives the displayed integral. Thus the identity also holds
when the two sides are infinite.
\end{proof}

\begin{corollary}[Sharp bound under a density cap]
\label{ninth:nt:density-cap}
Let \(d\ge3\), \(t>0\), and let \(\mu=\rho\,dx\) be a probability
measure with \(0\le\rho\le M\) almost everywhere. Every coupling
\(X\sim\mu\), \(Y\sim\nu_t[\mu]\) with
\(Y-X\in L^1\) and \(\mathbb E[Y-X\mid X]=0\) satisfies
\begin{equation}\label{ninth:nt:density-cap-bound}
 \boxed{\qquad
 \mathbb E|Y-X|^2
 \le\frac{2t}{d^2-4}\,\omega_d^{-2/d}M^{1-2/d}.
 \qquad}
\end{equation}
Such couplings exist. The constant is sharp for martingale displacement
cost, and equality holds precisely when \(\rho\) is, up to translation
and null sets, \(M{\bf1}_{B_R}\), where
\(R=(M\omega_d)^{-1/d}\).
\end{corollary}

\begin{proof}
By Riesz rearrangement
\cite[Lemma~2.1]{ninthLieb83} and
\eqref{ninth:nt:riesz-energy-formula},
\(\|g_\rho\|_2^2\le\|g_{\rho^*}\|_2^2\), where \(\rho^*\) is the
symmetric decreasing rearrangement. Let
\(m(r)=\int_{B_r}\rho^*(x)\,dx\).
The radial field formula and the density cap give
\[
 \|g_{\rho^*}\|_2^2
 =\frac1{s_d}\int_0^\infty m(r)^2r^{1-d}\,dr,\qquad
 m(r)\le\min\{1,M\omega_d r^d\}.
\]
The last upper bound is the cumulative mass of \(M{\bf1}_{B_R}\).
Its field equals \(Mx/d\) inside the ball and
\(x/(s_d|x|^d)\) outside, so
\[
 \|g_{M{\bf1}_{B_R}}\|_2^2
 =\frac{R^{2-d}}{s_d}
   \left(\frac1{d+2}+\frac1{d-2}\right)
 =\frac2{d^2-4}\omega_d^{-2/d}M^{1-2/d}.
\]
Theorems~\ref{ninth:nt:universal}
and~\ref{ninth:nt:quadratic-identity} prove the bound and nonemptiness.
Equality in the radial integral forces
\(m(r)=\min\{1,M\omega_d r^d\}\) for every \(r>0\), by continuity.
The strict rearrangement statement
\cite[Lemma~2.1(ii)]{ninthLieb83}, applied to the strictly decreasing
Newtonian kernel, then forces \(\rho\) to be a translate of the
displayed ball density. That density attains equality.
\end{proof}

\begin{corollary}[Sharp Hardy--Littlewood--Sobolev transport bound]
\label{ninth:nt:hls-transport}
Let \(d\ge3\), \(t>0\), and let \(\mu=\rho\,dx\) be a probability
measure with \(\rho\in L^{p_d}\), where \(p_d=2d/(d+2)\). Set
\[
 \mathcal S_d^{-1}
 =\frac1{\pi d(d-2)}
   \left(\frac{\Gamma(d)}{\Gamma(d/2)}\right)^{2/d}
 =\frac4{d(d-2)|S^d|^{2/d}}.
\]
Every coupling \(X\sim\mu\), \(Y\sim\nu_t[\mu]\) with integrable
conditionally centred increment satisfies
\begin{equation}\label{ninth:nt:hls-transport-bound}
 \boxed{\qquad
 \mathbb E|Y-X|^2
 \le t\mathcal S_d^{-1}\|\rho\|_{p_d}^2.
 \qquad}
\end{equation}
Such couplings exist. The constant is sharp for martingale displacement
cost. Equality holds precisely for
\begin{equation}\label{ninth:nt:hls-extremizers}
 \rho_{a,x_0}(x)
 =\frac{a^2}{\omega_d}
   \bigl(a^2+|x-x_0|^2\bigr)^{-(d+2)/2},
 \qquad a>0,\quad x_0\in\mathbb R^d.
\end{equation}
For these equality sources, both marginals have infinite second
moments while the displacement has finite second moment.
\end{corollary}

\begin{proof}
The sharp diagonal HLS inequality
\cite[Theorem~3.1]{ninthLieb83}, with kernel exponent \(d-2\), is
\[
 \iint\frac{\rho(x)\rho(y)}{|x-y|^{d-2}}\,dx\,dy
 \le
 \frac{\pi^{(d-2)/2}}{\Gamma((d+2)/2)}
 \left(\frac{\Gamma(d)}{\Gamma(d/2)}\right)^{2/d}
 \|\rho\|_{p_d}^2.
\]
Divide its constant by \((d-2)s_d\) in
\eqref{ninth:nt:riesz-energy-formula}, and use
Theorem~\ref{ninth:nt:quadratic-identity}.
The gamma recurrence gives the first expression for
\(\mathcal S_d^{-1}\), and duplication gives the second.
Lieb's equality family, normalized to have mass one, is
\eqref{ninth:nt:hls-extremizers}, because
\[
 \int_{\mathbb R^d}(a^2+|x|^2)^{-(d+2)/2}\,dx
 =\omega_d a^{-2}.
\]
Its second moment diverges logarithmically. Its field is
\[
 g_{\rho_{a,x_0}}(x)
 =\frac{x-x_0}{s_d(a^2+|x-x_0|^2)^{d/2}},
\]
which belongs to \(L^2\), so every admissible increment belongs to
\(L^2\). If \(Y\) had finite second moment, then
\(|X|^2\le2|Y|^2+2|Y-X|^2\) would give a finite source second moment.
Thus the output second moment is also infinite.
\end{proof}

Both right sides also bound the extended ordinary \(W_2^2\) cost,
because the admissible martingale couplings are couplings.
The equality and sharpness statements above concern martingale
displacement cost.

\section{Martingale realizations of the complete time family}
\label{tenth:nt:section}

Positive affine excess over a Radon background determines its initial
probability automatically under compensated integrability.  It has a
single c\`adl\`ag martingale realization on positive-time slabs; the
condition $\int|V|\log(1+|V|)dm<\infty$ includes time zero.
A finite first moment of one marginal also includes time zero
under the base compensated condition alone, while retaining pure
discontinuity.  An explicit example shows that this reaches beyond
every weak-$L^\alpha$ field class with $\alpha>1$.
Weak-$L^\alpha$ fields with $1<\alpha<2$ give the explicit power
estimates below.  The construction cancels a common Radon background
from a martingale coupling and preserves its entire off-diagonal
expected internal jump measure.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{all-time-newtonian-martingale.pdf}
\caption{Two-time affine interpolation supplies a centred jump before
the common background is removed. The cancellation theorem preserves
its expected off-diagonal jump measure. Concatenating these couplings
over a fine time grid makes the sum of the explicit budgets converge
to $H_\alpha(s,t)$. The plotted deterministic example uses
$\alpha=3/2$, $s=1/5$, $t=1$; the convergence need not be monotone.
The resulting maximal inequality holds for one common process on
every time interval.}
\label{tenth:nt:fig:time-family}
\end{figure}

\subsection{Cancellation of a common background}

Let $m$ be a positive Radon measure on $\mathbb R^d$, possibly of
infinite mass, and let $\mu,\nu$ be probabilities.  Suppose $\Pi$ has
marginals
\[
 \lambda_0=m+\mu,\qquad \lambda_1=m+\nu,
 \qquad \Pi(dx,dy)=\lambda_0(dx)Q_x(dy),
\]
where
\begin{equation}\label{tenth:nt:background-centering}
 \int(y-x)Q_x(dy)=0\qquad\lambda_0\text{-almost everywhere}.
\end{equation}
Let $J$ be the image of the off-diagonal part of $\Pi$ under
$(x,y)\mapsto y-x$.  Assume
\begin{equation}\label{tenth:nt:jump-integrability}
 \int\min\{|z|^2,|z|\}\,J(dz)<\infty.
\end{equation}
The conditional first moments in
\eqref{tenth:nt:background-centering} are then finite almost
everywhere.  Indeed, over a compact first-coordinate set, increments
of size at most one cost at most its $\lambda_0$-mass, and the remaining
first moments are bounded by \eqref{tenth:nt:jump-integrability}.

\begin{theorem}[Cancellation of a common background]
\label{tenth:nt:background-cancellation}
Under \eqref{tenth:nt:background-centering}--\eqref{tenth:nt:jump-integrability},
there is an almost surely finitely killed discrete chain $(S_n)$ with
initial law $\mu$ and terminal law $\nu$.  Its displacement from $S_0$
is a uniformly integrable martingale.  In particular, its terminal
increment $D$ satisfies
\[
 D\in L^1,\qquad \mathbb E[D\mid S_0]=0.
\]
For every nonnegative Borel $H$ vanishing on the diagonal,
\begin{equation}\label{tenth:nt:exact-jump-occupation}
 \mathbb E\sum_{\text{jumps }n}H(S_n,S_{n+1})
 =\int H(x,y)\,\Pi(dx,dy),
\end{equation}
with extended nonnegative values.

If, for $1<\alpha<2$ and $B\ge0$,
\[
 J\{|z|>r\}\le Br^{-\alpha}\qquad(r>0),
 \qquad
 C_\alpha=\frac8{2-\alpha}+1+\frac{2\alpha}{\alpha-1},
\]
then the same chain satisfies
\begin{equation}\label{tenth:nt:background-max}
 \mathbb P\!\left(\sup_n|S_n-S_0|>r\right)
 \le\min\{1,C_\alpha B r^{-\alpha}\},
\end{equation}
and, for every $0<p<\alpha$,
\begin{equation}\label{tenth:nt:background-moment}
 \mathbb E\sup_n|S_n-S_0|^p
 \le\frac{\alpha}{\alpha-p}(C_\alpha B)^{p/\alpha}.
\end{equation}
\end{theorem}

\begin{proof}
Put $\sigma=m+\mu+\nu=\lambda_0+\nu$, and define
\[
 k=\frac{d\nu}{d\sigma},\qquad
 P(x,dy)=\frac{d\lambda_0}{d\sigma}(x)Q_x(dy).
\]
This is a sub-Markov kernel with killing probability $k$.  Start at
law $\mu$; at a live visit to $x$, kill there with probability $k(x)$
or make the transition specified by $P$.  Freeze the position after
killing.  The marginal identities give
\[
 P^*\sigma=\lambda_1,\qquad \sigma=\mu+P^*\sigma.
\]
The occupation measure through the first $N+1$ live visits is
\[
 U_N=\sum_{j=0}^N(P^*)^j\mu
 =\sigma-(P^*)^{N+1}\sigma\le\sigma.
\]
Consequently $U_N\uparrow U=f\sigma$, with $0\le f\le1$, and the
killing law is $f\nu$.  The residual $R=(1-f)\sigma=r\sigma$
satisfies $P^*R=R$.

Choose smooth compactly supported cutoffs $\chi_L\to1$ with
$\|\nabla\chi_L\|_\infty=O(L^{-1})$ and
$\|D^2\chi_L\|_\infty=O(L^{-2})$.  Residual invariance and conditional
centring give
\begin{align*}
 \int k\chi_L\,dR
 &=\int r(x)[\chi_L(y)-\chi_L(x)]\,\Pi(dx,dy)\\
 &=\int r(x)[\chi_L(y)-\chi_L(x)
       -\nabla\chi_L(x)\cdot(y-x)]\,\Pi(dx,dy).
\end{align*}
Local finiteness and \eqref{tenth:nt:jump-integrability} justify all
terms.  The compensated integrand is bounded by
\[
 C\min\{|y-x|^2/L^2,|y-x|/L\}.
\]
Dominated convergence therefore makes the right side tend to zero.
Since $kR=r\nu$ is finite, this proves $r\nu=0$.  The killing law is
thus $\nu$, of total mass one, and the killing index is finite almost
surely.

The expected jump measure is initially known to be $f(x)\Pi(dx,dy)$,
which is bounded by $\Pi$.  Split each martingale increment into its
centred part of size at most $h$ and its centred part of size greater
than $h$.  Set
\[
 V_h=\int_{|z|\le h}|z|^2J(dz),\qquad
 L_h=\int_{|z|>h}|z|J(dz).
\]
The small centred martingale has terminal second moment at most
$V_h$.  The large centred martingale has expected total variation at
most $2L_h$.  These quantities are finite by
\eqref{tenth:nt:jump-integrability}, so both martingales, and hence
their sum, are uniformly integrable.  Passing to the terminal
increment proves conditional centring relative to the initial state.
This argument uses no moment of that state.

If no jump larger than $h$ occurs, the displacement equals the small
centred martingale minus the large-jump compensator.  With $h=r$, the
weak $L^2$ maximal inequality and Markov's inequality give
\begin{equation}\label{tenth:nt:general-maximal-budget}
 \mathbb P\!\left(\sup_n|S_n-S_0|>r\right)
 \le\frac{4V_r}{r^2}+J\{|z|>r\}+\frac{2L_r}{r}.
\end{equation}
Layer cake under the power-tail hypothesis yields
\[
 V_r\le\frac{2B}{2-\alpha}r^{2-\alpha},\qquad
 L_r\le\frac{\alpha B}{\alpha-1}r^{1-\alpha}.
\]
This proves \eqref{tenth:nt:background-max}; integrating the capped
tail proves \eqref{tenth:nt:background-moment}.  The same argument
applies to a finite concatenation of such chains, with the sum of
their expected jump measures.

It remains to identify jump occupation exactly.  Since $r\nu=0$,
residual invariance gives, first for compactly supported tests,
\[
 \int r(x)[Q\psi(x)-\psi(x)]\,\lambda_0(dx)=0.
\]
Take $\psi(x)=\sqrt{1+|x|^2}$, approximated by $\psi\chi_L$.
These products have uniformly bounded gradients and Hessians.  Their
compensated remainders are dominated by
$C\min\{|z|^2,|z|\}$, so the same equality holds for $\psi$ by
\eqref{tenth:nt:jump-integrability}.  Strict convexity and conditional
centring imply $Q\psi(x)-\psi(x)>0$ whenever $Q_x\ne\delta_x$.
Therefore $r=0$ almost everywhere on the set of states with nontrivial
transitions.  It follows that $f(x)\Pi(dx,dy)=\Pi(dx,dy)$ off the
diagonal, which proves \eqref{tenth:nt:exact-jump-occupation}.
\end{proof}

\subsection{Quadratic cost for an arbitrary positive affine excess}

\begin{theorem}[Quadratic cost of affine excess]
\label{tenth:nt:affine-quadratic}
Let $m$ be a positive Radon measure on $\mathbb R^d$, and let $V$ be
measurable and finite $m$-almost everywhere.  Assume
\begin{equation}\label{tenth:nt:affine-quadratic-integrability}
 \int\min\{|V|^2,|V|\}\,dm<\infty.
\end{equation}
For fixed $0<s<t$, suppose the two endpoint maps
$T_u(x)=x+uV(x)$ satisfy
\[
 (T_s)_\#m=m+s\nu_s,
 \qquad (T_t)_\#m=m+t\nu_t,
 \qquad \nu_s,\nu_t\text{ are probabilities}.
\]
There is an integrable conditionally centred coupling from $\nu_s$
to $\nu_t$.  Every such coupling satisfies
\begin{equation}\label{tenth:nt:affine-quadratic-equation}
 \boxed{\qquad
 \mathbb E\|B(Y_t-Y_s)\|^2
 =(t-s)\int\|BV(x)\|^2\,m(dx)
 \qquad}
\end{equation}
for every linear map $B$ into a real Hilbert space, with extended
nonnegative values and no marginal moment assumption.

If positive affine excess is also available at times $r\downarrow0$
and $\nu_r\Rightarrow\nu_0$, an admissible coupling from $\nu_0$ to
$\nu_t$ exists under the same compensated integrability assumption,
and every such coupling satisfies the identity with $s=0$.
This endpoint statement does not assert a compatible process through
zero under that assumption alone.
\end{theorem}

\begin{proof}
The measure
\[
 \Pi_{s,t}=\frac1s\int\left[
 \left(1-\frac st\right)\delta_{(T_sx,x)}
 +\frac st\delta_{(T_sx,T_tx)}\right]m(dx)
\]
has marginals $m/s+\nu_s$ and $m/s+\nu_t$, and is conditionally
centred by $T_sx=(1-s/t)x+(s/t)T_tx$.  Its jumps are $-sV$ and
$(t-s)V$.  For fixed $c>0$,
\[
 \min(c^2|V|^2,c|V|)
 \le\max(c,c^2)\min(|V|^2,|V|).
\]
Thus Theorem~\ref{tenth:nt:background-cancellation} applies and proves
nonemptiness.  This step uses no intermediate-time excess.

For $\phi\in C_c^2$, put
\[
 R_u[\phi](x)
 =\phi(x+uV(x))-\phi(x)-u\nabla\phi(x)\cdot V(x).
\]
The compactly supported linear term is integrable by local finiteness
of $m$ and the large-$V$ first moment in
\eqref{tenth:nt:affine-quadratic-integrability}.  The remainder is
bounded by a fixed multiple of $\min(|V|^2,|V|)$.  Subtracting the
two compact-test identities cancels the common linear term and gives
\begin{equation}\label{tenth:nt:affine-finite-difference}
 \nu_t(\phi)-\nu_s(\phi)
 =\int\left(\frac{R_t[\phi]}t-\frac{R_s[\phi]}s\right)dm.
\end{equation}

Let now $\phi$ be smooth and Lipschitz with bounded Hessian.  For a
smooth spatial cutoff $\theta_L(x)=\theta(x/L)$, the products
$\phi_L=\theta_L\phi$ have uniformly bounded gradients and Hessians,
since $|\phi(x)|\le C(1+|x|)$.  Their compensated remainders converge
pointwise and are bounded by one integrable multiple of
$\min(|V|^2,|V|)$.  For an integrable-increment coupling, their finite
differences are bounded by a common Lipschitz constant times the
increment.  Dominated convergence therefore extends
\eqref{tenth:nt:affine-finite-difference} to
\[
 \mathbb E[\phi(Y_t)-\phi(Y_s)]
 =\int\left(\frac{R_t[\phi]}t-\frac{R_s[\phi]}s\right)dm.
\]
Neither separate marginal expectation is required to be finite.
For convex $\phi$, Taylor's formula writes the right side as
\[
 \int\int_0^t w_{s,t}(r)
 V(x)^{\mathsf T}D^2\phi(x+rV(x))V(x)\,dr\,m(dx),
\]
where
\[
 w_{s,t}(r)=
 \left(1-\frac rt\right)\mathbf1_{[0,t]}(r)
 -\left(1-\frac rs\right)\mathbf1_{[0,s]}(r).
\]
This weight is nonnegative and has integral $(t-s)/2$.

Take $\phi_R(x)=2R^2(\sqrt{1+\|Bx\|^2/R^2}-1)$.
Its Hessians increase to $2B^*B$.  Conditional centring removes the
bounded linear-gradient term on the coupling side.  Monotone
convergence of the remaining nonnegative Bregman remainders, and of
the nonnegative weighted Hessian integral, proves
\eqref{tenth:nt:affine-quadratic-equation}.

For the assertion at zero, the compact remainders satisfy, for
$0<r\le1$,
\[
 |R_r[\phi]/r|
 \le C\min(r|V|^2,|V|)
 \le C\min(|V|^2,|V|),
\]
and converge pointwise to zero.  Dominated convergence and
$\nu_r\Rightarrow\nu_0$ give
$\nu_t(\phi)-\nu_0(\phi)=t^{-1}\int R_t[\phi]dm$ for compact tests.
The same uniform spatial cutoffs and increasing-Hessian argument
apply to any given admissible coupling and prove the identity at
$s=0$.

To obtain the time-zero coupling, let $s\downarrow0$ in the cancelled
pair couplings.  Their aggregate internal jump measure is
\[
 J^{s,t}=\frac{t-s}{st}(-sV)_\#m
        +\frac1t((t-s)V)_\#m
 \quad\text{off zero}.
\]
For $F(z)=\min(|z|^2,|z|)$, the backward weighted mass is
\[
 \frac{t-s}{t}\int\min(s|V|^2,|V|)dm\longrightarrow0,
\]
and the forward weighted measure converges to
$t^{-1}F(z)(tV)_\#m$, by dominated convergence.
Fixed-threshold small-jump second moments are uniformly bounded.
For $0<s\le s_0<t$, the large-jump first-moment tails are bounded by
\[
 \int|V|\mathbf1_{\{|V|>h/s_0\}}dm
 +\int|V|\mathbf1_{\{|V|>h/t\}}dm\longrightarrow0
 \quad(h\to\infty).
\]
Splitting into a small centred $L^2$ martingale and a large centred
part of integrable total variation therefore gives uniform
integrability of the endpoint increments.  Tightness of the pair
laws and $\nu_s\Rightarrow\nu_0$ supply a weak limit; uniform
integrability passes conditional centring and proves the required
time-zero coupling.  The argument concerns one fixed terminal time
and does not supply a compatible process at zero under the base
condition alone.
\end{proof}

\subsection{Realization without a power-tail assumption}
\label{tenth:nt:compensated-integrability}

Let $m$ be a positive Radon measure on $\mathbb R^d$, let $V$ be
measurable and finite $m$-almost everywhere, and suppose
\begin{equation}\label{tenth:nt:general-positive-excess}
 T_t(x)=x+tV(x),\qquad (T_t)_\#m=m+t\nu_t\quad(t>0),
 \qquad \nu_t\text{ is a probability}.
\end{equation}
Assume initially that
\begin{equation}\label{tenth:nt:base-integrability}
 \int\min(|V|^2,|V|)\,dm<\infty.
\end{equation}

\begin{lemma}[The initial probability is automatic]
\label{tenth:nt:automatic-initial-law}
Under \eqref{tenth:nt:general-positive-excess}--\eqref{tenth:nt:base-integrability},
the distribution $\mu=-\operatorname{div}(Vm)$ is a probability
measure, $\nu_t\Rightarrow\mu$ as $t\downarrow0$, and the family is
weakly continuous at every positive time.
\end{lemma}
\begin{proof}
The vector measure $Vm$ is locally finite.  For $\phi\in C_c^2$, put
$R_t[\phi]=\phi(x+tV)-\phi(x)-t\nabla\phi(x)\cdot V$.  Then
\[
 \nu_t(\phi)=\int\nabla\phi\cdot V\,dm
             +t^{-1}\int R_t[\phi]dm,
 \qquad |R_t[\phi]/t|\le C_\phi\min(t|V|^2,|V|).
\]
Dominated convergence identifies a positive Radon vague limit
$\mu=-\operatorname{div}(Vm)$, of mass at most one.
For increasing smooth cutoffs $\chi_R\uparrow1$, with gradient
$O(R^{-1})$ and Hessian $O(R^{-2})$, the same identity at a fixed
$t>0$ gives
\[
 |\nu_t(\chi_R)-\mu(\chi_R)|
 \le C\int\min(t|V|^2/R^2,|V|/R)dm\longrightarrow0.
\]
Thus $\mu$ has mass one, and vague convergence is weak convergence.
Dominated convergence of the compact-test remainders also gives
positive-time vague continuity, hence weak continuity.
\end{proof}

Define the off-zero reference jump measure
\begin{equation}\label{tenth:nt:reference-jump-budget}
 J_{s,t}(E)=\int_s^t u^{-2}
       m\{x:-uV(x)\in E\}\,du,
 \qquad E\subset\mathbb R^d\setminus\{0\},
\end{equation}
and write
\begin{equation}\label{tenth:nt:reference-truncations}
 V_h(s,t)=\int_{|z|\le h}|z|^2J_{s,t}(dz),\quad
 N_h(s,t)=J_{s,t}\{|z|>h\},\quad
 L_h(s,t)=\int_{|z|>h}|z|J_{s,t}(dz).
\end{equation}
These describe a deterministic budget for the internal backward
jumps; they are not prescribed characteristics of the final process.
On positive-time slabs, \eqref{tenth:nt:base-integrability} makes
$\int\min(|z|^2,|z|)J_{s,t}(dz)$ finite.  At time zero the exact
condition for this reference integral to be finite is
\begin{equation}\label{tenth:nt:orlicz-integrability}
 \int|V|\log(1+|V|)\,dm<\infty.
\end{equation}
Indeed, for $v=|V(x)|$,
\begin{equation}\label{tenth:nt:zero-time-budget}
 \int_0^T u^{-2}\min(u^2v^2,uv)\,du
 =\begin{cases}
 Tv^2,&Tv\le1,\\
 v[1+\log(Tv)],&Tv>1.
 \end{cases}
\end{equation}
For fixed $T>0$ this is comparable to $v\log(1+v)$.

\begin{theorem}[Martingale realization under compensated integrability]
\label{tenth:nt:orlicz-process}
Under \eqref{tenth:nt:general-positive-excess}--\eqref{tenth:nt:base-integrability},
there is one c\`adl\`ag process $(X_t)_{t>0}$ with marginals $\nu_t$
and integrable conditionally centred increments on every compact
positive-time slab.  The displacement from the initial position of
each slab is a uniformly integrable martingale.

If \eqref{tenth:nt:orlicz-integrability} holds, the process extends
to $[0,\infty)$ with $X_0\sim\mu$ from
Lemma~\ref{tenth:nt:automatic-initial-law}, and $D_t=X_t-X_0$ is a
martingale without a moment assumption on $X_0$.

Already under \eqref{tenth:nt:base-integrability}, an integrable
conditionally centred coupling from $\mu$ to each fixed $\nu_t$
exists by Theorem~\ref{tenth:nt:affine-quadratic}.  This endpoint
existence does not assert a compatible process through zero under
the base condition alone.  If one marginal has a finite first
moment, Theorem~\ref{eleventh:nt:integrable-endpoint-process}
below supplies that compatible process without
\eqref{tenth:nt:orlicz-integrability}.

In either applicable range of times,
\begin{equation}\label{tenth:nt:general-process-max}
 \mathbb P\!\left(\sup_{s\le u\le t}|X_u-X_s|>r\right)
 \le\min\left\{1,
 \frac{4V_r(s,t)}{r^2}+N_r(s,t)+\frac{2L_r(s,t)}r\right\},
\end{equation}
and for every $h>0$,
\begin{equation}\label{tenth:nt:general-process-L1}
 \mathbb E\sup_{s\le u\le t}|X_u-X_s|
 \le2\sqrt{V_h(s,t)}+2L_h(s,t).
\end{equation}
The process is purely discontinuous, and its actual jumps satisfy
\begin{equation}\label{tenth:nt:general-actual-jump-budget}
 \begin{split}
 \mathbb E\sum_{s<u\le t}
       \min(|\Delta X_u|^2,h|\Delta X_u|)
 &\le\inf_{r>0}\{V_r(s,t)+4hL_r(s,t)\}\\
 &=\int\min(|z|^2,4h|z|)J_{s,t}(dz).
 \end{split}
\end{equation}
In particular, their aggregate small-square and large-first-moment
integral is finite on each such slab.  A Markov property or equality
of the actual jump measure with
\eqref{tenth:nt:reference-jump-budget} is not asserted.
\end{theorem}

\begin{proof}
For a grid $\varepsilon=t_0<\cdots<t_n=T$, put
$\delta_i=t_{i+1}-t_i$.  The pair measures used in
Theorem~\ref{tenth:nt:affine-quadratic} satisfy
Theorem~\ref{tenth:nt:background-cancellation}.  Concatenate their
entire chains.  Their exact aggregate expected jump measure is
\begin{equation}\label{tenth:nt:relative-grid-jumps}
 J^\pi=\sum_i\left[
 \frac{\delta_i}{t_i t_{i+1}}(-t_iV)_\#m
 +\frac1{t_{i+1}}(\delta_iV)_\#m
 \right]\Big|_{\mathbb R^d\setminus\{0\}}.
\end{equation}
Let $F(z)=\min(|z|^2,|z|)$, and choose grids with relative mesh
$\max_i\delta_i/t_i\le\eta\downarrow0$.  Inserting finitely many
observation times preserves this property.

Since $\delta_i/(t_i t_{i+1})=\int_{t_i}^{t_{i+1}}u^{-2}du$,
the backward part of $\int Ff\,dJ^\pi$ for bounded continuous $f$
can be written as
\[
 \int_\varepsilon^T\int u^{-2}
 F(-t_i(u)V)f(-t_i(u)V)\,dm\,du,
\]
where $t_i(u)$ is the left grid endpoint.  It converges by dominated
convergence to $\int Ff\,dJ_{s,t}$ on each prescribed observation
interval.  The dominator is a constant times $u^{-2}F(uV)$, since
$t_i(u)\le u$.  Under \eqref{tenth:nt:orlicz-integrability}, the same
argument permits $\varepsilon\downarrow0$.

The forward weighted mass vanishes.  With
$w_i=\delta_i/t_i\le\eta\le1$, on the $i$th cell one has
\[
 w_i^{-1}F(w_it_iV)
 =\min(w_it_i^2|V|^2,t_i|V|)
 \le\min(\eta u^2|V|^2,u|V|).
\]
It follows that
\begin{equation}\label{tenth:nt:forward-grid-error}
 \sum_i\frac1{t_{i+1}}\int F(\delta_iV)dm
 \le\int_\varepsilon^T\int u^{-2}
       \min(\eta u^2|V|^2,u|V|)\,dm\,du\longrightarrow0.
\end{equation}
Thus the finite measures $FJ^\pi$ converge weakly, with their masses,
to $FJ_{s,t}$.  The reference measure has no mass on any sphere
$|z|=h>0$, since for fixed nonzero $V(x)$ the equation
$u|V(x)|=h$ holds at only one time.  The three truncations in
\eqref{tenth:nt:reference-truncations}, divided by $F$, are bounded
and continuous except on that null sphere.  Hence all three budgets
converge.  This avoids a false monotonicity claim for
$|z|^2\mathbf1_{|z|\le h}$.

There are also uniform bounds.  Radial monotonicity of
$|z|\mathbf1_{|z|>h}$ gives a backward large-first-moment bound
$L_h(s,t)$; the forward term is bounded by $L_{h/\eta}(s,t)$.
Consequently
\[
 L_h^\pi\le2L_h(s,t),\qquad
 \int F\,dJ^\pi\le2\int F\,dJ_{s,t}\quad(\eta\le1).
\]
At a fixed threshold $h$, the small centred martingale has terminal
second moment at most $V_h^\pi$ and therefore uniformly $L^2$-bounded
maxima.  The large centred part has expected total variation at most
$2L_h^\pi$, tending uniformly to zero as $h\to\infty$.
The full maximal displacements are therefore uniformly integrable;
no moment of order strictly greater than one is required.

Fixed marginals give tight finite-dimensional laws.  To include zero,
assign the initial position of law $\nu_\varepsilon$ to artificial
time zero and use Lemma~\ref{tenth:nt:automatic-initial-law}.
Uniform integrability passes all conditional-centering tests against
bounded continuous functions of the finite past.  The maximal-budget
argument \eqref{tenth:nt:general-maximal-budget}, together with the
converging budgets, gives \eqref{tenth:nt:general-process-max}.
The small-martingale $L^2$ maximal bound and the large-part variation
bound give \eqref{tenth:nt:general-process-L1}.

Enumerating the rational times and taking a countable-product weak
limit supplies one common law.  Fixed marginal tightness and the
preceding uniform integrability preserve every finite-past martingale
identity, hence the identities in the natural rational filtration by
a monotone-class argument.  On each applicable compact time slab,
\eqref{tenth:nt:general-process-L1} bounds the expectation of the
rational maximum, so the displacement is of class D.
For fixed $h$, the same bound tends to zero as the interval shrinks,
because $V_h$ and $L_h$ are finite time integrals there.
Upcrossing, right-limit regularization and this $L^1$ continuity give
c\`adl\`ag paths.  Uniform integrability and reverse martingale
convergence give the martingale in the completed right-continuous
filtration.  Weak continuity identifies all real-time marginals, and
rational approximation gives the displayed interval bounds.
For the positive-time-only case, perform this construction on the
countable product indexed by positive rationals; each fixed compact
slab stays away from zero, and the regularizations agree.

To prove pure discontinuity, put $\Phi_h(z)=\min(|z|^2,h|z|)$.
For vectors $a,b$,
\[
 \Phi_h(a+b)\le|a|^2+2h|b|.
\]
Indeed, put $u=|a|$, $v=|b|$.  If $u+v\le h$, expand the square
and use $2u+v\le2h$.  If $u+v\ge h$, the inequality is
$u^2-hu+hv\ge0$, which follows from $u\ge h$ or $v\ge h-u$.
Apply this to the small and large compensated parts, split at any
threshold $r>0$ independent of $h$, across a finite observation
partition.  Orthogonality of the small
martingale increments and the total variation of the large part
give, after passage to the common law,
\begin{equation}\label{tenth:nt:partition-compensated-cost}
 \mathbb E\sum_i\Phi_h(X_{t_i}-X_{t_{i-1}})
 \le V_r(s,t)+4hL_r(s,t)\qquad(r>0).
\end{equation}
For refining deterministic partitions, the left-hand sums converge
in probability to
\[
 [D]^c_t-[D]^c_s+\sum_{s<u\le t}\Phi_h(\Delta X_u).
\]
Indeed, subtract from the ordinary quadratic sums the continuous
function $(|z|^2-h|z|)_+$, which vanishes near zero.  Its sums converge
pathwise to the finite sum over the jumps larger than $h$; the
quadratic sums converge locally in probability for every
semimartingale.  Fatou gives the same bound for this limit.
The minimum over $r>0$ is attained at $r=4h$, and equals
\[
 \int\min(|z|^2,4h|z|)J_{s,t}(dz).
\]
For $h\le1/4$, its integrand is bounded by $\min(|z|^2,|z|)$ and
tends pointwise to zero as $h\downarrow0$.  Dominated convergence
therefore gives $[D]^c=0$, and the remaining assertion is
\eqref{tenth:nt:general-actual-jump-budget}.
\end{proof}

\begin{corollary}[Power-tail and finite-energy consequences]
\label{tenth:nt:integrability-consequences}
Every global weak-$L^\alpha$ bound with $1<\alpha<2$ implies
\eqref{tenth:nt:orlicz-integrability}.  Substitution of
\[
 N_r\le A H_\alpha(s,t)r^{-\alpha},\qquad
 V_r\le\frac{2A H_\alpha(s,t)}{2-\alpha}r^{2-\alpha},\qquad
 L_r\le\frac{\alpha A H_\alpha(s,t)}{\alpha-1}r^{1-\alpha}
\]
in \eqref{tenth:nt:general-process-max} gives precisely the previous
constant $C_\alpha$ and every $p<\alpha$ maximal moment.
Thus all the Newtonian quantitative conclusions remain unchanged.

If $V\in L^2(m)$, then
\eqref{tenth:nt:orlicz-integrability} holds because
$v\log(1+v)\le v^2$.  The all-time displacement is then an $L^2$
martingale and, by Theorem~\ref{tenth:nt:affine-quadratic},
\[
 \mathbb E\|B(X_t-X_s)\|^2
 =(t-s)\int\|BV\|^2dm
\]
without a moment assumption on the automatic initial probability.
\end{corollary}

\subsection{Time zero from one integrable marginal}
\label{eleventh:nt:integrable-endpoint-section}

The logarithmic field condition can be removed when one prescribed
marginal has a finite first moment.  The common terminal marginal
then gives uniform integrability of the refined grids, while the
positive-time jump estimates still eliminate the continuous
martingale part.

\begin{theorem}[Realization from one integrable marginal]
\label{eleventh:nt:integrable-endpoint-process}
Assume \eqref{tenth:nt:general-positive-excess} and
\eqref{tenth:nt:base-integrability}.  Suppose that the automatic
initial probability $\mu=-\operatorname{div}(Vm)$ belongs to
$\mathcal P_1(\mathbb R^d)$.  Equivalently, it suffices that
$\nu_t\in\mathcal P_1$ at one positive time; this property then
holds at every time, including zero.

There is a single c\`adl\`ag, purely discontinuous martingale
$(X_t)_{t\ge0}$ in its completed right-continuous natural filtration,
with $X_0\sim\mu$ and $X_t\sim\nu_t$ for every $t>0$.  It is of
class D on every compact time interval.  On every positive-time
slab $0<s<t$, this same process satisfies
\eqref{tenth:nt:general-process-max},
\eqref{tenth:nt:general-process-L1}, and
\eqref{tenth:nt:general-actual-jump-budget}.
For every $0\le s<t$ and every linear map $B$ to a real Hilbert
space,
\begin{equation}\label{eleventh:nt:integrable-endpoint-energy}
 \mathbb E\|B(X_t-X_s)\|^2
 =(t-s)\int\|BV\|^2\,dm
\end{equation}
with extended values.  Across zero, the weak maximal estimate
\begin{equation}\label{eleventh:nt:integrable-endpoint-max}
 \mathbb P\!\left(\sup_{0\le u\le T}|X_u-X_0|>r\right)
 \le\min\{1,r^{-1}\mathbb E|X_T-X_0|\}
\end{equation}
holds, where, for every $a\in\mathbb R^d$,
\[
 \mathbb E|X_T-X_0|
 \le\int|y-a|\nu_T(dy)+\int|x-a|\mu(dx)<\infty.
\]
A Markov property and a finite expected maximum across zero are
not asserted.
\end{theorem}
\begin{proof}
The fixed-endpoint couplings of
Theorem~\ref{tenth:nt:affine-quadratic} have integrable displacement.
Thus a first moment of either endpoint is equivalent to a first
moment of the other, proving the equivalence in the statement.
They also give $\nu_s\le_{\rm cx}\nu_t$ for $0\le s<t$, with
$\nu_0=\mu$.  For each fixed $T$,
\begin{equation}\label{eleventh:nt:marginal-uniform-integrability}
 \sup_{0\le u\le T}\int_{|x|>2R}|x|\nu_u(dx)
 \le2\int(|x|-R)_+\nu_T(dx)\longrightarrow0.
\end{equation}
Together with Lemma~\ref{tenth:nt:automatic-initial-law}, this
proves $W_1$-continuity of the marginal family on $[0,T]$.

Enumerate the nonnegative rational times, including all integers.
Choose $\varepsilon_n\downarrow0$ below all positive times among
the first $n$ specified times.  On $[\varepsilon_n,n]$, choose a
grid containing these times and the relevant integers, whose
relative mesh tends to zero.  Couple $\mu$ to
$\nu_{\varepsilon_n}$ by
Theorem~\ref{tenth:nt:affine-quadratic}.  Between subsequent
positive grid times use the common-background coupling, retaining
its complete internal chain.  Finite concatenation gives an
ordinary martingale, since its observation marginals now have
finite first moments.

Fixed marginal laws give tightness on every finite product.  A
diagonal extraction therefore gives one law on all rational
coordinates.  Conditional centring passes to this law: for fixed
$s<t$, the increments are uniformly integrable by the fixed
integrable laws $\nu_s,\nu_t$.  Test against bounded continuous
functions of finitely many past coordinates, truncate the
increment, pass to the weak limit, and remove the truncation.
A monotone-class argument gives the martingale property for the
full rational natural filtration.  On $[0,T]$, for integer $T$,
the rational martingale is closed by its integrable terminal
value $X_T$.  Equivalently, the common terminal law $\nu_T$
gives uniform integrability of every preceding grid value and
internal state.  No sum of the first moments of the internal
large jumps is needed at zero.  The ordinary peacock existence
argument in all dimensions is also recorded in
\cite[Theorem 3.2]{eleventhHirschRoynette2013}.

Upcrossing and reverse martingale convergence give right and
left limits.  Weak continuity of the marginals identifies the
law of the right limit at $t$ with $\nu_t$.  For rational $t$,
the right limit $X_{t+}$ satisfies
$\mathbb E[X_{t+}\mid\mathcal F_t^{\mathbb Q}]=X_t$ and has
the same law as $X_t$.  Equality in conditional Jensen for the
strictly convex Lipschitz function $\sqrt{1+|x|^2}$ forces
$X_{t+}=X_t$ almost surely.  The c\`adl\`ag regularizations
agree on overlapping compact intervals.  Reverse conditional
expectations preserve the martingale property in the completed
right-continuous filtration, and the process is of class D
on each compact interval.

We retain the stronger local selection properties.  Fix
$0<s<t$.  Eventually the initial step to $\varepsilon_n$
precedes this interval.  On $[s,t]$, the complete chains have
the exact jump measure \eqref{tenth:nt:relative-grid-jumps}.
Its weighted convergence to
\eqref{tenth:nt:reference-jump-budget} uses only
\eqref{tenth:nt:base-integrability}, since the interval is
bounded away from zero.  Thus the proof of
Theorem~\ref{tenth:nt:orlicz-process} passes the two maximal
estimates to this same limiting process.

For completeness, its pure discontinuity follows from a
local estimate that survives the limit.  Split the internal
increments at amplitude $r$.  The centred small part has
total expected quadratic variation at most $V_r(s,t)$;
the centred large part has expected total variation at most
$2L_r(s,t)$.  The inequality
\[
 \min(|a+b|^2,h|a+b|)\le |a|^2+2h|b|
\]
and weighted convergence of the budgets give, for each finite
observation partition of $[s,t]$,
\[
 \mathbb E\sum_i\min(|X_{u_i}-X_{u_{i-1}}|^2,
                  h|X_{u_i}-X_{u_{i-1}}|)
 \le V_r(s,t)+4hL_r(s,t).
\]
The nonnegative continuous cost passes by Portmanteau.
Refining the observation partitions and using localized
quadratic-variation convergence yields
\begin{equation}\label{eleventh:nt:positive-slab-bracket}
 \mathbb E\!\left([X]^c_t-[X]^c_s+
  \sum_{s<u\le t}\min(|\Delta X_u|^2,h|\Delta X_u|)\right)
 \le V_r(s,t)+4hL_r(s,t).
\end{equation}
Indeed, subtract $(|z|^2-h|z|)_+$ from the ordinary quadratic
sums.  Its sums converge pathwise to the finite sum over jumps
larger than $h$, and Fatou gives the assertion.  Setting $r=4h$
and then letting $h\downarrow0$ forces $[X]^c_t=[X]^c_s$ on
every positive-time interval and gives
\eqref{tenth:nt:general-actual-jump-budget}.  The continuous
bracket is continuous at zero and starts at zero, so it
vanishes on the whole half-line.

Each pair of process coordinates is an admissible coupling,
so Theorem~\ref{tenth:nt:affine-quadratic} proves
\eqref{eleventh:nt:integrable-endpoint-energy}.  Doob's weak
$L^1$ maximal inequality applied to $X_t-X_0$ proves
\eqref{eleventh:nt:integrable-endpoint-max}.
\end{proof}

\subsection{A positive affine excess outside every higher-moment class}
\label{eleventh:nt:nonlog-example-section}

The logarithmic condition is not forced by positivity of the
affine excess.  The following example also shows that the
preceding realization theorem does not conceal a moment
assumption above one.

\begin{proposition}\label{eleventh:nt:nonlog-example}
Fix $d\ge2$, let $\sigma$ be uniform probability on $S^{d-1}$,
and define, for $r>0$,
\begin{equation}\label{eleventh:nt:nonlog-field}
 v(r)=r^{-2}e^{1/r},\qquad w(r)=v(r)^{-1},\qquad
 V(r\theta)=-v(r)\theta,\qquad
 m(d(r\theta))=w(r)\,dr\,\sigma(d\theta).
\end{equation}
Then $m$ is Radon and, for every $t>0$,
\begin{equation}\label{eleventh:nt:nonlog-excess}
 (\operatorname{Id}+tV)_\#m=m+t\nu_t,
 \qquad \nu_t\in\mathcal P(\mathbb R^d),
 \qquad -\operatorname{div}(Vm)=\delta_0.
\end{equation}
Moreover,
\begin{equation}\label{eleventh:nt:nonlog-integrals}
 \int\min(|V|^2,|V|)dm<\infty,
 \qquad \int|V|\log(1+|V|)dm=\infty,
\end{equation}
and the exact tail scales are
\begin{equation}\label{eleventh:nt:nonlog-tails}
 m\{|V|>R\}\sim\frac1{R(\log R)^2},\qquad
 \nu_t\{|y|>R\}\sim\frac1{R(\log R)^2}
 \quad(R\to\infty)
\end{equation}
for every fixed $t>0$.  In particular, every output has a
finite first moment and infinite moment of every order
$p>1$, and the field belongs to no weak-$L^\alpha(m)$ class
with $\alpha>1$.  Nevertheless the whole family has the
c\`adl\`ag purely discontinuous martingale realization of
Theorem~\ref{eleventh:nt:integrable-endpoint-process}.
\end{proposition}
\begin{proof}
In Cartesian coordinates,
\[
 dm(x)=\frac{|x|^{3-d}e^{-1/|x|}}{s_d}\,dx,
 \qquad Vm=-\frac{x}{s_d|x|^d}\,dx.
\]
This proves local finiteness and the distributional source
$-\operatorname{div}(Vm)=\delta_0$.  Direct differentiation gives
\[
 v'(r)=-e^{1/r}(2r^{-3}+r^{-4})<0,\qquad
 v''(r)=e^{1/r}(6r^{-4}+6r^{-5}+r^{-6})>0.
\]
The map $a_t(r)=r-tv(r)$ is therefore a strictly increasing
smooth bijection from $(0,\infty)$ to $\mathbb R$.  Write
$a_t(r_+(R))=R$ and $a_t(r_-(R))=-R$.  The radial density
of the pushforward is
\[
 q_t(R)=\frac{w(r_+(R))}{1-tv'(r_+(R))}
       +\frac{w(r_-(R))}{1-tv'(r_-(R))}.
\]
The negative branch reverses the angle, preserving $\sigma$.
For $r=r_+(R)>R$, convexity gives
$v(R)\ge v(r)+(R-r)v'(r)$.  Since $r-R=tv(r)$,
\begin{equation}\label{eleventh:nt:radial-branch-positivity}
 \frac{w(r_+(R))}{1-tv'(r_+(R))}
 =\frac1{v(r)-(r-R)v'(r)}\ge\frac1{v(R)}=w(R).
\end{equation}
Thus $q_t-w\ge0$.  There is no output atom at zero because
its preimage is one sphere of zero $m$-mass.

Put $W(r)=\int_0^r w(u)du$.  The excess mass inside the
output ball of radius $R$ equals
\[
 M_t(R)=W(r_+(R))-W(r_-(R))-W(R).
\]
As $R\to\infty$, $r_-(R)\downarrow0$.  Monotonicity of $w$
and convexity of $v$ give
\begin{equation}\label{eleventh:nt:radial-excess-mass}
 \frac{t}{1-tv'(R)}
 \le t\frac{v(r_+(R))}{v(R)}
 \le\int_R^{r_+(R)}w(u)du\le t.
\end{equation}
Since $v'(R)\to0$ and $W(r_-(R))\to0$, the positive excess
has total mass $t$.  This proves
\eqref{eleventh:nt:nonlog-excess}.

The integrals in \eqref{eleventh:nt:nonlog-integrals} reduce to
\[
 \int_0^\infty\min(v(r),1)dr<\infty,
 \qquad
 \int_0^\infty\log(1+v(r))dr=\infty.
\]
The first integrand is bounded near zero and is $O(r^{-2})$
at infinity.  The second is at least $r^{-1}$ for $0<r<1$.

If $v(r_A)=A$, substitution of $u=1/r$ gives
\[
 m\{|V|>A\}=W(r_A)
 =\int_{1/r_A}^\infty e^{-u}u^{-4}du
 \sim r_A^4e^{-1/r_A}=\frac{r_A^2}{A}.
\]
Since $r_A\log A\to1$, this proves the field-tail assertion.
For the output,
\[
 \nu_t\{|y|>R\}
 =\frac{t-\int_R^{r_+(R)}w(u)du}{t}
   +\frac{W(r_-(R))}{t}.
\]
The first term is between zero and
$-tv'(R)/(1-tv'(R))=O(R^{-3})$, by
\eqref{eleventh:nt:radial-excess-mass}.  The negative branch
satisfies $tv(r_-(R))=R+r_-(R)$, so
$r_-(R)\log R\to1$ and
\[
 \frac{W(r_-(R))}{t}
 \sim\frac{r_-(R)^2}{tv(r_-(R))}
 \sim\frac1{R(\log R)^2}.
\]
This proves \eqref{eleventh:nt:nonlog-tails} and the stated
moment thresholds.  The weighted background is part of this
example; its field is not asserted to be a Newtonian field
relative to Lebesgue measure.
\end{proof}

\begin{remark}\label{eleventh:nt:zero-time-levy-budget}
Under the base condition alone, the reference measure already
has finite L\'evy integrability on $[0,T]$.  For $v=|V(x)|$,
\[
 \int_0^T u^{-2}\min(u^2v^2,1)du
 =\begin{cases}Tv^2,&Tv\le1,\\2v-T^{-1},&Tv>1.\end{cases}
\]
More precisely,
\[
 V_h(0,T)=\int\min(T|V|^2,h|V|)dm<\infty,
 \qquad
 N_h(0,T)=\int_{|V|>h/T}
       (|V|/h-T^{-1})dm<\infty,
\]
whereas
\[
 L_h(0,T)=\int_{|V|>h/T}|V|
          \log\!\left(\frac{T|V|}{h}\right)dm
\]
can be infinite for every $h,T>0$, as in
Proposition~\ref{eleventh:nt:nonlog-example}.  The logarithm
therefore controls the reference first moment of the large
internal jumps.  Theorem~\ref{eleventh:nt:integrable-endpoint-process}
obtains uniform integrability from a prescribed integrable
terminal marginal instead.  The base condition alone, with
no marginal first moment, gives a coupling from zero to each $t$
separately. Compatibility requires a bound uniform over finite grids.
\end{remark}

\subsection{Finite-grid compatibility without marginal first moments}

A uniform terminal $L^1$ bound on the grids gives the local
superlinear estimates in Theorem~\ref{thirteenth:nt:finite-grid-L1}.
For weakly continuous marginals the criterion can equivalently
be formulated in terms of a superlinear bound on the terminal
displacements.

\label{twelfth:nt:compatibility}

The initial state may fail to be integrable.  Throughout this subsection,
the martingale and class-D assertions concern
\(D_t=X_t-X_0\), and the filtration contains \(X_0\) at time zero.

\begin{lemma}\label{twelfth:nt:stationary-coupling}
Suppose \(A\) and \(B\) have the same probability law on \(\mathbb R^d\),
\(B-A\in L^1\), and \(\mathbb E[B-A\mid A]=0\).
Then \(A=B\) almost surely, without a first-moment assumption on
their common marginal.
\end{lemma}
\begin{proof}
The function \(\psi(x)=\sqrt{1+|x|^2}\) is strictly convex and
\(1\)-Lipschitz.  Equality of the marginals gives equality of the
expectations of \(\min(\psi,K)\).  The differences of these truncated
functions are bounded by \(|B-A|\), so dominated convergence gives
\[
 \mathbb E[\psi(B)-\psi(A)]=0.
\]
The bounded gradient and conditional centring also give
\(\mathbb E[\nabla\psi(A)\cdot(B-A)]=0\).
The strictly convex Bregman remainder consequently has expectation
zero, which forces \(A=B\).
\end{proof}

\begin{theorem}[Exact finite-grid criterion]
\label{twelfth:nt:finite-grid}
Let \((\rho_t)_{0\le t\le T}\) be weakly continuous probability laws
on \(\mathbb R^d\), with \(T>0\).  The following are equivalent.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item There is a c\`adl\`ag process \(X\) with these marginals such that
\(D_t=X_t-X_0\) is a martingale of class D on \([0,T]\).
\item There exist \(C<\infty\) and a finite increasing convex function
\(\Psi:[0,\infty)\to[0,\infty)\), with
\(\Psi(r)/r\to\infty\), such that every finite time grid containing
\(0,T\) has a martingale displacement realization satisfying
\begin{equation}\label{twelfth:nt:grid-Orlicz}
 \mathbb E\Psi(|X_T-X_0|)\le C.
\end{equation}
\end{enumerate}
It suffices in \textup{(ii)} to use a nested sequence of finite grids
whose union is dense in \([0,T]\) and contains \(0,T\).
\end{theorem}
\begin{proof}
Given \textup{(i)}, choose a de la Vall\'ee Poussin function for the
single integrable variable \(|D_T|\), and restrict the process to
each finite grid.

Conversely, choose nested grids with dense union \(Q\), and a law on
each grid satisfying \eqref{twelfth:nt:grid-Orlicz}.  At every grid
time,
\[
 D_t=\mathbb E[D_T\mid\mathcal F_t],
 \qquad \mathbb E\Psi(|D_t|)\le C.
\]
Consequently the displacements, and hence the differences of any
fixed pair of displacements, are uniformly integrable.

Extend each finite-grid law to the countable product
\((\mathbb R^d)^Q\) using independent unused coordinates with their
prescribed marginal laws.  The fixed coordinate marginals make the
extended laws tight: for each \(\varepsilon>0\), choose compact
coordinate sets whose failure probabilities have sum less than
\(\varepsilon\), and take their compact product.  A subsequence
therefore converges weakly on this Polish product.

For a bounded continuous test of finitely many past coordinates,
truncate the tested displacement increment, pass to the weak limit,
and remove the truncation by uniform integrability.  This proves
the martingale identities at all times in \(Q\).  A monotone class
argument permits bounded Borel past tests.  Lower semicontinuity
preserves \eqref{twelfth:nt:grid-Orlicz}, so on \(Q\) the
displacement is closed by \(D_T\in L^1\).

Coordinatewise upcrossing bounds give finite left and right limits.
Right regularization gives a c\`adl\`ag displacement martingale in the
right-continuous filtration, still closed by \(D_T\).  More explicitly,
the right limit at \(t<T\) is
\(\mathbb E[D_T\mid\mathcal F_{t+}]\), by conditional-expectation
convergence.  Weak continuity identifies the marginal of
\(X_0+D_{t+}\) with \(\rho_t\).  At an original grid time, the state
and its right limit form a centred integrable displacement coupling
of the same marginal.  Lemma~\ref{twelfth:nt:stationary-coupling}
makes them equal.  In particular \(D_{0+}=D_0=0\).
The terminal left limit is
\(\mathbb E[D_T\mid\mathcal F_{T-}]\); it has the same marginal
after adding \(X_0\), and the same lemma identifies it with \(D_T\).
The right limits at the remaining times have the prescribed
marginals by weak continuity.  Terminal closure makes the
displacement of class D.
\end{proof}

Two-time displacement control alone cannot imply the hypothesis of
Theorem~\ref{twelfth:nt:finite-grid}.  The next construction strengthens
this obstruction by allowing the optimal zero-to-time displacement
cost to tend to zero.

\begin{theorem}[Failure of pairwise-to-process compatibility]
\label{twelfth:nt:pairwise-obstruction}
There is a weakly continuous family
\((\rho_t)_{0\le t\le1}\) of probability laws on \(\mathbb R^2\)
such that every pair admits an integrable conditionally centred
displacement coupling.  If
\[
 c(s,t)=
 \inf_{\substack{X\sim\rho_s,\ Y\sim\rho_t\\
       Y-X\in L^1,\ \mathbb E[Y-X\mid X]=0}}
       \mathbb E|Y-X|,
\]
then
\begin{equation}\label{twelfth:nt:uniform-pair-continuity}
 \lim_{\delta\downarrow0}
 \sup_{\substack{0\le s\le t\le1\\t-s\le\delta}}c(s,t)=0.
\end{equation}
In particular \(c(0,t)\to0\) as \(t\downarrow0\).
Every finite grid admits a martingale displacement realization.
Nevertheless, there is no process with all these marginals for which
\(X_t-X_0\) is an integrable martingale.  This last assertion requires
no path regularity assumption.  Every marginal in the example has
infinite absolute first moment.
\end{theorem}
\begin{proof}
For \(n\ge2\), let \(U_n\) be uniform on \(\{1,\ldots,n\}\), and let
\(\varepsilon\) be an independent symmetric sign.  Define
\[
 \alpha_n=\mathcal L(U_n),\qquad
 \eta_n=\mathcal L(U_n+\varepsilon/2),\qquad
 \beta_n=\mathcal L(U_n+\varepsilon).
\]
The half-step gives a martingale from \(\alpha_n\) to \(\eta_n\).
Given \((U_n,\varepsilon)\), move from \(U_n+\varepsilon/2\) to
\(U_n+\varepsilon\) with probability \(3/4\), and to
\(U_n-\varepsilon\) with probability \(1/4\).  Its conditional mean is
the present state, and its terminal law is \(\beta_n\).  This gives
an explicit two-step martingale.

Every coupling from \(\alpha_n\) to \(\eta_n\) moves at least \(1/2\),
since the supports are integer and half-integer lattices.
There is, however, a centred coupling from \(\alpha_n\) to \(\beta_n\)
of cost
\begin{equation}\label{twelfth:nt:lattice-cheap}
 \frac2{n+1}.
\end{equation}
To construct it, retain all interior mass and half the mass at each
endpoint \(1,n\).  Send the remaining mass at \(1\) to \(0,n+1\)
in proportions \(n/(n+1),1/(n+1)\), and send the remaining mass at
\(n\) to these endpoints in the opposite proportions.
The conditional barycentres are \(1,n\), the terminal masses agree
with \(\beta_n\), and the two endpoint contributions to the cost
are each \(1/(n+1)\).

For \(k\ge1\), put
\[
 w_k=2^{-k},\qquad a_k=\frac{2^k}{k},\qquad n_k=2^k,
 \qquad b_k=2^{-k}.
\]
Scale the first coordinate of the preceding three laws by \(a_k\)
and assign the fixed second coordinate \(b_k\); call the resulting
laws \(\alpha_k,\eta_k,\beta_k\).
Set
\[
 \ell_k=2^{-(k+1)},\qquad r_k=2^{-k},\qquad
 \tau_k=\tfrac12(\ell_k+r_k).
\]
Let \(\rho_t^k\) equal \(\alpha_k\) until \(\ell_k\), interpolate
linearly to \(\eta_k\) on \([\ell_k,\tau_k]\), interpolate linearly
to \(\beta_k\) on \([\tau_k,r_k]\), and then remain at \(\beta_k\).
Each interpolation is realized by performing its centred jump at
an independent uniformly distributed time in that half-interval.
Thus each finite-support component has an ordinary martingale
realization.  Define
\[
 \rho_t=\sum_{k\ge1}w_k\rho_t^k.
\]
Dominated convergence for bounded continuous tests gives weak
continuity.  All first-coordinate values are nonnegative, and the
mean in component \(k\) is \(a_k(n_k+1)/2\) at every time.  Hence
all absolute first moments are infinite.

When \(s>0\), only finitely many component intervals intersect
\([s,t]\).  Couple all other components diagonally and use their
explicit processes in the finitely many changing components.
This gives an integrable centred coupling.
When \(s=0\), couple each finished component by
\eqref{twelfth:nt:lattice-cheap}; the total cost is at most
\begin{equation}\label{twelfth:nt:lattice-direct-sum}
 \sum_{k\ge1}\frac{2}{k(2^k+1)}<\infty.
\end{equation}
There is at most one active component, whose contribution can be
bounded by \(w_ka_k=1/k\); the remaining components stay fixed.
As \(t\downarrow0\), the finished and active indices tend to infinity,
so the tail of \eqref{twelfth:nt:lattice-direct-sum} and the active
bound tend to zero.  More generally, for
\(0\le s\le t\le2^{-N}\), use the inexpensive direct coupling in
every fully traversed component and the explicit component process
in the at most two partially traversed components.  Each partial
component costs at most \(2w_ka_k=2/k\), since any two states of
its process differ by at most \(2a_k\) when its retained \(U_{n_k}\)
is fixed.  Therefore
\[
 c(s,t)\le
 \sum_{k\ge N}\frac{2}{k(2^k+1)}+\frac4N
 \le\frac{4+2^{2-N}}N.
\]
On an interval bounded away from zero, only finitely many
components change.  Their uniform jump-time distributions give
an expected total variation over \([s,t]\) bounded by a finite
constant times \(t-s\).  Combining this fact with the preceding
bound proves \eqref{twelfth:nt:uniform-pair-continuity}.
Concatenating pair couplings along any finite grid gives its
martingale displacement realization.

Suppose a common process existed, and write \(B_t\) for its second
coordinate.  It is a bounded ordinary martingale with constant
marginal second moment.  Thus
\[
 \mathbb E|B_t-B_0|^2
 =\mathbb E B_t^2-\mathbb E B_0^2=0.
\]
The tag is consequently conserved simultaneously at the countably
many times \(\tau_k\) and \(1\).  On the event \(\{B_0=b_k\}\), the
first coordinate belongs to \(a_k\mathbb Z\) initially and to
\(a_k(\mathbb Z+1/2)\) at time \(\tau_k\).  Therefore, with
\(D_t=X_t-X_0\),
\[
 \mathbb E[|D_{\tau_k}|;B_0=b_k]\ge
 \frac{w_ka_k}{2}=\frac1{2k}.
\]
Conditional Jensen, the martingale identity
\(D_{\tau_k}=\mathbb E[D_1\mid\mathcal F_{\tau_k}]\), and the
\(\mathcal F_0\)-measurability of the tag give
\[
 \mathbb E[|D_1|;B_0=b_k]\ge\frac1{2k}.
\]
Summing contradicts \(D_1\in L^1\).
More precisely, every realization on a grid containing
\(0,1,\tau_1,\ldots,\tau_N\) satisfies
\begin{equation}\label{twelfth:nt:harmonic-grid}
 \mathbb E|D_1|\ge\frac12\sum_{k=1}^N\frac1k.
\end{equation}
This proves the asserted failure already through a sequence of
finite-grid lower bounds.
\end{proof}

The lattice distinction between inexpensive and expensive martingale
couplings is related to the examples in
\cite{twelfthJourdainShao2023}.  The construction above gives every
coupling and calculation explicitly.  It concerns probability laws
without first moments and therefore is not an ordinary peacock
existence statement.

\subsection{Matrix flux and restrictions on affine counterexamples}
\label{twelfth:nt:base-flux}

We now return to the affine excess assumptions
\eqref{tenth:nt:general-positive-excess}--\eqref{tenth:nt:base-integrability}.
Write
\[
 I=\int\min(|V|^2,|V|)\,dm,
 \qquad \mu=-\operatorname{div}(Vm),\qquad \nu_0=\mu.
\]
Lemma~\ref{tenth:nt:automatic-initial-law} gives the initial
probability and weak continuity.

\begin{theorem}[Positive matrix flux under base integrability]
\label{twelfth:nt:matrix-flux}
For every \(t>0\), the formula
\begin{equation}\label{twelfth:nt:matrix-flux-definition}
 \mathsf A_t
 =\int_0^1\theta\,(T_{\theta t})_\#
       (V\otimes V\,m)\,d\theta
 =\frac1{t^2}\int_0^t s\,(T_s)_\#
       (V\otimes V\,m)\,ds
\end{equation}
defines a positive semidefinite locally finite matrix measure.
For every \(T>0\),
\begin{equation}\label{twelfth:nt:weighted-flux}
 \begin{split}
 \int_0^T\int
   \frac{\operatorname{tr}\mathsf A_t(dy)}{1+|y|^2}\,dt
 &\le\int\min\!\left(\frac T2|V|^2,\pi|V|\right)dm\\
 &\le\max(T/2,\pi)I .
 \end{split}
\end{equation}
At each fixed positive time,
\begin{equation}\label{twelfth:nt:fixed-flux}
 \int\frac{\operatorname{tr}\mathsf A_t(dy)}{1+|y|^2}
 \le\int\min\!\left(\frac12|V|^2,\frac\pi t|V|\right)dm<\infty.
\end{equation}
For every \(f\in C_c^2(\mathbb R^d)\), the map \(t\mapsto\nu_t(f)\)
is continuously differentiable on \((0,\infty)\), and
\begin{equation}\label{twelfth:nt:positive-FPE}
 \frac d{dt}\nu_t(f)=\mathsf A_t(D^2f).
\end{equation}
Thus \(\partial_t\nu_t=\operatorname{div}^2\mathsf A_t\) in the
distributional sense, with the initial trace \(\mu\).
\end{theorem}
\begin{proof}
Fix \(x,v\ne0\).  The contribution of this pair to the left side
of \eqref{twelfth:nt:weighted-flux} is
\[
 \int_0^1\int_0^T
 \frac{\theta|v|^2}{1+|x+\theta tv|^2}\,dt\,d\theta.
\]
Dropping the denominator bounds it by \(T|v|^2/2\).
For the second bound, set \(r=\theta t|v|\) in the inner integral.
The contribution is at most
\[
 |v|\int_0^1\int_0^{\theta T|v|}
       \frac{dr\,d\theta}{1+|x+r\widehat v|^2}
 \le\pi|v|.
\]
Indeed, after resolving \(x\) into components parallel and
orthogonal to \(\widehat v\), the full-line reciprocal-quadratic
integral equals \(\pi/\sqrt{1+|x_\perp|^2}\le\pi\).
Tonelli gives \eqref{twelfth:nt:weighted-flux}.
At a fixed time, the expression
\[
 \frac1{t^2}\int_0^t
       \frac{s|v|^2}{1+|x+sv|^2}\,ds
\]
is at most \(|v|^2/2\), and is also at most
\(\pi|v|/t\), since \(s/t^2\le1/t\).
This proves \eqref{twelfth:nt:fixed-flux}.
Positivity is immediate, and the weighted bound makes the trace,
hence every entry, finite on compact sets.

For completeness, the unweighted directional integrand needed in
the differentiation is locally integrable in space-time down to zero.
The same line calculation gives
\[
 \int_0^T\frac{|v|^2}{1+|x+sv|^2}\,ds
 \le\min(T|v|^2,\pi|v|).
\]
If \(D^2f\) is supported in \(B_R\), then
\[
 B_f(s)=\int V(x)^TD^2f(T_sx)V(x)\,dm(x)
\]
belongs to \(L^1(0,T)\), because its absolute integral is at most
\[
 \|D^2f\|_\infty(1+R^2)
       \int\min(T|V|^2,\pi|V|)\,dm<\infty.
\]
Taylor's integral remainder and the established compact-test
affine identity therefore give
\[
 \nu_t(f)=\mu(f)
    +\frac1t\int_0^t(t-s)B_f(s)\,ds .
\]
The right side is continuously differentiable at every positive
time, with derivative
\[
 \frac1{t^2}\int_0^t sB_f(s)\,ds
 =\mathsf A_t(D^2f).
\]
This proves \eqref{twelfth:nt:positive-FPE}.  Integrating it against
a smooth compactly supported space-time test and using weak
continuity at zero gives the asserted initial trace.
\end{proof}

The matrix flux need not be absolutely continuous with respect to
\(dt\,\nu_t(dy)\).  The positive equation therefore does not by
itself assert a diffusion or a trace realization.  In particular,
\eqref{twelfth:nt:weighted-flux} does not establish the terminal
displacement bound in Theorem~\ref{twelfth:nt:finite-grid}.

\begin{proposition}[Summable control of tagged affine components]
\label{twelfth:nt:tagged-affine}
Let an affine component have excess mass \(p>0\), background \(m\),
field \(V\), and base budget \(I<\infty\):
\[
 (T_t)_\#m=m+t\nu_t,\qquad \nu_t(\mathbb R^d)=p.
\]
The initial law has the same mass.  For each \(0<t\le T\), there is
a centred coupling \(\pi_t\) of mass \(p\) from the initial excess
to \(\nu_t\), with
\begin{equation}\label{twelfth:nt:component-cost}
 \int|y-x|\,d\pi_t
 \le2\sqrt{c_TpI}+2c_TI,\qquad c_T=\max(1,T).
\end{equation}
Consequently, independently tagged components with
\(\sum_kp_k=1\) and \(\sum_kI_k=I<\infty\) have the summable
uniform envelope
\begin{equation}\label{twelfth:nt:component-sum}
 \sum_k\inf_{\pi_t^k}\int|y-x|\,d\pi_t^k
 \le\sum_k\bigl(2\sqrt{c_Tp_kI_k}+2c_TI_k\bigr)
 \le2\sqrt{c_TI}+2c_TI.
\end{equation}
The same estimate holds if a different time \(t_k\in(0,T]\)
is selected in each component.
\end{proposition}
\begin{proof}
Normalize the background and excess by \(p\), and use
Theorem~\ref{tenth:nt:background-cancellation} and the time-zero
limit in Theorem~\ref{tenth:nt:affine-quadratic}.
With cutoff one, the limiting direct jump measure
\(t^{-1}(tV)_\#m\) has small-square and large-linear budgets
\[
 K_t=t\int_{t|V|\le1}|V|^2\,dm,\qquad
 L_t=\int_{t|V|>1}|V|\,dm.
\]
The centred small-jump \(L^2\) and centred large-jump variation
decomposition gives
\[
 \int|y-x|\,d\pi_t\le2\sqrt{pK_t}+2L_t.
\]
This bound also follows directly by taking the positive-time pair
couplings to zero: their backward compensated budgets vanish,
their forward budgets tend to the displayed quantities, and their
terminal increments are uniformly integrable as proved in
Theorem~\ref{tenth:nt:affine-quadratic}.

For \(0<t\le T\), pointwise comparison with
\(\min(|V|^2,|V|)\) gives \(K_t\le c_TI\) and \(L_t\le c_TI\).
This proves \eqref{twelfth:nt:component-cost}.
Finally,
\[
 \sum_k\sqrt{p_kI_k}
 \le\sqrt{\Bigl(\sum_kp_k\Bigr)\Bigl(\sum_kI_k\Bigr)}
 =\sqrt I,
\]
so \eqref{twelfth:nt:component-sum} follows.
The bound is uniform over the selected component times.
\end{proof}

The divergent sum of forced midpoint costs in
Theorem~\ref{twelfth:nt:pairwise-obstruction} contradicts
\eqref{twelfth:nt:component-sum}.  Thus that obstruction cannot be
embedded by independently translating, rescaling, tagging and
summing affine components with finite total base budget.
Moreover, if a bounded linear tag \(Bx\) has the same marginal at
two times, every centred coupling has zero tag displacement by
Lemma~\ref{twelfth:nt:stationary-coupling}.  The exact quadratic
identity \eqref{tenth:nt:affine-quadratic-equation} then gives
\(\int|BV|^2\,dm=0\).  Hence the affine maps themselves preserve
the tag fibers, and their field budgets disintegrate additively.
A conserved linear tag cannot conceal flux that crosses its fibers.

These results leave the base-only affine realization question open.
They identify a false general extension principle and prove that
its explicit obstruction is excluded by the additive field budget.
The remaining issue is a common superlinear terminal-displacement
bound for full finite grids within an untagged affine family.

\subsection{A process for every positive affine excess family}

Let $V:\mathbb R^d\to\mathbb R^d$ be measurable and finite
$m$-almost everywhere, and put $T_t(x)=x+tV(x)$.  Suppose that
\begin{equation}\label{tenth:nt:affine-excess}
 (T_t)_\#m=m+t\nu_t\quad(t>0),\qquad
 \nu_t\text{ is a probability},\qquad
 \nu_t\Rightarrow\mu\quad(t\downarrow0),
\end{equation}
and that
\begin{equation}\label{tenth:nt:affine-weak-field}
 m\{|V|>r\}\le Ar^{-\alpha}\quad(r>0),
 \qquad1<\alpha<2.
\end{equation}
Define
\begin{equation}\label{tenth:nt:temporal-budget}
 H_\alpha(s,t)=\int_s^t u^{\alpha-2}\,du
 =\frac{t^{\alpha-1}-s^{\alpha-1}}{\alpha-1}.
\end{equation}

\begin{theorem}[Martingale realization of an affine excess family]
\label{tenth:nt:affine-process}
Under \eqref{tenth:nt:affine-excess}--\eqref{tenth:nt:affine-weak-field},
there is one c\`adl\`ag process $(X_t)_{t\ge0}$ with
\[
 \mathcal L(X_0)=\mu,\qquad\mathcal L(X_t)=\nu_t\quad(t>0),
\]
such that $D_t=X_t-X_0$ is a martingale in a filtration containing
$X_0$.  It is uniformly integrable on every bounded time interval.
For every $0\le s<t$ and $r>0$,
\begin{equation}\label{tenth:nt:affine-process-max}
 \boxed{\quad
 \mathbb P\!\left(\sup_{s\le u\le t}|X_u-X_s|>r\right)
 \le\min\{1,A C_\alpha H_\alpha(s,t)r^{-\alpha}\}.
 \quad}
\end{equation}
For every $0<p<\alpha$, the same process satisfies
\begin{equation}\label{tenth:nt:affine-process-moment}
 \mathbb E\sup_{s\le u\le t}|X_u-X_s|^p
 \le\frac{\alpha}{\alpha-p}
       \bigl(A C_\alpha H_\alpha(s,t)\bigr)^{p/\alpha}.
\end{equation}
In particular,
\begin{equation}\label{tenth:nt:all-interval-centering}
 X_t-X_s\in L^1,\qquad
 \mathbb E[X_t-X_s\mid\mathcal F_s]=0.
\end{equation}
\end{theorem}

\begin{proof}
For $0<s<t$, define
\begin{equation}\label{tenth:nt:affine-two-time-kernel}
 \Pi_{s,t}
 =\frac1s\int\left[
  \left(1-\frac st\right)\delta_{(T_sx,x)}
  +\frac st\delta_{(T_sx,T_tx)}\right]m(dx).
\end{equation}
Its marginals are $m/s+\nu_s$ and $m/s+\nu_t$.  The identity
\[
 T_sx=\left(1-\frac st\right)x+\frac stT_tx
\]
proves its martingale property after disintegration over the first
coordinate.  The conditional first moments are finite by local
finiteness of $(T_s)_\#m$ and the large-jump bound below.  Its two
possible jumps are $-sV(x)$ and $(t-s)V(x)$.  Thus its aggregate
off-diagonal jump measure satisfies
\begin{equation}\label{tenth:nt:two-time-tail}
 J_{s,t}\{|z|>r\}
 \le A\Theta_\alpha(s,t)r^{-\alpha},\qquad
 \Theta_\alpha(s,t)
 =\frac{t-s}{t}s^{\alpha-1}+\frac{(t-s)^\alpha}{t}.
\end{equation}
Theorem~\ref{tenth:nt:background-cancellation} supplies the associated
killed martingale chain from $\nu_s$ to $\nu_t$.

On a finite grid $\varepsilon=t_0<t_1<\cdots<t_n=T$, concatenate
these entire chains conditionally on their successive terminal
positions.  Each segment has its prescribed initial marginal.
Their expected jump measures therefore add exactly, by
\eqref{tenth:nt:exact-jump-occupation}.  Their increments remain
conditionally centred.  Optional sampling of the resulting uniformly
integrable displacement martingale gives the martingale property at
the specified grid times.

For $a=\alpha-1\in(0,1)$,
\begin{equation}\label{tenth:nt:uniform-grid-budget}
 \Theta_\alpha(s,t)
 \le2^{1-a}\int_s^t u^{a-1}\,du.
\end{equation}
To check this, put $v=s/t$ and use
$v^a+(1-v)^a\le2^{1-a}$ and $1-v^a\ge a(1-v)$.
For a refining grid on a fixed positive-time interval,
\begin{equation}\label{tenth:nt:refined-grid-budget}
 \sum_i\Theta_\alpha(t_i,t_{i+1})
 \longrightarrow H_\alpha(s,t).
\end{equation}
The first summands are Riemann sums for the integral.  If $h$ is the
mesh, the sum of the second summands is at most
\[
 h^{\alpha-1}\sum_i\frac{t_{i+1}-t_i}{t_{i+1}}
 \le h^{\alpha-1}\log(T/\varepsilon).
\]
Choose $\varepsilon\downarrow0$ and $h\le\varepsilon^2$ to include
time zero.  This error tends to zero, and the first sum converges to
$H_\alpha(0,T)$.  Finitely many prescribed observation times can be
included in the grids.

Apply \eqref{tenth:nt:general-maximal-budget} once to the entire
concatenation, using its sum of expected jump measures.  Its constant
is $A C_\alpha\sum_i\Theta_\alpha(t_i,t_{i+1})$.  This retains the
integrable temporal budget in \eqref{tenth:nt:refined-grid-budget}.

Fix a finite set of positive observation times.  On the refining grids
just described, assign the initial position of law $\nu_\varepsilon$
to an artificial time zero.  The time-zero marginal converges to
$\mu$, and every positive observation marginal is fixed, so these
joint laws are tight.  Fix $p\in(1,\alpha)$.
Equations \eqref{tenth:nt:background-moment} and
\eqref{tenth:nt:uniform-grid-budget} give uniform $L^p$ bounds on the
observed increments.  Conditional-centering identities tested against
bounded continuous functions of all preceding positions therefore
pass to weak limits.  Portmanteau and
\eqref{tenth:nt:refined-grid-budget} pass the maximal tail estimate
for every maximum over finitely many observation times.  Integration
of that capped tail gives the moment bound.

Enumerate the nonnegative rational times.  Apply this finite-dimensional
construction to successively larger finite subsets containing zero,
and extend each law to the remaining coordinates with their fixed
marginals.  The extended laws are tight on the countable product:
choose compact coordinate sets with summable excluded probabilities,
and take their compact product.  A weak subsequential limit has all
required marginals.  For each fixed finite selection, the uniform
$L^p$ control passes the martingale identities to the limit.  A
monotone-class argument gives the martingale property in the natural
rational-time filtration, including $X_0$.  The maximal bounds pass
first to finite rational sets and then to all rational times in an
interval by monotone convergence.

On every bounded horizon the rational displacement martingale is
$L^p$-bounded.  Coordinatewise upcrossing and the maximal bound give
finite left and right limits almost surely.  Define $D_t$ by right
limits along rational times.  The bound
\[
 \mathbb E|D_t-D_s|^p
 \le\frac{\alpha}{\alpha-p}
       \bigl(A C_\alpha H_\alpha(s,t)\bigr)^{p/\alpha}
\]
at rational times shows that the right-limit version agrees with
every prescribed rational variable, because $H_\alpha(s,t)\to0$ as
$t\downarrow s$.  At zero the maximal bound along a geometric
sequence gives almost sure right continuity.  The right-limit
construction is c\`adl\`ag on each bounded horizon and consistent
across horizons.

Use the completed right-continuous filtration generated by this
process and $X_0$.  Uniform integrability and reverse martingale
convergence pass the conditional expectations to this filtration.
Thus $D_t$ is a martingale and
\eqref{tenth:nt:all-interval-centering} holds at every pair of real
times.  The two-time estimate \eqref{tenth:nt:two-time-tail} implies
weak continuity of $\nu_t$ at positive times; continuity at zero is
assumed.  The right-limit version consequently has law $\nu_t$ at
every real time.  Finally, approximate the endpoints and interior
times by rationals.  C\`adl\`ag paths and Fatou pass the maximal bound
to every real interval, proving
\eqref{tenth:nt:affine-process-max}.  Integrating the capped tail gives
\eqref{tenth:nt:affine-process-moment}.
\end{proof}

\begin{remark}
The construction proves the martingale property in displacement,
including when $X_0$ has no first moment.  If $X_0$ is integrable,
$(X_t)$ itself is an ordinary martingale.  A Markov property is not
asserted.  The tail and convex-order estimates below are unconditional;
the centring identity is conditional on the entire past.
\end{remark}

\subsection{All Newtonian sources and every time interval}

For the Newtonian family take $m=dx$, $V=-g_\mu$,
$\alpha=\beta=d/(d-1)$ and
\[
 A_d=2^\beta s_d^{1-\beta}.
\]
Theorem~\ref{thm:main}, the continuity theorem and
\eqref{ninth:nt:newtonian-weak} give all hypotheses of
Theorem~\ref{tenth:nt:affine-process} whenever $d\ge3$.

\begin{corollary}[One martingale realization for all Newtonian times]
\label{tenth:nt:newtonian-alltime}
For every probability source $\mu$ on $\mathbb R^d$, $d\ge3$, one
c\`adl\`ag process has marginals
\[
 \mathcal L(X_0)=\mu,\qquad
 \mathcal L(X_t)=\nu_t[\mu]\quad(t>0),
\]
and its displacement $D_t=X_t-X_0$ is a martingale.  No source moment,
density or support assumption is needed.  For every $0\le s<t$,
\begin{equation}\label{tenth:nt:newtonian-max}
 \mathbb P\!\left(\sup_{s\le u\le t}|X_u-X_s|>r\right)
 \le\min\left\{1,
 \frac{A_d C_\beta}{\beta-1}
 \frac{t^{\beta-1}-s^{\beta-1}}{r^\beta}\right\}.
\end{equation}
The same process satisfies the moment bound
\eqref{tenth:nt:affine-process-moment} for every $0<p<\beta$.
The power $p/d$ of time from zero and the uniform moment range
$p<d/(d-1)$ are optimal by the point source.
\end{corollary}

The process simultaneously controls every convex increment cost on
every time interval.  Set
\begin{equation}\label{tenth:nt:effective-interval-time}
 \vartheta(s,t)
 =\bigl(t^{1/(d-1)}-s^{1/(d-1)}\bigr)^{d-1},
 \qquad
 \Lambda_d^{\rm time}
 =\frac{4\beta d}{m_d}
   \left(\frac{C_\beta}{\beta-1}\right)^{1/\beta},
\end{equation}
where $m_d$ is defined in \eqref{ninth:nt:constants}.  Then
\begin{corollary}[Simultaneous convex displacement control]
\label{tenth:nt:alltime-convex}
For the process in Corollary~\ref{tenth:nt:newtonian-alltime},
\begin{equation}\label{tenth:nt:alltime-convex-equation}
 \mathcal L(X_t-X_s)
 \le_{\rm cx}
 (z\mapsto\Lambda_d^{\rm time}z)_\#\kappa_{\vartheta(s,t)}
 \qquad(0\le s<t).
\end{equation}
\end{corollary}
\begin{proof}
The increment is centred.  Its tail in
\eqref{tenth:nt:newtonian-max} has spatial scale
\[
 a=2\left(\frac{C_\beta}{\beta-1}\right)^{1/\beta}
       \left(\frac{\vartheta(s,t)}{s_d}\right)^{1/d}.
\]
Apply Lemma~\ref{ninth:nt:tail-to-convex} and the scaling identity
$\kappa_u=\mathcal L((u/s_d)^{1/d}SU)$ used in that lemma.
\end{proof}

\begin{remark}
For a fixed endpoint, Theorem~\ref{ninth:nt:universal} gives
a smaller constant. For radial sources, Theorem~\ref{thm:radial-principal}
gives factor one in every dimension. Here a single process controls
the maximum on each interval. The proof uses $\beta<2$ in its aggregate small-jump second
moment; it leaves the planar all-source endpoint and the unrestricted
factor-one comparison open.
\end{remark}

\subsection{Extended quadratic cost on every interval}

\begin{theorem}[Quadratic interval identity]
\label{tenth:nt:interval-quadratic}
Let $d\ge2$, let $\mu$ be any probability measure, and let
$0\le s<t$, with $\nu_0[\mu]=\mu$.  Suppose $(Y_s,Y_t)$ is any
coupling of $\nu_s[\mu]$ and $\nu_t[\mu]$ such that
\[
 Y_t-Y_s\in L^1,\qquad
 \mathbb E[Y_t-Y_s\mid Y_s]=0.
\]
For every linear map $B:\mathbb R^d\to\mathcal H$ into a real Hilbert
space,
\begin{equation}\label{tenth:nt:interval-quadratic-equation}
 \boxed{\qquad
 \mathbb E\|B(Y_t-Y_s)\|^2
 =(t-s)\int_{\mathbb R^d}\|Bg_\mu(x)\|^2\,dx.
 \qquad}
\end{equation}
The equality allows infinite values and assumes no marginal moment.
\end{theorem}

\begin{proof}
For a Lipschitz function $\phi$, bounded clipping makes its finite
difference under an integrable-increment coupling depend only on the
marginals.  Theorem~\ref{thm:transport} supplies such a coupling from
$\mu$ to each $\nu_u[\mu]$ in every dimension $d\ge2$.
The cutoff proof of
\eqref{ninth:nt:finite-lipschitz-difference}, which uses only
integrability of the increment at this stage, identifies the finite
convex Lipschitz gap as $u^{-1}\int R_u^\mu[\phi]$.
Subtract these two finite gaps.  Bounded clipping justifies their
additivity even when the separate marginal integrals are infinite.
For smooth convex Lipschitz $\phi$ this gives
\begin{equation}\label{tenth:nt:finite-interval-remainder}
 \mathbb E[\phi(Y_t)-\phi(Y_s)]
 =\int_{\mathbb R^d}\int_0^t w_{s,t}(r)
   g_\mu(x)^{\mathsf T}D^2\phi(x-rg_\mu(x))g_\mu(x)\,dr\,dx,
\end{equation}
where
\[
 w_{s,t}(r)=
  \left(1-\frac rt\right)\mathbf1_{[0,t]}(r)
  -\left(1-\frac rs\right)\mathbf1_{[0,s]}(r),
\]
with the second term omitted at $s=0$.
This weight is nonnegative: on $[0,s]$ it equals
$r(1/s-1/t)$, and on $[s,t]$ it equals $1-r/t$.
Its integral is $(t-s)/2$.

Apply \eqref{tenth:nt:finite-interval-remainder} to
\[
 \phi_R(x)=2R^2\left(\sqrt{1+\|Bx\|^2/R^2}-1\right).
\]
As in Theorem~\ref{ninth:nt:quadratic-identity},
$D^2\phi_R\uparrow2B^*B$.  Conditional centring removes the bounded
linear-gradient term on the coupling side, leaving increasing
nonnegative Bregman remainders converging to
$\|B(Y_t-Y_s)\|^2$.  The nonnegative temporal weight permits monotone
convergence on the other side.  Its limit is
$2\int_0^t w_{s,t}(r)\,dr\int\|Bg_\mu\|^2$, which is the right side
of \eqref{tenth:nt:interval-quadratic-equation}.
\end{proof}

\begin{corollary}[Finite-energy displacement process]
\label{tenth:nt:finite-energy-process}
If $d\ge3$ and $g_\mu\in L^2$, the process in
Corollary~\ref{tenth:nt:newtonian-alltime} has an $L^2$ displacement
martingale $D_t=X_t-X_0$.  It satisfies
\[
 \mathbb E[(D_t-D_s)(D_t-D_s)^{\mathsf T}]
 =(t-s)\int g_\mu g_\mu^{\mathsf T}\,dx,
 \qquad
 \mathbb E\sup_{0\le u\le T}|D_u|^2
 \le4T\int|g_\mu|^2\,dx.
\]
Both absolute marginal second moments may be infinite.  The covariance
identity concerns its expectation; no independence of increments or
deterministic quadratic variation is assumed.
\end{corollary}
\begin{proof}
Theorem~\ref{tenth:nt:interval-quadratic} gives the scalar quadratic
identities.  Polarization gives the covariance matrix, and Doob's
$L^2$ inequality gives the maximal estimate.
\end{proof}

\subsection{Pure discontinuity and integrable jump budgets}

Write $b(s,t)=A C_\alpha H_\alpha(s,t)$ for the deterministic additive
budget in Theorem~\ref{tenth:nt:affine-process}.  For a c\`adl\`ag
process, write $\Delta D_u=D_u-D_{u-}$, and let $[D]^c$ denote the
trace of the continuous part of its quadratic variation.

\begin{corollary}[Pure discontinuity and actual jump control]
\label{tenth:nt:purely-discontinuous}
The displacement martingale in Theorem~\ref{tenth:nt:affine-process}
has zero continuous local martingale part.  For every $0\le s<t$ and
$r>0$,
\begin{equation}\label{tenth:nt:actual-jump-count}
 \mathbb E\#\{u\in(s,t]:|\Delta D_u|>r\}
 \le b(s,t)r^{-\alpha}.
\end{equation}
For every $q>\alpha$, $0<p<\alpha$ and $h>0$,
\begin{align}
 \mathbb E\sum_{s<u\le t}|\Delta D_u|^q
      \mathbf1_{\{|\Delta D_u|\le h\}}
 &\le\frac{q}{q-\alpha}b(s,t)h^{q-\alpha},
 \label{tenth:nt:small-actual-jumps}\\
 \mathbb E\sum_{s<u\le t}|\Delta D_u|^p
      \mathbf1_{\{|\Delta D_u|>h\}}
 &\le\frac{\alpha}{\alpha-p}b(s,t)h^{p-\alpha}.
 \label{tenth:nt:large-actual-jumps}
\end{align}
In particular,
\begin{equation}\label{tenth:nt:levy-jump-budget}
 \boxed{\quad
 \mathbb E\sum_{s<u\le t}
 \min\{|\Delta D_u|^2,|\Delta D_u|\}
 \le\left(\frac2{2-\alpha}+\frac1{\alpha-1}\right)b(s,t).
 \quad}
\end{equation}
These are bounds on the actual jumps.  They do not assert finite
total path $p$-variation.
\end{corollary}

\begin{proof}
Let $\pi_n$ be deterministic partitions of $[s,t]$ whose mesh tends
to zero, and put
$\delta_i^nD=D_{t_i^n}-D_{t_{i-1}^n}$.
A c\`adl\`ag path has finitely many jumps larger than any fixed
$r>0$ on a compact interval.  For all sufficiently fine partitions,
each such jump is captured by a distinct partition increment
converging to that jump.  Hence
\[
 \#\{s<u\le t:|\Delta D_u|>r\}
 \le\liminf_n\sum_i\mathbf1_{\{|\delta_i^nD|>r\}}.
\]
Fatou, the endpoint consequence of
\eqref{tenth:nt:affine-process-max}, and additivity of $b$ give
\eqref{tenth:nt:actual-jump-count}.

For $\varepsilon>0$, put
$f_\varepsilon(z)=\min\{|z|^2,\varepsilon^2\}$.
Layer cake and the same interval tail give
\begin{equation}\label{tenth:nt:truncated-quadratic-sums}
 \mathbb E\sum_i f_\varepsilon(\delta_i^nD)
 =\sum_i\int_0^\varepsilon
       2r\,\mathbb P(|\delta_i^nD|>r)\,dr
 \le\frac2{2-\alpha}b(s,t)\varepsilon^{2-\alpha}.
\end{equation}
The untruncated quadratic sums of a c\`adl\`ag semimartingale
converge in probability to $[D]_t-[D]_s$.  This quadratic-variation
statement is local and applies without a global second moment;
one may use its localized construction and then let the localizing
times increase.  No expectation of the untruncated sums is required
below.

The continuous function
$h_\varepsilon(z)=(|z|^2-\varepsilon^2)_+$ vanishes on a neighborhood
of zero.  The c\`adl\`ag path property therefore gives
\[
 \sum_i h_\varepsilon(\delta_i^nD)
 \longrightarrow\sum_{s<u\le t}h_\varepsilon(\Delta D_u)
\]
pathwise.  Indeed, approximate the path uniformly by a step function
with error less than $\varepsilon/4$.  Only intervals containing one
of its finitely many step times can contribute; their increments
converge to the corresponding actual jumps.  Subtracting this limit
from the quadratic-variation limit gives
\begin{equation}\label{tenth:nt:truncated-qv-limit}
 \sum_i f_\varepsilon(\delta_i^nD)
 \longrightarrow [D]^c_t-[D]^c_s
   +\sum_{s<u\le t}\min\{|\Delta D_u|^2,\varepsilon^2\}
\end{equation}
in probability.  Choose an almost surely convergent subsequence and
apply Fatou to \eqref{tenth:nt:truncated-quadratic-sums}.  This yields
\[
 \mathbb E([D]^c_t-[D]^c_s)
 \le\frac2{2-\alpha}b(s,t)\varepsilon^{2-\alpha}.
\]
Letting $\varepsilon\downarrow0$ proves $[D]^c=0$, equivalently
vanishing of the continuous local martingale part.

Layer cake in \eqref{tenth:nt:actual-jump-count} gives
\eqref{tenth:nt:small-actual-jumps} and
\eqref{tenth:nt:large-actual-jumps}.  More precisely,
\[
 \mathbb E\sum_{s<u\le t}
 \min\{|\Delta D_u|^q,h^{q-p}|\Delta D_u|^p\}
 \le\left(\frac{q}{q-\alpha}+\frac{p}{\alpha-p}\right)
       b(s,t)h^{q-\alpha}.
\]
The derivative of this function of the jump size is $q r^{q-1}$
below $h$ and $p h^{q-p}r^{p-1}$ above it.  Set $q=2$, $p=1$, $h=1$
to obtain \eqref{tenth:nt:levy-jump-budget}.
\end{proof}

\begin{corollary}[Exact quadratic energy of the actual jumps]
\label{tenth:nt:exact-jump-energy}
For the process in Corollary~\ref{tenth:nt:newtonian-alltime}, every
linear map $B:\mathbb R^d\to\mathcal H$ into a real Hilbert space and
every $0\le s<t$ satisfy
\begin{equation}
 \boxed{\qquad
 \mathbb E\sum_{s<u\le t}\|B\Delta D_u\|^2
 =(t-s)\int_{\mathbb R^d}\|Bg_\mu(x)\|^2\,dx.
 \qquad}
 \label{tenth:nt:exact-jump-energy-equation}
\end{equation}
The equality permits infinite values and requires no source moments.
If $g_\mu\in L^2$, polarization gives
\begin{equation}
 \mathbb E\sum_{s<u\le t}\Delta D_u\Delta D_u^{\mathsf T}
 =(t-s)\int_{\mathbb R^d}g_\mu(x)g_\mu(x)^{\mathsf T}\,dx.
 \label{tenth:nt:exact-matrix-jump-energy}
\end{equation}
\end{corollary}

\begin{proof}
On $[s,t]$ let $M_u=B(D_u-D_s)$, so $M_s=0$.  This is a uniformly
integrable martingale; in fact it is bounded in $L^p$ for some $p>1$.
Its values lie in the finite-dimensional range of $B$.
Corollary~\ref{tenth:nt:purely-discontinuous} identifies its trace
quadratic variation as
\[
 [M]_t-[M]_s=\sum_{s<u\le t}\|B\Delta D_u\|^2.
\]
If $\mathbb E\|M_t\|^2<\infty$, the martingale is closed by its
square-integrable terminal value, and the $L^2$ martingale isometry
identifies this expectation with the expected quadratic variation.
Theorem~\ref{tenth:nt:interval-quadratic} gives the right side of
\eqref{tenth:nt:exact-jump-energy-equation}.

For completeness, finite expected quadratic variation also forces a
finite terminal second moment here.  Stop at
$\tau_n=\inf\{u\in[s,t]:\|M_u\|\ge n\}\wedge t$.
Before this time the norm is bounded by $n$, and
$\|M_{\tau_n}\|\le n+\|\Delta M_{\tau_n}\|$.
The possible jump square is bounded by $[M]_t-[M]_s$.
Thus, if that bracket has finite expectation, $M_{\tau_n}$ is square
integrable.  The stopped martingale is closed by this terminal value,
so its isometry gives
\[
 \mathbb E\|M_{\tau_n}\|^2
 =\mathbb E([M]_{\tau_n}-[M]_s)
 \le\mathbb E([M]_t-[M]_s).
\]
A c\`adl\`ag path is bounded on $[s,t]$, so $\tau_n=t$ eventually
on each path.  Fatou gives $\mathbb E\|M_t\|^2<\infty$.
Consequently, if the terminal second moment supplied by
Theorem~\ref{tenth:nt:interval-quadratic} is infinite, the expected
jump-square sum is infinite as well.  This proves the extended
identity.  Under finite full field energy, the coordinate jump-square
sums are integrable; polarization then proves
\eqref{tenth:nt:exact-matrix-jump-energy}.
\end{proof}

\subsection{The raw jump flux and a strong Markov trace}

The affine family has an explicit backward-jump evolution.  If
$T_t(x)=x+tV(x)$ and $(T_t)_\#dx=dx+t\nu_t$, differentiation against
a compactly supported smooth test gives
\begin{equation}\label{tenth:nt:raw-flux-evolution}
 \frac d{dt}\nu_t(\phi)
 =\frac1{t^2}\int\left[
 \phi(x)-\phi(T_tx)-\nabla\phi(T_tx)\cdot(x-T_tx)\right]dx.
\end{equation}
For bounded $V$, differentiation is locally justified by compact
input support.  Under a weak-$L^\alpha$ bound, $1<\alpha<2$, the
compensated expression is also globally integrable.  Define its
off-diagonal jump measure by
\begin{equation}\label{tenth:nt:raw-backward-flux}
 \mathcal J_t(dy,dz)
 =\frac1{t^2}\int_{\{V\ne0\}}
       \delta_{(T_tx,-tV(x))}(dy,dz)\,dx.
\end{equation}
The condition for this particular flux to have a disintegration
$\mathcal J_t(dy,dz)=\nu_t(dy)\mathsf Q_t(y,dz)$ is exactly
\[
 (T_t)_\#(\mathbf1_{\{V\ne0\}}dx)\ll\nu_t.
\]
One may equivalently use the finite weighted measure
$\min(|z|^2,|z|)\mathcal J_t$, whose weight is positive at every
nonzero jump.  Positive excess does not imply this domination.

\begin{proposition}[Failure of raw-flux domination for smooth sources]
\label{tenth:nt:raw-flux-obstruction}
For every $d\ge3$ there is a smooth compactly supported probability
density $\rho$ and a positive time interval on which $T_t^\rho$ is a
global diffeomorphism, $\nu_t[\rho]$ vanishes on a fixed open ball,
and the first marginal of its nonzero raw jump flux is positive on
that ball.
\end{proposition}
\begin{proof}
Choose nonnegative nonzero $\eta\in C_c^\infty((1,2))$ with
$s_d\int_1^2\eta(r)r^{d-1}dr=1$, and fix $0<\varepsilon<1$.  Set
\[
 \rho(x)=\eta(|x|)\left(1+\varepsilon\frac{x_1}{|x|}\right),
 \qquad
 c=\frac{\varepsilon}{d}\int_1^2\eta(r)\,dr>0.
\]
Then $g_\rho=-ce_1$ on $B_1$.  Indeed, the constant spherical mode
has constant potential inside each shell.  The degree-one mode has
an interior harmonic potential linear in $x$: rotational covariance
makes its vector of potential components $a(|x|)x$, and regularity
at zero in the harmonic equation forces $a$ to be constant.
For a shell of radius $r$, its field at zero is
\[
 \int K_d(-r\theta)\varepsilon\theta_1\,d\bar\sigma(\theta)
 =-\frac{\varepsilon}{d s_d r^{d-1}}e_1.
\]
Integrating the shell mass $s_d\eta(r)r^{d-1}dr$ gives the stated
constant field.

All derivatives of $g_\rho$ are bounded.  For
\[
 0<t<\min\{(2\|Dg_\rho\|_\infty)^{-1},(4c)^{-1}\},
\]
the contraction argument makes $T_t^\rho$ a global diffeomorphism.
On $B_1$ it is translation by $tc e_1$.  Each $y\in B_{1/2}$ has
the unique preimage $y-tce_1\in B_{3/4}$, with Jacobian one.  Hence
\[
 \left.\nu_t[\rho]\right|_{B_{1/2}}=0,
 \qquad
 \left.\mathcal J_t(dy,dz)\right|_{y\in B_{1/2}}
 =t^{-2}\mathbf1_{B_{1/2}}(y)\,dy\,\delta_{-tce_1}(dz).
\]
This proves the proposition, including failure of domination for
the off-diagonal flux.
\end{proof}

A trace construction accounts for the background visited inside such
a ball.  It has an explicit strong Markov formulation whenever the
inverse maps are smooth with uniformly bounded derivatives.

\begin{theorem}[Strong Markov trace on a smooth injective time interval]
\label{tenth:nt:smooth-markov-trace}
Fix $0<s<T$.  Suppose $V\in C_b^2(\mathbb R^d;\mathbb R^d)\cap L^2(dx)$,
$T\|DV\|_\infty<1$, and
\[
 (\operatorname{Id}+tV)_\#dx=dx+t\nu_t
 \quad(s\le t\le T),\qquad
 \nu_t\text{ is a probability}.
\]
The family $(\nu_t)_{s\le t\le T}$ has a c\`adl\`ag
time-inhomogeneous strong Markov realization $(X_t)$ whose displacement
from $X_s$ is an $L^2$ martingale.  If, additionally,
$|\{|V|>h\}|\le Ah^{-\alpha}$ for some $1<\alpha<2$, then for every
$s\le r<v\le T$,
\begin{equation}\label{tenth:nt:trace-maximal}
 \mathbb P\!\left(\sup_{r\le t\le v}|X_t-X_r|>h\right)
 \le\min\{1,A C_\alpha H_\alpha(r,v)h^{-\alpha}\}.
\end{equation}
No first moment of $\nu_s$ is needed.  Under that additional tail
assumption, the same process has all corresponding maximal moments
of order $p<\alpha$.  Under the base hypotheses it has finite total
variation on every compact physical subinterval strictly below $T$
and is purely discontinuous.  For every linear map $B$ into a real Hilbert space,
\begin{equation}\label{tenth:nt:trace-quadratic}
 \mathbb E\|B(X_v-X_r)\|^2
 =(v-r)\int\|BV(x)\|^2\,dx.
\end{equation}

For a smooth compactly supported Newtonian probability density, the
theorem applies with $V=-g_\mu$ on every slab
$0<s<T<\|Dg_\mu\|_\infty^{-1}$.
\end{theorem}

\begin{proof}
Write $\psi_t=T_t^{-1}$ and define
\[
 J_t(y)=\det(I+tDV(\psi_t(y))),\qquad q_t(y)=J_t(y)^{-1},
 \qquad n_t(y)=\frac{q_t(y)-1}{t}.
\]
Then $(T_t)_\#dx=q_tdy$ and $\nu_t=n_tdy$.  Positive excess gives
$q_t\ge1$, or $0<J_t\le1$.  Put
\begin{equation}\label{tenth:nt:trace-coefficients}
 a(t,y)=1-J_t(y)=\frac{tn_t(y)}{q_t(y)},\qquad
 b(t,y)=V(\psi_t(y))=\frac{y-\psi_t(y)}t.
\end{equation}
These coefficients are bounded and globally Lipschitz on the slab.
The inverse jump maps are globally Lipschitz and have displacement
bounded by $T\|V\|_\infty$.

Use internal time $u$ to construct a process $(\Theta_u,Y_u)$.
Between jumps solve
\[
 \dot\Theta_u=a(\Theta_u,Y_u),\qquad
 \dot Y_u=b(\Theta_u,Y_u).
\]
At rate $1/\Theta_u$, jump $Y_u$ from $y$ to
$\psi_{\Theta_u}(y)$ and leave $\Theta_u$ unchanged.  Start at
$\Theta_0=s$, $Y_0\sim\nu_s$, and kill when the continuous clock
reaches $T$.  Bounded drift, bounded jump size and rate at most $1/s$
give nonexplosion on every finite internal horizon.  A rate-$1/s$
Poisson process with thinning and the Lipschitz flow constructs a
strong Markov process before any occupation or moment argument.

Its generator is
\begin{equation}\label{tenth:nt:trace-generator}
 \mathcal Gf(t,y)=a(t,y)\partial_tf(t,y)+G_t[f(t,\cdot)](y),
 \qquad
 G_t\phi(y)=\frac1t\bigl[
 \phi(\psi_t(y))-\phi(y)
 -\nabla\phi(y)\cdot(\psi_t(y)-y)\bigr].
\end{equation}
The spatial drift plus the mean jump is zero.  Thus the stopped
spatial displacement is an integrable martingale at each finite
internal time, regardless of the moment of $Y_0$.

Let $P_u$ be the killed semigroup, let
$\zeta_s=\delta_s\otimes\nu_s$, and set
\begin{equation}\label{tenth:nt:trace-reference-occupation}
 \varrho(dt,dy)=\frac{q_t(y)}t\,dt\,dy
 \quad\text{on }[s,T)\times\mathbb R^d.
\end{equation}
Its density is bounded.  Equation~\eqref{tenth:nt:raw-flux-evolution}
and $a\varrho=dt\,\nu_t(dy)$ give
\[
 \int\mathcal Gf\,d\varrho=-\zeta_s(f)
\]
for smooth spatially compact tests which vanish at $t=T$.
Consequently
\begin{equation}\label{tenth:nt:trace-semigroup-balance}
 \varrho=P_u^*\varrho+\int_0^uP_v^*\zeta_s\,dv.
\end{equation}
Here is a justification for the infinite reference measure.
The coefficients and jump maps have bounded first derivatives, so
the bounded-rate Poisson expansion and the Lipschitz flow give a
$C^1$ backward semigroup.  This is sufficient for the first-order
generator with bounded-rate jumps.  Extend the displayed occupation
balance to $C^1$ compact tests by uniform $C^1$ approximation before
applying it to $P_uf$.  A distant starting point can contribute only
after a large number of bounded jumps, giving a summable Poisson
tail; the same estimates, with at most exponential factors in the
jump count, hold for the first derivatives.  These tails remain
integrable after polynomial spatial volume factors and hence
against the bounded-density measure $\varrho$.  The clock cannot
decrease, so $P_uf$ still vanishes near $T$.  Applying the balance
to $P_uf$, removing spatial cutoffs with these bounds, and integrating
\[
 \frac d{du}\int P_uf\,d\varrho=-\zeta_s(P_uf)
\]
proves \eqref{tenth:nt:trace-semigroup-balance}.  This argument uses
the already constructed nonexplosive process and no terminal-law or
uniform-integrability assumption.

It follows that its full internal occupation measure satisfies
\[
 U=\int_0^\infty P_u^*\zeta_s\,du\le\varrho,
 \qquad R:=\varrho-U\ge0,
 \qquad P_u^*R=R.
\]
Test this residual invariance with
$F_L(t,y)=(T-t)\chi_L(y)$, where $\chi_L\to1$ is a smooth spatial
cutoff with gradient $O(L^{-1})$ and Hessian $O(L^{-2})$.  Dynkin's
formula gives
\begin{equation}\label{tenth:nt:trace-residual-clock}
 0=-\int a\chi_L\,dR+\int(T-t)G_t\chi_L\,dR.
\end{equation}
All terms are integrable: $\int a\,dR\le T-s$, and
\[
 \int|G_t\chi_L(y)|\frac{q_t(y)}t\,dy
 \le\frac C{t^2}\int
       \min\{t^2|V(x)|^2/L^2,t|V(x)|/L\}\,dx
 \le C L^{-2}\int|V|^2\,dx.
\]
The last constant depends only on the cutoff.
Residual semigroup invariance makes Dynkin's formula integrable also
in internal time, so \eqref{tenth:nt:trace-residual-clock} applies
to these boundary-vanishing tests directly.  Letting $L\to\infty$
yields
\begin{equation}\label{tenth:nt:trace-clock-occupation}
 aR=0,
 \qquad aU=a\varrho=dt\,\nu_t(dy).
\end{equation}
Hence $\mathbb E\int_0^\tau a(\Theta_u,Y_u)du=T-s$.
Pathwise this integral is the limiting clock value minus $s$, at
most $T-s$.  Therefore the clock tends to $T$ almost surely, even
when the internal killing time $\tau$ is infinite.

The expected internal jump measure is bounded by
\[
 \frac{q_t(y)}{t^2}dt\,dy\,\delta_{\psi_t(y)-y}(dz)
 =dt\,\mathcal J_t(dy,dz).
\]
Its expected total squared jump size is at most
$(T-s)\int|V|^2dx$.  Thus the stopped internal displacement is
$L^2$-bounded and uniformly integrable.  This moment argument follows
occupation domination and clock completion.  If the additional
weak power-tail hypothesis holds, its jump-size tail on a physical
slab $[r,v]$ is at most
\[
 \int_r^v t^{-2}|\{x:t|V(x)|>h\}|dt
 \le A H_\alpha(r,v)h^{-\alpha}.
\]
The compensated small/large-jump argument underlying
\eqref{tenth:nt:general-maximal-budget} then gives the sharper
power-tail maximal bound.

In fact the nonzero internal jump occupation is exact.  After
$aR=0$, test residual invariance with
$(T-t)\sqrt{1+|y|^2}\chi_L(y)$.  Its compensated spatial remainders
are uniformly bounded by $C|z|^2$, which is integrable against
$dt\,\mathcal J_t$ by $V\in L^2$.  Passing to the limit gives zero integral
of $(T-t)G_t\sqrt{1+|y|^2}$ against $R$.  Strict convexity makes this
positive wherever $\psi_t(y)\ne y$.  Thus the residual is supported
on zero spatial jumps.

For $s\le t<T$, let
\[
 C_t=\inf\{u:\Theta_u>t\},\qquad X_t=Y_{C_t}.
\]
These are finite stopping times because the clock tends to $T$.
Also $C_s=0$ almost surely: $a(s,y)>0$ for $\nu_s$-almost every $y$.
Define $X_T$ by the uniformly integrable internal terminal limit.
The right inverse of a continuous increasing clock produces a
c\`adl\`ag trace.  If the clock hits $T$ in finite internal time,
that hit is predictable and has no simultaneous bounded-rate Poisson
jump; if it approaches $T$ only at infinity, the martingale terminal
limit supplies the endpoint.

The clock increment is the continuous additive functional
$\int a(\Theta_u,Y_u)du$ of the space-time strong Markov process.
At each inverse-clock stopping time, its future depends only on
$(\Theta_{C_t},Y_{C_t})=(t,X_t)$, and the future inverse clock uses
only that future path.  The same argument at stopping times of the
time-changed filtration proves that $(t,X_t)$ is strong Markov,
equivalently that $X$ is time-inhomogeneous strong Markov.
States where the inverse clock is infinite may be assigned
a cemetery value in the general time change; clock completion
excludes that event here before $T$.  Optional sampling gives the
conditionally centred integrable increments.

For nonnegative Borel $F$, change of variable in the continuous clock
and \eqref{tenth:nt:trace-clock-occupation} give
\[
 \mathbb E\int_s^T F(t,X_t)dt
 =\mathbb E\int_0^\tau F(\Theta_u,Y_u)a(\Theta_u,Y_u)du
 =\int_s^T\int F(t,y)\nu_t(dy)dt.
\]
Thus the marginals are correct almost everywhere in time.
C\`adl\`ag right continuity, weak continuity of the affine family,
and the terminal limit give every time in $[s,T]$.
Under the additional power-tail assumption, the physical maximum on
$[r,v]$ is bounded by the internal
maximum between $C_r$ and $C_v$.  Its expected internal jump measure
is bounded by the reference measure on that physical slab;
deterministic endpoint slices have zero occupation.  A single use
of \eqref{tenth:nt:general-maximal-budget} gives
\eqref{tenth:nt:trace-maximal}.  The moment conclusions follow by
integration.  Pure discontinuity also follows under the base
hypotheses alone: for $v<T$, the internal time $C_v$ is finite almost
surely, so the bounded drift and finitely many bounded-rate Poisson
jumps have finite total variation up to $C_v$.  A monotone time
change cannot increase total variation.  This proves the stated
variation claim, without making such an assertion at $T$ when
$\tau=\infty$.

Finally, the jump occupation estimate makes the internal displacement
martingale $L^2$-bounded.  Its stopped
isometry and the exact off-diagonal occupation proved above yield
\[
 \mathbb E\|B(X_v-X_r)\|^2
 =\int_r^v\int\|Bz\|^2\mathcal J_t(dy,dz)dt
 =(v-r)\int\|BV(x)\|^2dx,
\]
since deterministic physical endpoint slices have zero occupation.
This proves \eqref{tenth:nt:trace-quadratic} for the entire affine
class, without an assumption on either marginal second moment.
\end{proof}

\begin{remark}
In a zero-excess region the physical clock pauses while the internal
martingale makes a background excursion.  Its trace can combine that
excursion into one physical jump.  Thus exact occupation of the raw
internal jumps does not identify the physical jump measure with
\eqref{tenth:nt:raw-backward-flux}.  Proposition~\ref{tenth:nt:raw-flux-obstruction}
shows why this distinction is necessary even for smooth compact
sources.  Across folds or for arbitrary rough sources, constructing
the internal process and establishing its positive-semigroup balance
require a further argument. For general sources the construction
gives a martingale without proving the Markov property.
\end{remark}

\begin{remark}
For the Newtonian process,
$b(s,t)=A_d C_\beta H_\beta(s,t)$.
For each fixed jump threshold, its expected jump-count measure is
therefore absolutely continuous in time with density bounded by a
constant times $u^{\beta-2}$.  This describes the expected jump
measure and does not identify a pathwise intensity or a Markov
generator.  A purely discontinuous martingale can have a continuous
finite-variation compensation term; its paths need not be piecewise
constant.
\end{remark}

\section{Sharp radial couplings and convex displacement costs}\label{fifth:radial}

For a radial source the excess law admits an explicit coupling whose increment has conditional mean zero and is dominated in convex order by the point-source law. One coupling therefore gives the exact constants for every finite power cost and every convex displacement cost simultaneously. No source moment is needed.

\begin{theorem}[Sharp coupling for radial sources]\label{fifth:radial-theorem}
Let \(\mu\) be rotation-invariant about \(a\in\mathbb R^d\), and let \(r(m)\), \(0<m<1\), be the quantile function of its distance from \(a\). Put \(\alpha=t/s_d\) and
\[
h_b(v)=v-bv^{1-d}\qquad(b,v>0).
\]
Take independent \(U,U'\), uniform on \((0,1)\), and \(\Theta\), uniform on \(S^{d-1}\). Define
\begin{equation}\label{fifth:radial-sampler}
\boxed{\quad
\begin{aligned}
V&=\left(\frac{(d-1)\alpha U U'}{1-U'}\right)^{1/d},\\
X&=a+r(U)\Theta,\\
Y&=a+h_{\alpha U}\bigl(\max\{r(U),V\}\bigr)\Theta.
\end{aligned}\quad}
\end{equation}
Then \(X\sim\mu\), \(Y\sim\nu_t[\mu]\), and
\begin{equation}\label{fifth:radial-main}
\boxed{\qquad
Y-X\in L^1,\qquad
\mathbb E[Y-X\mid X]=0,\qquad
\mathcal L(Y-X)\le_{\rm cx}\kappa_t.
\qquad}
\end{equation}
When \(\mu\in\mathcal P_1\), this is an ordinary martingale coupling. For an arbitrary radial probability, the conditional expectation is applied to the integrable increment.

In particular, the same coupling satisfies
\begin{equation}\label{fifth:radial-convex-cost}
\mathbb E\Phi(Y-X)\le\int\Phi(z)\,\kappa_t(dz)
\end{equation}
for every nonnegative lower semicontinuous convex function \(\Phi\), with extended integrals. For \(1\le p<\beta\),
\begin{equation}\label{fifth:radial-wp}
\boxed{\quad
W_p(\mu,\nu_t[\mu])^p
\le\mathbb E|Y-X|^p
\le C_{d,p}\left(\frac t{s_d}\right)^{p/d},\quad}
\end{equation}
where \(C_{d,p}\) is the exact constant in \eqref{eq:m:2.2}. The transport cost is extended: either marginal may have an infinite \(p\)-moment. All these bounds are sharp, with equality for \(\mu=\delta_a\). In particular,
\[
W_1(\mu,\nu_t[\mu])
\le\frac{2d}{d+1}\left(\frac t{s_d}\right)^{1/d}.
\]
The same upper bounds hold when the transport infimum is restricted to couplings with an integrable increment of conditional mean zero.
\end{theorem}

For every linear map \(B:\mathbb R^d\to\mathcal H\) into a Hilbert space, \eqref{fifth:radial-convex-cost} also gives the sharp bound
\begin{equation}\label{fifth:radial-linear}
\mathbb E\|B(Y-X)\|^p
\le C_{d,p}\left(\frac t{s_d}\right)^{p/d}
\int_{S^{d-1}}\|B\theta\|^p\,d\bar\sigma(\theta).
\end{equation}
Every norm and every increasing convex function of that norm can be used in \eqref{fifth:radial-convex-cost}.

\subsection{Centred lower truncation and convex order}

The scalar step is the classical stop-loss mechanism for convex order. We include its proof.

\begin{lemma}\label{fifth:radial-truncation}
Let \(Z\) be an integrable real random variable, and set
\[
Z_u=\max\{Z,u\}-\mathbb E\max\{Z,u\}.
\]
If \(v\ge u\), then
\[
Z_v\le_{\rm cx}Z_u\le_{\rm cx}Z-\mathbb EZ.
\]
\end{lemma}
\begin{proof}
Put \(b(u)=\mathbb E\max\{Z,u\}\). For a smooth convex \(c\) with bounded derivative, differentiation at almost every \(u\) gives
\[
\frac d{du}\mathbb E c(Z_u)
=\mathbb P(Z\le u)
\left[c'(u-b(u))-\mathbb E c'(Z_u)\right]\le0.
\]
The inequality follows from \(Z_u\ge u-b(u)\) and monotonicity of \(c'\). Approximation proves the assertion for convex Lipschitz tests, which determine convex order. Finally, \(Z_u\to Z-\mathbb EZ\) in \(L^1\) as \(u\to-\infty\). The almost-everywhere differentiation remains valid when \(Z\) has atoms.
\end{proof}

\subsection{The conditional signed kernel}

We prove Theorem~\ref{fifth:radial-theorem} after translating \(a\) to zero and scaling space by \((t/s_d)^{1/d}\). Thus \(t=s_d\). Write
\[
M(r)=\mu\{|x|\le r\},\qquad
r(m)=\inf\{r\ge0:M(r)\ge m\}.
\]
Newton's shell theorem gives, for Lebesgue-almost every \(r\theta\),
\begin{equation}\label{fifth:radial-shell}
T_{s_d}^\mu(r\theta)=h_{M(r)}(r)\theta,
\qquad h_m(r)=r-mr^{1-d}.
\end{equation}
For \(m>0\), let \(V_m\) have distribution function
\begin{equation}\label{fifth:radial-v}
w_m(v)=\mathbb P(V_m\le v)=\frac{v^d}{v^d+(d-1)m},\qquad v\ge0.
\end{equation}
Put
\begin{equation}\label{fifth:radial-signed}
Z_m=h_m(V_m),\qquad
S_{r,m}=h_m(\max\{r,V_m\})
=\max\{h_m(r),Z_m\},
\end{equation}
with \(S_{0,m}=Z_m\). The identity
\begin{equation}\label{fifth:radial-derivative}
w_m(r)h_m'(r)=1
\end{equation}
will determine both the conditional mean and the convex comparison.

For \(R\ge0\), define \(r_+(R,m)\ge m^{1/d}\) and \(r_-(R,m)\le m^{1/d}\) by
\[
h_m(r_+)=R,\qquad h_m(r_-)=-R,
\]
and set \(w_\pm(R,m)=w_m(r_\pm(R,m))\). Changes of variable on the two branches give
\begin{equation}\label{fifth:radial-first-moments}
\begin{aligned}
\mathbb E(Z_m)_+
&=\int_0^\infty(1-w_+(R,m))\,dR
=\int_{m^{1/d}}^\infty(d-1)m v^{-d}\,dv=m^{1/d},\\
\mathbb E(-Z_m)_+
&=\int_0^\infty w_-(R,m)\,dR
=\int_0^{m^{1/d}}dv=m^{1/d}.
\end{aligned}
\end{equation}
Hence \(Z_m\in L^1\), \(\mathbb EZ_m=0\), and
\begin{equation}\label{fifth:radial-mean}
\mathbb E S_{r,m}
=\mathbb E Z_m+\mathbb E(h_m(r)-Z_m)_+
=\int_0^r w_m(v)h_m'(v)\,dv=r.
\end{equation}
The integration-by-parts boundary at zero vanishes because \(w_m(v)|h_m(v)|=O(v)\).

Lemma~\ref{fifth:radial-truncation} now gives the stronger conditional comparison
\begin{equation}\label{fifth:radial-conditional}
\boxed{\qquad
0\le r\le r'\quad\Longrightarrow\quad
S_{r',m}-r'\le_{\rm cx}S_{r,m}-r\le_{\rm cx}Z_m.
\qquad}
\end{equation}
Equivalently, for smooth convex \(c\),
\[
\frac d{dr}\mathbb E c(S_{r,m}-r)
=c'(h_m(r)-r)-\mathbb E c'(S_{r,m}-r)\le0,
\]
since \(S_{r,m}\ge h_m(r)\). No evenness assumption on \(c\) is used.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\textwidth]{radial_martingale_coupling.pdf}
\caption{The conditional convex-order comparison in dimension three at enclosed mass \(m=1\). Put \(h(v)=v-v^{-2}\), let \(\mathbb P(V\le v)=v^3/(v^3+2)\), and write \(Z=h(V)\), \(D_r=\max\{h(r),Z\}-r\). The left panel shows their quantiles: clipping creates an atom at \(-r^{-2}\) of mass \(u_0=r^3/(r^3+2)\), and subtracting \(r\) restores mean zero. The right panel plots the exact integrated quantiles. With \(v=(2u/(1-u))^{1/3}\), they are \(J_Z(u)=-3v/(v^3+2)\) and \(J_{D_r}(u)=-u/r^2\) for \(u\le u_0\), while \(J_{D_r}(u)=J_Z(u)+r(1-u)\) for \(u\ge u_0\). They all end at zero, and their order certifies \(D_{1.35}\le_{\rm cx}D_{0.65}\le_{\rm cx}Z\). These are evaluations of the displayed formulas. The same comparison holds at every mass and every pair of ordered radii by \eqref{fifth:radial-conditional}.}
\label{fifth:radial-figure}
\end{figure}

\subsection{The radial disintegration and shell atoms}

Let \(Q_{r,m}\) denote the law of \(|S_{r,m}|\). Its right-continuous distribution function is
\begin{equation}\label{fifth:radial-cdf}
F_{r,m}(R)=w_+(R,m)\mathbf1_{\{r\le r_+(R,m)\}}
-w_-(R,m)\mathbf1_{\{r<r_-(R,m)\}},\qquad R\ge0.
\end{equation}
The differing strictness of the indicators retains the atom \(1/d\) at zero when \(r=m^{1/d}\). The sampler \eqref{fifth:radial-signed} makes this a measurable probability kernel, weakly continuous in \(r\).

We claim that the radius of \(\nu_{s_d}[\mu]\) has law
\begin{equation}\label{fifth:radial-disintegration}
\boxed{\qquad \int_0^1 Q_{r(m),m}\,dm.\qquad}
\end{equation}
For smooth compactly supported \(\phi:[0,\infty)\to\mathbb R\), set
\[
A_\phi(r,m)=\int_r^\infty
[\phi(|h_m(v)|)-\phi(v)]v^{d-1}\,dv.
\]
Differentiating in \(m\) and then using \(R=\pm h_m(v)\) gives
\begin{equation}\label{fifth:radial-A}
\begin{aligned}
\partial_m A_\phi(r,m)
&=-\int_r^\infty\operatorname{sgn}(h_m(v))\phi'(|h_m(v)|)\,dv\\
&=-\int_0^\infty\phi'(R)F_{r,m}(R)\,dR
=\int\phi\,dQ_{r,m}.
\end{aligned}
\end{equation}
The final integral includes any atom at zero.

If \(\mu\) is supported on finitely many concentric shells, \(M\) is piecewise constant. Apply the defining integral for \(A_\phi\) on each interval and telescope. A mass jump from \(m_-\) to \(m_+\) at radius \(r\) contributes
\[
A_\phi(r,m_+)-A_\phi(r,m_-)
=\int_{m_-}^{m_+}\int\phi\,dQ_{r,m}\,dm.
\]
An origin atom contributes \(A_\phi(0,m)-A_\phi(0,0)\), where \(A_\phi(0,0)=0\). The telescoping left side equals
\[
\int_0^\infty[\phi(|h_{M(r)}(r)|)-\phi(r)]r^{d-1}\,dr
=\int\phi(|y|)\,\nu_{s_d}[\mu](dy)
\]
by the excess identity. This proves \eqref{fifth:radial-disintegration} for finite shell sources.

For an arbitrary radial source, approximate \(r(m)\) almost everywhere by bounded finite-step monotone quantiles. The corresponding sources converge weakly, and so do their excess laws by Section~\ref{sec:continuity}. For each fixed \(m>0\), the sampler \eqref{fifth:radial-signed} gives weak continuity of \(Q_{r,m}\) in \(r\). Bounded convergence against compactly supported continuous tests proves \eqref{fifth:radial-disintegration}. This passage retains arbitrary spherical atoms and uses no source moment.

\subsection{Completion of the coupling proof}

At normalized time, use independent \(U,U',\Theta\) to sample
\[
X=r(U)\Theta,\qquad Y=S_{r(U),U}\Theta.
\]
The first marginal is \(\mu\). The second has radius \eqref{fifth:radial-disintegration} and uniform direction, even where the scalar \(S_{r(U),U}\) is negative. Thus \(Y\sim\nu_{s_d}[\mu]\).

By \eqref{fifth:radial-mean}, the increment has conditional mean zero given \((U,\Theta)\). Equations \eqref{fifth:radial-conditional} and \eqref{fifth:radial-first-moments} give
\[
\mathbb E|Y-X|\le\int_0^1\mathbb E|Z_m|\,dm
=\int_0^1 2m^{1/d}\,dm=\frac{2d}{d+1}.
\]
Therefore the increment is globally integrable, and the tower property gives \(\mathbb E[Y-X\mid X]=0\).

For a point source, \eqref{fifth:radial-disintegration} says that \(Z_U\Theta\) has law \(\kappa_{s_d}\). Given a convex Lipschitz \(\Phi\) on \(\mathbb R^d\), apply \eqref{fifth:radial-conditional} to \(c(z)=\Phi(z\theta)\), conditionally on \((U,\Theta)=(m,\theta)\), and integrate. This gives
\[
\mathbb E\Phi(Y-X)\le\mathbb E\Phi(Z_U\Theta)
=\int\Phi\,d\kappa_{s_d}.
\]
Convex approximation gives every nonnegative lower semicontinuous convex cost. Translation and scaling prove Theorem~\ref{fifth:radial-theorem} at arbitrary \(a,t\). If \(\mu=\delta_a\), every coupling has \(X=a\), so the displacement law is exactly \(\kappa_t\), proving sharpness of the full convex comparison and every displayed constant.

The uniform unit ball provides a collapse check: at normalized time its quantile is \(r(m)=m^{1/d}\). The event \(V_m\le r(m)\) has probability \(1/d\) and gives zero. Hence the coupling retains exactly the output atom of mass \(1/d\) at the centre.

\subsection{Source-radius order and transport asymptotics}

Let \(D_{\mu,t}=Y-X\) denote the increment of the explicit coupling \eqref{fifth:radial-sampler}.

\begin{corollary}\label{fifth:radial-source-order}
Let \(\mu,\eta\) be radial probabilities about a common centre. If their radius quantiles satisfy \(r_\mu(m)\ge r_\eta(m)\) for almost every \(m\), then
\[
\mathcal L(D_{\mu,t})\le_{\rm cx}\mathcal L(D_{\eta,t})\le_{\rm cx}\kappa_t.
\]
Thus outward stochastic order of the source radii decreases every convex cost of these constructed increments simultaneously.
\end{corollary}
\begin{proof}
Condition on \((U,\Theta)=(m,\theta)\) and apply \eqref{fifth:radial-conditional} to \(c(z)=\Phi(z\theta)\), after the common time scaling.
\end{proof}

This compares increments, rather than asserting a source-order comparison between the output measures.

\begin{corollary}\label{fifth:radial-asymptotic}
For every radial probability, without a source moment assumption, the normalized increment laws increase in convex order with time:
\begin{equation}\label{fifth:radial-time-order}
0<s\le t\quad\Longrightarrow\quad
\mathcal L(s^{-1/d}D_{\mu,s})
\le_{\rm cx}\mathcal L(t^{-1/d}D_{\mu,t})
\le_{\rm cx}\kappa_1.
\end{equation}
Using the common random variables in \eqref{fifth:radial-sampler}, these normalized increments converge in \(L^p\), for every \(1\le p<\beta\), to a random variable of law \(\kappa_1\). Moreover,
\begin{equation}\label{fifth:radial-asymptotic-cost}
\boxed{\quad
\lim_{t\to\infty}t^{-p/d}W_p(\mu,\nu_t[\mu])^p
=\lim_{t\to\infty}t^{-p/d}\mathbb E|D_{\mu,t}|^p
=C_{d,p}s_d^{-p/d}.
\quad}
\end{equation}
Thus the explicit coupling is asymptotically optimal for every such power cost. The same limit holds for the transport infimum restricted to couplings with integrable conditionally centred increments.
\end{corollary}
\begin{proof}
Put \(b_t=(t/s_d)^{1/d}\). Under the common sampler,
\[
t^{-1/d}D_{\mu,t}
=s_d^{-1/d}\bigl[S_{r(U)/b_t,U}-r(U)/b_t\bigr]\Theta.
\]
For fixed \(m\), the radius \(r(m)/b_t\) decreases to zero as \(t\to\infty\). Equation \eqref{fifth:radial-conditional} proves \eqref{fifth:radial-time-order}, and the sampler converges almost surely to \(s_d^{-1/d}Z_U\Theta\), whose law is \(\kappa_1\).

For a fixed \(m>0\), centred lower truncation gives
\(S_{r,m}-r\to Z_m\) in \(L^p\) as \(r\downarrow0\). Also,
\[
\mathbb E|S_{r,m}-r-Z_m|^p
\le2^{p-1}\left(\mathbb E|S_{r,m}-r|^p+\mathbb E|Z_m|^p\right)
\le2^p\mathbb E|Z_m|^p.
\]
The last bound is integrable in \(m\), since
\(\int_0^1\mathbb E|Z_m|^p\,dm=\int|z|^p\,\kappa_{s_d}(dz)<\infty\).
Dominated convergence therefore proves the stated \(L^p\) convergence without integrating any source moment. It gives the second limit in \eqref{fifth:radial-asymptotic-cost}.

Finally, the scaled source converges weakly to \(\delta_0\), and the scaled output converges weakly to \(\kappa_1\) by \eqref{eq:n:9.6}. Lower semicontinuity of the nonnegative transport cost gives
\[
\liminf_{t\to\infty}t^{-p/d}W_p(\mu,\nu_t[\mu])^p
\ge W_p(\delta_0,\kappa_1)^p=C_{d,p}s_d^{-p/d}.
\]
The sharp upper bound \eqref{fifth:radial-wp} gives the matching limsup. The restricted transport infimum lies between this infimum and the cost of the explicit coupling, so it has the same limit.
\end{proof}

\begin{corollary}[Exact small-time transport constant]\label{fifth:radial-smalltime}
Let \(m_0=\mu(\{a\})\), where \(a\) is the radial centre. For every \(1\le p<\beta\),
\begin{equation}\label{fifth:radial-smalltime-cost}
\boxed{\quad
\lim_{t\downarrow0}t^{-p/d}W_p(\mu,\nu_t[\mu])^p
=\lim_{t\downarrow0}t^{-p/d}\mathbb E|D_{\mu,t}|^p
=C_{d,p}s_d^{-p/d}m_0^{1+p/d}.
\quad}
\end{equation}
The same limit holds for the infimum over couplings with an integrable conditionally centred increment. Under the common sampler, \(t^{-1/d}D_{\mu,t}\) converges in \(L^p\) to a variable with law
\begin{equation}\label{fifth:radial-smalltime-law}
(1-m_0)\delta_0+m_0(x\mapsto m_0^{1/d}x)_\#\kappa_1.
\end{equation}
In particular, if \(\mu(\{a\})=0\), then
\(W_p(\mu,\nu_t[\mu])=o(t^{1/d})\), with no source moment assumption. Arbitrary spherical atoms away from the centre are allowed.
\end{corollary}
\begin{proof}
The quantile is zero for almost every \(m<m_0\) and positive for almost every \(m>m_0\). Hence \(r(m)/(t/s_d)^{1/d}\) remains zero on the first part and tends to infinity on the second. For fixed \(m\), \(S_{r,m}-r\to0\) in \(L^p\) as \(r\to\infty\). Indeed it converges almost surely to zero, and, once \(r\ge m^{1/d}\),
\[
|S_{r,m}-r|\le |Z_m|+mr^{1-d}\le |Z_m|+m^{1/d}.
\]
The conditional moment is also at most \(\mathbb E|Z_m|^p\) by \eqref{fifth:radial-conditional}. Dominated convergence in \(m\) gives the common-sampler \(L^p\) limit
\(\mathbf1_{\{U\le m_0\}}s_d^{-1/d}Z_U\Theta\).
Since \(Z_m\) scales as \(m^{1/d}\), its law is \eqref{fifth:radial-smalltime-law}, and its \(p\)-moment is the right side of \eqref{fifth:radial-smalltime-cost}. This proves the canonical-cost limit and the transport upper bound. When \(m_0=0\), the matching lower bound is immediate.

Suppose \(m_0>0\), and recenter at \(a\) before scaling by \(t^{-1/d}\). The scaled source and output converge vaguely to
\[
\alpha_0=m_0\delta_0,\qquad
\gamma_0=m_0(x\mapsto m_0^{1/d}x)_\#\kappa_1,
\]
respectively. This follows directly from the sampler: for \(m>m_0\), both scaled source and output radii tend to infinity; for \(m<m_0\), the source remains zero and the signed output is \(s_d^{-1/d}Z_m\Theta\).

Along a sequence \(t_n\downarrow0\) attaining the lower limit of the costs, choose couplings of the scaled marginals whose costs are within \(1/n\) of the corresponding infima. Their costs are bounded by a fixed \(C\), using \eqref{fifth:radial-wp}. A subsequence has a vague joint limit \(\pi\). For \(L>R\),
\[
\pi_n\{|x|\le R,\ |y|>L\}\le\frac{C}{(L-R)^p},\qquad
\pi_n\{|y|\le R,\ |x|>L\}\le\frac{C}{(L-R)^p}.
\]
Testing one marginal against a compactly supported continuous function, cutting off the other at radius \(L\), and then letting \(L\to\infty\) proves that \(\pi\) has exactly marginals \(\alpha_0,\gamma_0\). Thus it has mass \(m_0\) and is the unique coupling with its first marginal at zero. Lower semicontinuity of the nonnegative cost under vague convergence yields
\[
\liminf_n\int|x-y|^p\,d\pi_n
\ge\int|y|^p\,\gamma_0(dy)
=C_{d,p}s_d^{-p/d}m_0^{1+p/d}.
\]
This proves the matching lower bound. The restricted transport infimum is again between the unrestricted infimum and the explicit coupling cost.
\end{proof}

\begin{remark}\label{fifth:radial-stochastic-limit}
The conditional comparison is convex order. Stochastic domination of absolute increments is stronger and fails for this sampler. In dimension two with \(m=r=1\),
\[
\lim_{\varepsilon\downarrow0}\mathbb P(|S_{1,1}-1|>1-\varepsilon)
=1-\frac1{2\sqrt2}
>1-\frac1{\sqrt5}
=\mathbb P(|Z_1|>1).
\]
This places no obstruction on a different global coupling. The general-source extension would require a positive source-to-output disintegration replacing \eqref{fifth:radial-disintegration}; the existing convex-order sandwich alone does not provide it.
\end{remark}

\section{Smooth-test estimates and finite transport}\label{sec:transport}

\subsection{Uniform bounded smooth-test estimates in dimension at least three}\label{sec:n10}

Let \(d\ge3\), let \(f\in C_b^{1,1}(\mathbb R^d)\), and suppose \[
\operatorname{Lip}(f)\le L,
\qquad \operatorname{Lip}(\nabla f)\le H.
\] For \(b,H>0\), put \[
\phi_{b,H}(r)=\int_0^r\min(Hu,b)\,du
=\begin{cases}
Hr^2/2,&r\le b/H,\\
br-b^2/(2H),&r>b/H.
\end{cases}
\] The fundamental theorem of calculus gives \begin{equation}\label{eq:n:10.1}
|f(x-h)-f(x)+\nabla f(x)\cdot h|
\le\phi_{2L,H}(|h|).
\end{equation} The function \(h\mapsto\phi_{2L,H}(|h|)\) is convex. Jensen and Tonelli therefore give \begin{equation}\label{eq:n:10.2}
\int|R_t^\mu[f]|\,dx
\le\int\phi_{2L,H}(t|K_d(x)|)\,dx.
\end{equation} The integral is finite because \(1<\beta<2\). Its exact value follows from \[
|\{x:t|K_d(x)|>u\}|=\frac{s_d}d
\left(\frac t{s_du}\right)^\beta.
\] Layer-cake integration gives \begin{equation}\label{eq:n:10.3}
\frac1t\int\phi_{2L,H}(t|K_d|)\,dx
=\frac{(d-1)^2}{d(d-2)}
\left(\frac t{s_d}\right)^{1/(d-1)}
H^{1/(d-1)}(2L)^{(d-2)/(d-1)}.
\end{equation}

The cutoff product proof in Section~\ref{sec:n5} applies to a bounded Lipschitz function of either sign. The error estimates \eqref{eq:n:5.2}--\eqref{eq:n:5.5} remain valid. Since \eqref{eq:n:10.2} gives absolute integrability of its remainder, dominated convergence now proves the exact identity \begin{equation}\label{eq:n:10.4}
\nu_t[\mu](f)-\mu(f)=\frac1t\int R_t^\mu[f]\,dx.
\end{equation} Hence \begin{equation}\label{eq:n:10.5}
\boxed{\quad
|\nu_t[\mu](f)-\mu(f)|
\le\frac{(d-1)^2}{d(d-2)}
\left(\frac t{s_d}\right)^{1/(d-1)}
H^{1/(d-1)}(2L)^{(d-2)/(d-1)}.
\quad}
\end{equation} Zero values of \(L\) or \(H\) are understood by continuity; a bounded affine function is constant.

The time exponent cannot be improved uniformly even for a fixed smooth bounded test. For a point source, the exact radial formula in Section~\ref{sec:kernel} gives, for fixed \(R>0\), \begin{equation}\label{eq:n:10.6}
\kappa_t\{|x|>R\}\sim
\frac1d\left(\frac t{s_d}\right)^{1/(d-1)}R^{-\beta}
\quad(t\downarrow0).
\end{equation} Choose a nonnegative smooth function which vanishes near zero and is bounded below on a fixed annulus. The probability of a narrower annulus, obtained by subtracting two instances of \eqref{eq:n:10.6}, is a positive constant times \(t^{1/(d-1)}\). This gives the matching lower order. The numerical constant in \eqref{eq:n:10.5} is an explicit bound; sharpness of that constant is not claimed.

If \(g_\mu\in L^2\), \eqref{eq:n:10.4} instead gives the stronger energy estimate \begin{equation}\label{eq:n:10.7}
|\nu_t[\mu](f)-\mu(f)|\le\frac{Ht}{2}\int|g_\mu|^2dx.
\end{equation} For \(f\in C_b^2\) with bounded Hessian, dominated convergence also gives \begin{equation}\label{eq:n:10.8}
\lim_{t\downarrow0}\frac{\nu_t[\mu](f)-\mu(f)}t
=\frac12\int g_\mu(x)^TD^2f(x)g_\mu(x)\,dx.
\end{equation} The energy assumption concerns the field; no source moment is used in these bounded-test statements.

\subsection{A transport estimate from \(L^1\) field stability}\label{sec:n11}

For any probabilities \(\mu,\eta\) with \(g_\mu-g_\eta\in L^1\), \begin{equation}\label{eq:n:11.1}
\boxed{\quad
W_1(\nu_t[\mu],\nu_t[\eta])
\le\|g_\mu-g_\eta\|_{L^1},\qquad t>0.
\quad}
\end{equation} For a compactly supported Lipschitz test, the defining pushforward identities give \begin{equation}\label{eq:n:11.2}
\begin{split}
\left|\int f\,d(\nu_t[\mu]-\nu_t[\eta])\right|
&=\frac1t\left|\int[f(T_t^\mu x)-f(T_t^\eta x)]\,dx\right|\\
&\le\operatorname{Lip}(f)\|g_\mu-g_\eta\|_1.
\end{split}
\end{equation} For a bounded Lipschitz test, apply this to \(\theta_Rf\). Its Lipschitz constant is at most \(\operatorname{Lip}(f)+C\|f\|_\infty/R\), and the measure integrals converge by dominated convergence. Thus \eqref{eq:n:11.2} holds for all bounded Lipschitz tests.

For completeness, the bounded Lipschitz dual gives the extended cost asserted here. Set \(c_N(x,y)=\min(|x-y|,N)\). This is a bounded metric. Its Kantorovich dual consists of functions which are Euclidean 1-Lipschitz and have oscillation at most \(N\), so \eqref{eq:n:11.2} bounds the minimum \(c_N\)-cost uniformly. Take almost optimal couplings as \(N\to\infty\). Couplings of fixed probability marginals form a tight weakly compact family. A weak limit has cost at most the same bound for each fixed \(c_R\), by continuity and boundedness of \(c_R\). Monotone convergence in \(R\) bounds its Euclidean cost. This proves \eqref{eq:n:11.1} without assuming either first moment is finite.

\subsection{Uniform transport in every dimension by smoothing the source}\label{sec:n12}

Let \(\zeta_\rho\) be uniform probability on \(B_\rho\), and set \[
\mu_\rho=\mu*\zeta_\rho,
\qquad k_\rho=K_d*\zeta_\rho,
\qquad g=K_d*\mu_\rho=k_\rho*\mu.
\] Rotational symmetry and the divergence equation give the exact ball field \begin{equation}\label{eq:n:12.1}
k_\rho(x)=
\begin{cases}
x/(s_d\rho^d),&|x|\le\rho,\\
K_d(x),&|x|>\rho.
\end{cases}
\end{equation} In particular, \begin{equation}\label{eq:n:12.2}
\|K_d-k_\rho\|_1=\frac d{d+1}\rho,
\qquad
\|Dk_\rho\|_\infty=\frac{d-1}{s_d\rho^d}.
\end{equation} The derivative norm is the matrix operator norm. The first identity follows by radial integration of \((1-(r/\rho)^d)/(s_dr^{d-1})\) on \(0<r<\rho\).

Young's inequality and \eqref{eq:n:11.1} imply \begin{equation}\label{eq:n:12.3}
W_1(\nu_t[\mu],\nu_t[\mu_\rho])\le\frac d{d+1}\rho.
\end{equation} The independent convolution coupling also gives \begin{equation}\label{eq:n:12.4}
W_1(\mu_\rho,\mu)\le\frac d{d+1}\rho.
\end{equation} Both statements hold for arbitrary sources, including those with infinite first moments.

It remains to compare \(\nu_t[\mu_\rho]\) with \(\mu_\rho\). The following calculation applies to a bounded Lipschitz vector field \(g\) with \[
\operatorname{div}g=\mu_\rho,
\qquad g\in L^p,\quad Dg\in L^q,
\qquad 1/p+1/q=1,
\] provided \begin{equation}\label{eq:n:12.5}
t\|Dg\|_\infty\le\frac1{2d}.
\end{equation} For \(0\le u\le t\), the map \(S_u=\operatorname{Id}-ug\) is a global bi-Lipschitz homeomorphism. The inverse exists by contraction, and the Jacobian \(J_u=\det(I-uDg)\) satisfies, almost everywhere, \begin{equation}\label{eq:n:12.6}
\tfrac12\le J_u\le2,
\qquad |J_u-1|\le2du|Dg|.
\end{equation} For the ball-smoothed field, \(Dg\) is symmetric; its eigenvalues lie in the required interval. The determinant bounds also follow directly from the operator norm bound.

The vector measure \((S_u)_\#(g\,dx)\) has density \(g(S_u^{-1}y)/J_u(S_u^{-1}y)\). Pulling the difference back to \(x\) gives \begin{equation}\label{eq:n:12.7}
\begin{split}
\|g-(S_u)_\#g\|_1
&=\int|J_u(x)g(S_ux)-g(x)|\,dx\\
&\le2\int|g(S_ux)-g(x)|\,dx
+2du\int|g(x)||Dg(x)|\,dx.
\end{split}
\end{equation} Here and below the pushforward of the vector field means the pushforward vector measure, with this density.

Along the segment from \(x\) to \(S_ux\), the fundamental theorem of calculus and Hölder's inequality give \begin{equation}\label{eq:n:12.8}
\begin{split}
\int|g(S_ux)-g(x)|\,dx
&\le u\int_0^1\int|g(x)|\,|Dg(S_{vu}x)|\,dx\,dv\\
&\le u2^{1/q}\|g\|_p\|Dg\|_q.
\end{split}
\end{equation} The last step uses the lower Jacobian bound in \eqref{eq:n:12.6}. These formulas hold for Lipschitz fields. For each fixed segment parameter, the intermediate map is bi-Lipschitz, so it pulls the null set of nondifferentiability back to a null set. Fubini's theorem gives the chain rule for almost every pair consisting of a spatial point and a segment parameter. Absolute continuity along the segments and the bi-Lipschitz change-of-variables formula then give the displayed estimates. They can alternatively be obtained by smooth convolution followed by convergence in the displayed norms.

Combining \eqref{eq:n:12.7}--\eqref{eq:n:12.8}, \begin{equation}\label{eq:n:12.9}
\|g-(S_u)_\#g\|_1
\le(2d+2^{1+1/q})u\|g\|_p\|Dg\|_q.
\end{equation} Differentiating the pushforward against a compact smooth test gives \[
\frac d{du}(S_u)_\#dx
=\operatorname{div}((S_u)_\#g).
\] Integrate from zero to \(t\), use \eqref{eq:n:4.5}, and subtract \(\operatorname{div}g=\mu_\rho\). The resulting signed measure satisfies \begin{equation}\label{eq:n:12.10}
\nu_t[\mu_\rho]-\mu_\rho
=\operatorname{div}F,
\qquad
F=\frac1t\int_0^t[(S_u)_\#g-g]\,du.
\end{equation} The difference in brackets is \(L^1\) by \eqref{eq:n:12.9}, so this Bochner integral is an \(L^1\) field. Testing its divergence against compact Lipschitz functions and then using the bounded-test dual argument in Section~\ref{sec:n11} gives \begin{equation}\label{eq:n:12.11}
W_1(\nu_t[\mu_\rho],\mu_\rho)
\le\|F\|_1
\le(d+2^{1/q})t\|g\|_p\|Dg\|_q.
\end{equation}

Take \(p=3\), \(q=3/2\), which works in every dimension \(d\ge2\). Direct integration of \eqref{eq:n:12.1} gives \begin{equation}\label{eq:n:12.12}
\|k_\rho\|_3^3
=s_d^{-2}\rho^{3-2d}
\left(\frac1{d+3}+\frac1{2d-3}\right),
\end{equation} and \begin{equation}\label{eq:n:12.13}
\|Dk_\rho\|_{3/2}^{3/2}
=s_d^{-1/2}\rho^{-d/2}
\frac{1+2(d-1)^{3/2}}d.
\end{equation} Young's inequality bounds the corresponding norms of \(g=k_\rho*\mu\) by these kernel norms. Define \begin{equation}\label{eq:n:12.14}
\mathfrak b_d=\left(\frac1{d+3}+\frac1{2d-3}\right)^{1/3}
\left(\frac{1+2(d-1)^{3/2}}d\right)^{2/3}.
\end{equation} Then \begin{equation}\label{eq:n:12.15}
\|g\|_3\|Dg\|_{3/2}\le\frac{\mathfrak b_d}{s_d}\rho^{1-d}.
\end{equation} Equations \eqref{eq:n:12.3}, \eqref{eq:n:12.4}, and \eqref{eq:n:12.11} now prove the explicit family of bounds \begin{equation}\label{eq:n:12.16}
\boxed{\quad
W_1(\nu_t[\mu],\mu)
\le\frac{2d}{d+1}\rho
+\frac{(d+2^{2/3})\mathfrak b_d}{s_d}t\rho^{1-d},
\quad
\rho^d\ge\frac{2d(d-1)t}{s_d}.
\quad}
\end{equation} The triangle inequality used here holds for the extended transport cost by the gluing lemma.

For example, put \begin{equation}\label{eq:n:12.17}
R_d=\left(\frac{2d(d-1)}{s_d}\right)^{1/d},
\qquad
C_d^{\mathrm{ball}}=\frac{2d}{d+1}R_d
+\frac{(d+2^{2/3})\mathfrak b_d}{s_d}R_d^{1-d}.
\end{equation} Then \begin{equation}\label{eq:n:12.18}
\boxed{\quad
W_1(\nu_t[\mu],\mu)\le C_d^{\mathrm{ball}}t^{1/d}
\quad\hbox{for every }d\ge2,\ t\ge0,\ \mu\in\mathcal P(\mathbb R^d).
\quad}
\end{equation} One can minimize \eqref{eq:n:12.16} over its admissible radii to improve this explicit constant. In the plane, the displayed choice gives approximately \(2.06\sqrt t\). The exponent \(1/d\) is optimal because \begin{equation}\label{eq:n:12.19}
W_1(\kappa_t,\delta_0)=\int|z|\,\kappa_t(dz)
=\frac{2d}{d+1}\left(\frac t{s_d}\right)^{1/d}.
\end{equation} Sharpness of the all-source numerical constant in \eqref{eq:n:12.18} remains open in this proof.

\subsection{A smaller explicit transport constant in dimension at least three}\label{sec:n13}

For \(d\ge3\), smoothing the test in \eqref{eq:n:10.5} gives another constant. Let \(f\) be bounded and \(L\)-Lipschitz, and convolve it with uniform probability on \(B_\varepsilon\). Write the result as \(f_\varepsilon\). Define \[
m_d=\frac d{d+1},
\qquad
b_d=\frac{d\,\Gamma(d/2)}{\sqrt\pi\,\Gamma((d+1)/2)}.
\] Then \begin{equation}\label{eq:n:13.1}
\|f_\varepsilon-f\|_\infty\le m_dL\varepsilon,
\quad
\operatorname{Lip}(f_\varepsilon)\le L,
\quad
\operatorname{Lip}(\nabla f_\varepsilon)\le b_dL/\varepsilon.
\end{equation} For the last bound, differentiate the ball convolution in the distributional sense. For unit vectors \(v,w\), the second directional derivative is a boundary integral of \(\partial_v f\), weighted by \(w\cdot\theta\). Its absolute value is at most \[
\frac{dL}{\varepsilon}\int_{S^{d-1}}|w\cdot\theta|\,d\bar\sigma(\theta)
=\frac{b_dL}{\varepsilon}.
\] The resulting weak Hessian bound gives a \(C^{1,1}\) representative.

Use \eqref{eq:n:10.5} with \eqref{eq:n:13.1}, add the two uniform approximation errors, and minimize over \(\varepsilon>0\). The result is \begin{equation}\label{eq:n:13.2}
\boxed{\quad
W_1(\nu_t[\mu],\mu)\le C_d^{\mathrm{test}}t^{1/d},
\qquad
(C_d^{\mathrm{test}})^d
=\frac{2^{d-1}d\,m_db_d}{s_d}
\left(\frac{d-1}{d-2}\right)^{d-1}.
\quad}
\end{equation} The bounded Lipschitz dual argument in Section~\ref{sec:n11} again gives this for arbitrary probabilities. Thus the minimum of the constants in \eqref{eq:n:12.18} and \eqref{eq:n:13.2} is available when \(d\ge3\). For \(d=3\), the latter is approximately \(1.626\), while the point-source lower constant is approximately \(0.645\). These constants are explicit estimates, and the lower example establishes the optimal time exponent.

\section{Moment continuity}\label{sec:moment-topology}

\subsection{Every moment order below the point-source threshold}\label{sec:n14}

For \(0<q<1\), use the standard transport cost for the metric \(|x-y|^q\): \[
\mathsf T_q(\alpha,\gamma)
=\inf_{\pi\in\Pi(\alpha,\gamma)}\int|x-y|^q\,\pi(dx,dy).
\] The root \(\mathsf T_q^{1/q}\) is not called a metric here. Jensen's inequality for the concave function \(r^q\) and \eqref{eq:n:12.18} give \begin{equation}\label{eq:n:14.1}
\mathsf T_q(\nu_t[\mu],\mu)
\le(C_dt^{1/d})^q.
\end{equation} Since \(||x|^q-|y|^q|\le|x-y|^q\), this proves that \begin{equation}\label{eq:n:14.2}
\mu\in\mathcal P_q\quad\Longleftrightarrow\quad
\nu_t[\mu]\in\mathcal P_q,
\qquad0<q\le1,
\end{equation} and gives the quantitative moment bound \begin{equation}\label{eq:n:14.3}
\left|\int|x-a|^q\,\nu_t[\mu](dx)-\int|x-a|^q\,\mu(dx)\right|
\le C_d^q t^{q/d}
\end{equation} when either expectation is finite. For \(q=1\), the convex estimate \eqref{eq:n:6.4} gives the sharper one-sided constant.

Joint continuity also extends below order one. Suppose \(\mu_j\to\mu\) weakly with uniformly integrable \(q\)-moments and \(t_j\to t\ge0\). The output laws converge weakly by Section~\ref{sec:n9}. Choose couplings of \(X_j\sim\mu_j\) and \(Y_j\sim\nu_{t_j}[\mu_j]\) with \[
\sup_j\mathbb E|Y_j-X_j|<\infty,
\] using \eqref{eq:n:12.18} and boundedness of the times. With \(D_j=Y_j-X_j\), \begin{equation}\label{eq:n:14.4}
\mathbb E[|D_j|^q\mathbf1_{|D_j|>R}]
\le R^{q-1}\mathbb E|D_j|.
\end{equation} Thus \(|D_j|^q\) is uniformly integrable. Together with the assumed uniform integrability of \(|X_j|^q\), this implies that \(|Y_j|^q\) is uniformly integrable: use \(|Y_j|^q\le|X_j|^q+|D_j|^q\) and uniform integrability of the sum. Weak convergence and this uniform integrability give convergence in \(\mathsf T_q\).

For \(1\le q<\beta\), suppose \(\mu_j\to\mu\) in \(W_q\) and \(t_j\to t\ge0\). Coupling the first factors and using the exact scaling of \(\kappa_t\) shows that \[
\mu_j*\kappa_{t_j}\longrightarrow\mu*\kappa_t
\quad\hbox{in }W_q.
\] The functions \((|x|-R)_+^q\) are convex. Their expectations under the output laws are bounded by the expectations under these convolution laws, which tend to zero uniformly as \(R\to\infty\). The inequality \[
|x|^q\mathbf1_{\{|x|>2R\}}\le2^q(|x|-R)_+^q
\] therefore gives uniform integrability of the output \(q\)-moments. Joint weak continuity from Section~\ref{sec:continuity} upgrades to \(W_q\)-continuity. Combining the two ranges, the transform is jointly continuous in the topology of weak convergence and convergence of the \(q\)-th moment for \textbf{every} \begin{equation}\label{eq:n:14.5}
0<q<\frac d{d-1}.
\end{equation} Scaling then strengthens \eqref{eq:n:9.6} to that moment topology whenever \(\mu\in\mathcal P_q\). The threshold is sharp for a conclusion valid for all such sources, since \(\delta_0\) has every moment while \(\kappa_t\) has finite \(q\)-th moment exactly for \(q<d/(d-1)\).

\section{Quadratic identities and martingale bounds}\label{sec:quadratic}

\subsection{The extended quadratic identity}\label{sec:n15}

For any \(v\in\mathbb R^d\), apply \eqref{eq:n:5.6} to the nonnegative one-dimensional Huber approximants \[
f_R(x)=
\begin{cases}
(v\cdot x)^2,&|v\cdot x|\le R,\\
2R|v\cdot x|-R^2,&|v\cdot x|>R.
\end{cases}
\] These increase to \((v\cdot x)^2\). For \(S>R\), the difference \(f_S-f_R\) is convex, so their remainders also increase. The pointwise limiting remainder is \(t^2(v\cdot g_\mu)^2\). Monotone convergence proves \begin{equation}\label{eq:n:15.1}
\boxed{\quad
\int(v\cdot y)^2\,\nu_t[\mu](dy)
=\int(v\cdot x)^2\,\mu(dx)
+t\int(v\cdot g_\mu(x))^2\,dx.
\quad}
\end{equation} This is an extended equality for every probability source. If the relevant second moments and energy are finite, it gives the covariance increment below.

If \(\mu\in\mathcal P_2\) and \(g_\mu\in L^2\), polarization and preservation of the barycentre yield \begin{equation}\label{eq:n:15.5}
\operatorname{Cov}(\nu_t[\mu])
=\operatorname{Cov}(\mu)+t\int g_\mu(x)g_\mu(x)^T\,dx.
\end{equation} Conversely, a finite second moment of the output forces both the source second moment and the field energy to be finite, by summing the coordinate identities.

For \(\mu\in\mathcal P_1\), convex order and Strassen's theorem \cite{Strassen1965} give a martingale coupling of \(\nu_s[\mu]\) and \(\nu_t[\mu]\) whenever \(s\le t\). Successive pairwise couplings can be glued on every prescribed finite time grid. Under the finite second-moment and finite-energy conditions, every such pair satisfies \begin{equation}\label{eq:n:15.6}
\mathbb E[(X_t-X_s)(X_t-X_s)^T]
=(t-s)\int g_\mu g_\mu^T\,dx.
\end{equation} Indeed, the martingale identity makes both cross moments equal to the second moment at time \(s\). Consequently \begin{equation}\label{eq:n:15.7}
W_2(\nu_s[\mu],\nu_t[\mu])^2
\le(t-s)\int|g_\mu|^2\,dx.
\end{equation} The finite-grid construction uses only the stated first-moment assumption.

For a smooth compact source in dimension at least three, integration by parts also identifies the energy: \[
\int|\nabla u|^2\,dx=-\int u\,d\mu,
\qquad u=\Gamma_d*\mu.
\] The boundary term vanishes because \(u=O(|x|^{2-d})\) and \(\nabla u=O(|x|^{1-d})\). The covariance formula itself applies to all sources satisfying its stated moment and energy conditions.

\section{Moment criteria and divergence in every direction}\label{sec:high-moments}

\subsection{All powers above one and the two moment thresholds}\label{sec:n18}

\subsubsection{The remainder for every convex power}\label{the-remainder-for-every-convex-power}

Let \(B:\mathbb R^d\to\mathcal H\) be a linear map into a real Hilbert space, let \(a\in\mathbb R^d\), and let \(p\ge1\). For \(r\ge0\), define \[
\psi_R(r)=
\begin{cases}
r^p,&r\le R,\\
pR^{p-1}r-(p-1)R^p,&r>R.
\end{cases}
\] The functions \(f_R(x)=\psi_R(\|B(x-a)\|)\) are nonnegative convex Lipschitz functions and increase to \(f(x)=\|B(x-a)\|^p\). For \(S>R\), the radial derivative of \(\psi_S-\psi_R\) is nonnegative and increasing, so \(f_S-f_R\) is convex. Their remainders consequently increase. At almost every fixed \(x\), the values and gradients agree with those of \(f\) as soon as \(R\) exceeds the finitely many norms appearing there. Thus \eqref{eq:n:5.6} and monotone convergence prove \begin{equation}\label{eq:n:18.1}
\boxed{\quad
\nu_t[\mu](f)=\mu(f)+\frac1t\int
\left[f(x-tg_\mu(x))-f(x)+t\nabla f(x)\cdot g_\mu(x)\right]dx
\quad}
\end{equation} as an extended equality for every probability source and every \(p\ge1\). No upper restriction on the power is needed for the identity.

\subsubsection{Quadratic and higher powers}\label{a-necessary-and-sufficient-condition-above-order-two}

For vectors \(u,h\) in a Hilbert space and \(p\ge2\), put \[
\mathcal R_p(u,h)=\|u-h\|^p-\|u\|^p
+p\|u\|^{p-2}\langle u,h\rangle.
\] There are explicit positive constants depending only on \(p\) such that \begin{equation}\label{eq:n:18.2}
c_p\left(\|u\|^{p-2}\|h\|^2+\|h\|^p\right)
\le\mathcal R_p(u,h)
\le C_p\left(\|u\|^{p-2}\|h\|^2+\|h\|^p\right).
\end{equation} At \(p=2\), the factor \(\|u\|^0\) is one, including at zero. One possible choice is \begin{equation}\label{eq:n:18.3}
c_p=\frac{p}{2(p-1)4^{p-1}},
\qquad C_p=\frac{p(p-1)}2\,2^{\max(p-3,0)}.
\end{equation} To verify the lower bounds, convexity of \(s^{p/2}\) gives the particularly useful estimate \begin{equation}\label{eq:n:18.4}
\mathcal R_p(u,h)\ge\frac p2\|u\|^{p-2}\|h\|^2.
\end{equation} The integral Hessian formula also gives \[
\mathcal R_p(u,h)
\ge p\|h\|^2\int_0^1(1-s)\|u-sh\|^{p-2}ds.
\] For \(h\ne0\), put \(b=\langle u,h\rangle/\|h\|^2\), restrict to \(0<s<1/2\), and use \(\|u-sh\|\ge|b-s|\|h\|\). The minimum of \(\int_0^{1/2}|b-s|^{p-2}ds\) occurs at \(b=1/4\), with value \(2\cdot4^{-(p-1)}/(p-1)\). This proves \[
\mathcal R_p(u,h)\ge
\frac{p}{(p-1)4^{p-1}}\|h\|^p.
\] Combining this with \eqref{eq:n:18.4} gives the lower constant in \eqref{eq:n:18.3}. For the upper bound, the operator norm of the Hessian of \(\|u\|^p\) is at most \(p(p-1)\|u\|^{p-2}\). Integrate along the segment and use \((a+b)^{p-2}\le2^{\max(p-3,0)}(a^{p-2}+b^{p-2})\).

Apply \eqref{eq:n:18.2} in \eqref{eq:n:18.1}, with \(u=B(x-a)\) and \(h=tBg_\mu(x)\). For each \(t>0\), the exact criterion is \begin{equation}\label{eq:n:18.5}
\boxed{
\nu_t[\mu](\|B(\,\cdot-a)\|^p)<\infty
\ \Longleftrightarrow\ 
\begin{cases}
\mu(\|B(\,\cdot-a)\|^p)<\infty,\\
\displaystyle\int\left(
\|B(x-a)\|^{p-2}\|Bg_\mu(x)\|^2
+\|Bg_\mu(x)\|^p\right)dx<\infty.
\end{cases}}
\end{equation} When these quantities are finite, the moment increment is bounded above and below by the constants in \eqref{eq:n:18.3} times \begin{equation}\label{eq:n:18.6}
t\int\|B(x-a)\|^{p-2}\|Bg_\mu(x)\|^2dx
+t^{p-1}\int\|Bg_\mu(x)\|^pdx.
\end{equation} In particular, finiteness of a given moment of order \(p\ge2\) at one positive time is equivalent to its finiteness at every positive time.

\subsubsection{The criterion for every power above one}\label{sec:all-power-criterion}

For every \(p>1\), the power remainder satisfies
\begin{equation}\label{eq:all-power-remainder}
c_p(\|u\|+\|h\|)^{p-2}\|h\|^2
\le\mathcal R_p(u,h)
\le C_p(\|u\|+\|h\|)^{p-2}\|h\|^2,
\end{equation}
where \(c_p,C_p>0\) depend only on \(p\), and the expression is zero at \(u=h=0\). For \(p\ge2\), this follows from \eqref{eq:n:18.2} and elementary comparability of
\[
(\|u\|+\|h\|)^{p-2}\|h\|^2
\quad\hbox{and}\quad
\|u\|^{p-2}\|h\|^2+\|h\|^p.
\]
For \(1<p<2\), valid constants are
\begin{equation}\label{eq:subquadratic-constants}
c_p=\frac{p(p-1)}2,\qquad
C_p=\frac{p\,6^{2-p}}{p-1}.
\end{equation}
The Hessian of \(\|u\|^p\), away from zero, has eigenvalues between
\(p(p-1)\|u\|^{p-2}\) and \(p\|u\|^{p-2}\). Its singularity along a segment through zero is integrable because \(p-2>-1\), so the integral Taylor formula remains valid. Put \(S=\|u\|+\|h\|\). Since the exponent is negative and \(\|u-sh\|\le S\),
\[
\mathcal R_p(u,h)
\ge p(p-1)\|h\|^2\int_0^1(1-s)\|u-sh\|^{p-2}ds
\ge\frac{p(p-1)}2S^{p-2}\|h\|^2.
\]
For the upper bound, if \(\|u\|\ge2\|h\|\), then
\[
\mathcal R_p(u,h)
\le\frac p2\left(\frac{\|u\|}{2}\right)^{p-2}\|h\|^2
\le\frac p2\,3^{2-p}S^{p-2}\|h\|^2.
\]
In the remaining case \(S\le3\|h\|\). For \(h\ne0\), put \(b=\langle u,h\rangle/\|h\|^2\). Projection onto the line through \(h\) gives
\[
\begin{aligned}
\mathcal R_p(u,h)
&\le p\|h\|^p\int_0^1|b-s|^{p-2}ds\\
&\le\frac{p\,2^{2-p}}{p-1}\|h\|^p\\
&\le\frac{p\,6^{2-p}}{p-1}S^{p-2}\|h\|^2.
\end{aligned}
\]
The integral is maximized at \(b=1/2\). This proves \eqref{eq:all-power-remainder}.

Apply \eqref{eq:all-power-remainder} in the extended identity \eqref{eq:n:18.1}, with \(u=B(x-a)\) and \(h=tBg_\mu(x)\). The output \(p\)-moment is finite precisely when its source moment and
\[
\int
\bigl(\|B(x-a)\|+t\|Bg_\mu(x)\|\bigr)^{p-2}
\|Bg_\mu(x)\|^2\,dx
\]
are finite. For every fixed \(t>0\),
\[
\min(1,t)(r+s)\le r+ts\le\max(1,t)(r+s).
\]
Thus the integrability condition is equivalent to its value at \(t=1\), including when \(p-2<0\). This proves the criterion in Theorem~\ref{thm:moments}. It also gives two-sided moment-increment estimates with the same constants and the integrand at time \(t\), multiplied by \(t\).

\begin{corollary}[Finiteness of moments at positive times]\label{cor:moment-time-invariance}
For every probability source \(\mu\), every linear map \(B\), and every \(q>0\), finiteness of
\(\nu_t[\mu](\|B(\,\cdot-a)\|^q)\) is independent of \(t>0\). It is also independent of the centre \(a\).
\end{corollary}
\begin{proof}
The criterion just proved gives the assertion for \(q>1\). For \(0<q\le1\), Theorem~\ref{thm:transport} supplies a coupling with \(X\sim\mu\), \(Y\sim\nu_t[\mu]\), and \(\mathbb E|X-Y|<\infty\). Hence \(\mathbb E\|B(X-Y)\|^q<\infty\), while
\[
\bigl|\|B(X-a)\|^q-\|B(Y-a)\|^q\bigr|
\le\|B(X-Y)\|^q.
\]
The source and output moments are therefore finite simultaneously. Translating \(a\) changes the norm by at most a constant, which preserves moment finiteness at every positive order.
\end{proof}

\subsubsection{\texorpdfstring{Every nonzero projection has infinite \(d\)-th moment}{Every nonzero projection has infinite d-th moment}}\label{every-nonzero-projection-has-infinite-d-th-moment}

For every probability source, every \(t>0\), and every nonzero \(v\in\mathbb R^d\), \begin{equation}\label{eq:n:18.7}
\boxed{\quad
\int|v\cdot x|^d\,\nu_t[\mu](dx)=\infty.
\quad}
\end{equation} To prove this, set \(\mu_R=(D_{1/R})_\#\mu\). Then \(\mu_R\Rightarrow\delta_0\), and \eqref{eq:n:1.2} gives \begin{equation}\label{eq:n:18.8}
g_{\mu_R}(z)=R^{d-1}g_\mu(Rz)
\longrightarrow K_d(z)
\quad\hbox{locally in }L^q,\quad1\le q<\beta.
\end{equation} On the annulus \(A=\{1<|z|<2\}\), convergence in measure and Fatou's lemma imply \begin{equation}\label{eq:n:18.9}
\liminf_{R\to\infty}
\int_A|v\cdot z|^{d-2}|v\cdot g_{\mu_R}(z)|^2dz
\ge\int_A|v\cdot z|^{d-2}|v\cdot K_d(z)|^2dz>0.
\end{equation} For justification of the liminf over all \(R\), take a sequence realizing the liminf, and then an almost-everywhere convergent subsequence from \eqref{eq:n:18.8}. The weight is bounded on the annulus and is understood as one when \(d=2\).

A change of variables shows that the integral on the left of \eqref{eq:n:18.9} equals \[
\int_{R<|x|<2R}|v\cdot x|^{d-2}|v\cdot g_\mu(x)|^2dx.
\] Disjoint dyadic annuli therefore force the integral over all space to diverge. Use \eqref{eq:n:18.4} with \(p=d\), the scalar map \(B(x)=v\cdot x\), and identity \eqref{eq:n:18.1}. This proves \eqref{eq:n:18.7}.

It follows that every nonzero linear map \(B\) into a Hilbert space satisfies \begin{equation}\label{eq:n:18.10}
\int\|B(x-a)\|^p\,\nu_t[\mu](dx)=\infty
\quad\hbox{for every }p\ge d\hbox{ and every }a.
\end{equation} Choose a nonzero scalar functional of \(B\), use \eqref{eq:n:18.7}, and note that translating the centre does not change moment finiteness.

For the radial conclusion alone, there is a short flux proof. The distributional equation \(\operatorname{div}g_\mu=\mu\), tested against smooth radial cutoffs, yields \[
\int_{S_R}g_\mu\cdot\theta\,dS=\mu(B_R)
\quad\hbox{for almost every }R>0.
\] Cauchy-Schwarz on the spheres then gives \[
\int|x|^{d-2}|g_\mu(x)|^2dx
\ge\frac1{s_d}\int_0^\infty\mu(B_R)^2\frac{dR}{R}=\infty,
\] because \(\mu(B_R)\to1\). Equation \eqref{eq:n:18.4} again forces the radial \(d\)-th moment to diverge.

\begin{corollary}[An atom forces the point-source moment threshold]\label{cor:atomic-moments}
Suppose that \(\mu\) has at least one atom. Then, for every \(t>0\), every nonzero linear map \(B:\mathbb R^d\to\mathcal H\), every centre \(a\), and every \(q\ge\beta=d/(d-1)\),
\[
\int\|B(x-a)\|^q\,\nu_t[\mu](dx)=\infty.
\]
No condition is imposed on the rest of the source.
\end{corollary}
\begin{proof}
Let \(x_0\) be an atom of mass \(m>0\), and put
\[
\mu_r=(y\mapsto(y-x_0)/r)_\#\mu.
\]
Then \(\mu_r\) converges vaguely to \(m\delta_0\) as \(r\downarrow0\), by dominated convergence against compactly supported continuous tests. The kernel-valued map used in \eqref{eq:n:1.2} is continuous, bounded, and vanishes at infinity. Its finite-rank approximations can therefore be chosen with scalar coefficients in \(C_0\). Consequently the same argument proves local \(L^\ell\)-convergence under vague convergence of finite positive sources with uniformly bounded masses. It follows that
\[
g_{\mu_r}(z)=r^{d-1}g_\mu(x_0+rz)
\longrightarrow mK_d(z)
\quad\hbox{locally in }L^\ell,\qquad1\le\ell<\beta.
\]
Set \(A=\{1<|z|<2\}\), \(u_r(z)=r^{d-1}\|B(x_0+rz-a)\|\), and \(w_r(z)=\|Bg_{\mu_r}(z)\|\). Then \(u_r\to0\) uniformly on \(A\), and \(w_r\to m\|BK_d\|\) in measure there. Since \(d-\beta(d-1)=0\), a change of variables gives
\[
\begin{aligned}
&\int_{r<|x-x_0|<2r}
\bigl(\|B(x-a)\|+\|Bg_\mu(x)\|\bigr)^{\beta-2}
\|Bg_\mu(x)\|^2\,dx\\
&\hspace{15mm}=\int_A(u_r(z)+w_r(z))^{\beta-2}w_r(z)^2\,dz.
\end{aligned}
\]
Take an almost-everywhere convergent subsequence along any sequence realizing the lower limit. Fatou's lemma gives
\[
\liminf_{r\downarrow0}\int_A(u_r+w_r)^{\beta-2}w_r^2\,dz
\ge m^\beta\int_A\|BK_d(z)\|^\beta\,dz>0.
\]
The integrand is zero when both terms vanish. The last integral is positive because \(B\ne0\). Summing over the disjoint annuli with radii \(r=2^{-k}\) makes the weighted field integral diverge. The criterion at \(p=\beta>1\) proves divergence of the \(\beta\)-th output moment. Every higher moment diverges as well.
\end{proof}

\subsubsection{Sharpness of the ceiling and the complete point-source moment range}\label{sharpness-of-the-ceiling-and-the-complete-point-source-moment-range}

If \(\mu\) has a bounded compactly supported density, then \(g_\mu\) is bounded locally and is \(O(|x|^{1-d})\) at infinity. For \(d\ge3\), these facts give \(g_\mu\in L^2\), and \eqref{eq:n:15.1} gives a finite second moment. For \(2\le p<d\), both integrals in \eqref{eq:n:18.5} are finite: the weighted quadratic term has radial tail \(O(r^{p-d-1})\), and the \(p\)-th field term is integrable because \(p(d-1)>d\). Thus these sources have finite output moments for every \(0<q<d\), while \eqref{eq:n:18.10} excludes every \(q\ge d\). In the plane, the already proved universal moment comparison gives all \(q<2=d\). Hence the upper threshold \(d\) is attained as a moment threshold by bounded compact source densities.

There are consequently two distinct exact thresholds: \(d/(d-1)\) is the range guaranteed uniformly over all sources with the corresponding moment, and \(d\) is the highest possible moment threshold of any positive-time output. The first is attained by a point source, while the second is attained by bounded compact source densities.

\section{Sharp bounds from source-averaged Laplacians}\label{sec:curvature}

\subsection{The integral to be estimated}

Let \(d\ge2\), \(s_d=|S^{d-1}|\), \(K_d(x)=x/(s_d|x|^d)\), and \(g_\mu=K_d*\mu\), where \(\mu\) is any probability on \(\mathbb R^d\). For a finite convex globally Lipschitz function \(f\), write \[
\mathcal R_t(\mu,f)=\frac1t\int_{\mathbb R^d}
 [f(x-tg_\mu(x))-f(x)+t\nabla f(x)\cdot g_\mu(x)]\,dx.
\] This is a finite nonnegative number even when the two expectations \(\mu(f)\) and \(\nu_t[\mu](f)\) are infinite. When those expectations are finite, \[
\mathcal R_t(\mu,f)=\nu_t[\mu](f)-\mu(f).
\] Subtracting an affine supporting function leaves \(\mathcal R_t\) unchanged. Jensen's inequality in the field gives the compensated inequality \begin{equation}\label{eq:l:1}
\mathcal R_t(\mu,f)
\le \int\mu(dy)\int\kappa_t(dz)\,[f(y+z)-f(y)].
\end{equation} The inner difference is absolutely integrable uniformly in \(y\), since \(\kappa_t\) has a finite first moment. Thus \eqref{eq:l:1} is meaningful for every source probability.

\subsection{Only a source-averaged curvature bound is needed}

The distributional Laplacian \(\Delta f\) of a convex function is a positive Radon measure. Define, for almost every \(r>0\), \[
A_{\mu,f}(r)=\frac1{s_d r^{d-1}}
 \int_{\mathbb R^d}\Delta f(B(y,r))\,\mu(dy).
\] Let \(\overline F_t(r)=\kappa_t\{|z|>r\}\). Then the right side of \eqref{eq:l:1} is exactly \begin{equation}\label{eq:l:2}
\boxed{\quad
\int_0^\infty \overline F_t(r) A_{\mu,f}(r)\,dr.
\quad}
\end{equation} In particular, if \(f\) is \(L\)-Lipschitz and \begin{equation}\label{eq:l:3}
A_{\mu,f}(r)\le Hr\quad\text{for almost every }r>0,
\end{equation} then \begin{equation}\label{eq:l:4}
\boxed{\quad
0\le\mathcal R_t(\mu,f)\le B_d(t;L,H)
:=\int_0^\infty\overline F_t(r)\min\{Hr,L\}\,dr.
\quad}
\end{equation} A source-independent sufficient condition for \eqref{eq:l:3} is \begin{equation}\label{eq:l:5}
\Delta f\le dH\,dx.
\end{equation} The more restrictive matrix inequality \(D^2f\preceq HI\) is unnecessary. Condition \eqref{eq:l:3}, which averages curvature only over balls centred at the source, is weaker still.

\subsubsection{Proof}\label{proof}

For a centre \(y\), set \[
m_y(r)=\int_{S^{d-1}} f(y+r\theta)\,d\bar\sigma(\theta)-f(y),
\] where \(\bar\sigma\) is uniform probability on the sphere. The spherical mean identity and the divergence theorem give \begin{equation}\label{eq:l:6}
m_y'(r)=\frac{\Delta f(B(y,r))}{s_d r^{d-1}}
\quad\text{for almost every }r>0.
\end{equation} For nonsmooth convex \(f\), this follows by positive mollification and the distributional spherical mean formula. Convexity gives \(m_y'\ge0\), and the Lipschitz condition gives \(m_y'\le L\). Rotational invariance of \(\kappa_t\), followed by Tonelli, proves \[
\int\mu(dy)\int\kappa_t(dz)[f(y+z)-f(y)]
=\int\mu(dy)\int\kappa_t(dz)\int_0^{|z|}m_y'(r)\,dr
=\int_0^\infty\overline F_t(r)A_{\mu,f}(r)\,dr.
\] The centred spherical means are nonnegative, so this interchange has no cancellation issue. Condition \eqref{eq:l:3} and \(A_{\mu,f}\le L\) prove \eqref{eq:l:4}. Finally, \eqref{eq:l:5} implies \(\Delta f(B(y,r))\le dH|B_r|=s_dHr^d\), which proves \eqref{eq:l:3}.

\subsection{The bound is attained}

For \(L,H>0\), let \[
\phi_{L,H}(r)=\int_0^r\min\{Hs,L\}\,ds
=\begin{cases}
Hr^2/2,&0\le r\le L/H,\\
Lr-L^2/(2H),&r\ge L/H.
\end{cases}
\] The function \(f(x)=\phi_{L,H}(|x|)\) is convex and \(L\)-Lipschitz. It has \[
\Delta f(x)=\begin{cases}
dH,&|x|<L/H,\\
(d-1)L/|x|,&|x|>L/H,
\end{cases}
\] with no surface measure at the joining sphere, because the radial derivative is continuous. Therefore \(\Delta f\le dH\,dx\). For \(\mu=\delta_0\), every step in \eqref{eq:l:1}--\eqref{eq:l:4} is an equality, and \[
\mathcal R_t(\delta_0,f)
=\int\phi_{L,H}(|z|)\,\kappa_t(dz)
=B_d(t;L,H).
\] Thus \eqref{eq:l:4} is the optimal universal bound both under \eqref{eq:l:3} and under the simpler global condition \eqref{eq:l:5}. If \(L=0\) or \(H=0\), its value is zero.

\subsection{Explicit planar formula and small-time behaviour}

Put \(a=t/s_d\). For the point-source law, let \(r_-(R),r_+(R)>0\) solve \[
r_\pm-a r_\pm^{1-d}=\pm R.
\] Then \begin{equation}\label{eq:l:7}
\kappa_t(B_R)=\frac{r_+(R)^d-r_-(R)^d-R^d}{da}.
\end{equation} Consequently \eqref{eq:l:4} is an explicit one-dimensional integral in every dimension.

In dimension two, \[
\overline F_t(r)=\frac{(\sqrt{r^2+4a}-r)^2}{4a},\qquad a=t/(2\pi).
\] Writing \(z=L/(H\sqrt a)\), integration in \eqref{eq:l:4} gives \begin{equation}\label{eq:l:8}
\boxed{\quad
B_2(t;L,H)=Ha\left[
\operatorname{arsinh}(z/2)
+\frac{z\sqrt{z^2+4}(z^2+10)-z^4-12z^2}{24}
\right].
\quad}
\end{equation} This expression is understood by continuity when \(L=0\). Its integral form is more stable numerically when \(z\) is large. For fixed positive \(L,H\), \begin{equation}\label{eq:l:9}
B_2(t;L,H)=Ha\left[\log\frac{L}{H\sqrt a}+\frac34+o(1)\right]
\qquad(t\downarrow0).
\end{equation}

For \(d>2\), the point-source tail has \[
\overline F_t(r)\sim\frac1d a^{1/(d-1)}r^{-d/(d-1)}
\quad\text{when }r/a^{1/d}\longrightarrow\infty.
\] Scaling the integral \eqref{eq:l:4}, or splitting it at a fixed multiple of \(a^{1/d}\) and applying the radial tail bound, gives \begin{equation}\label{eq:l:10}
\boxed{\quad
B_d(t;L,H)\sim
\frac{(d-1)^2}{d(d-2)}
\left(\frac t{s_d}\right)^{1/(d-1)}
H^{1/(d-1)}L^{(d-2)/(d-1)}.
\quad}
\end{equation} To justify dominated convergence in this calculation, \eqref{eq:l:7} gives a constant \(C_d\) with \(\overline F_t(r)\le C_d\min\{1,a^{1/(d-1)}r^{-d/(d-1)}\}\). The integral of \(r^{-d/(d-1)}\min\{Hr,L\}\) is finite precisely because \(d>2\); its value is \((d-1)^2H^{1/(d-1)}L^{(d-2)/(d-1)}/(d-2)\).

If a convex Lipschitz \(f\) is integrable under an arbitrary source \(\mu\), the finite-cost coupling in Theorem~\ref{thm:transport} implies that it is integrable under \(\nu_t[\mu]\). The cutoff proof of the remainder identity then passes by dominated convergence, so \[
\nu_t[\mu](f)-\mu(f)=\mathcal R_t(\mu,f).
\] Thus the sharp bounds in this section require only integrability of the chosen test when they are written as finite expectation differences. Their compensated forms hold for every probability source.

\section{Finite sources and constant elliptic operators}\label{sec:affine}

\subsection{Finite positive sources}

Every finite positive source \(\rho\) of mass \(M>0\) is also covered without moment assumptions. Put \[
Q_t[\rho]=M\nu_{tM}[\rho/M].
\] Then \begin{equation}\label{eq:n:15.2}
(\operatorname{Id}-tK_d*\rho)_\#dx=dx+tQ_t[\rho],
\qquad Q_t[\rho](\mathbb R^d)=M,
\end{equation} and \begin{equation}\label{eq:n:15.3}
\rho(f)\le Q_s[\rho](f)\le Q_t[\rho](f)
\le(\rho*\kappa_{tM})(f)
\end{equation} for nonnegative convex tests and \(0\le s\le t\). The same unnormalized remainder proves convexity in the finite positive source whenever a mixture has finite total mass. This gives a conic version of the construction, with \begin{equation}\label{eq:n:15.4}
Q_t[c\rho]=cQ_{ct}[\rho],\qquad c\ge0.
\end{equation} For mass zero define \(Q_t[0]=0\).

\subsection{Constant elliptic operators and affine covariance}\label{sec:elliptic}

Let \(A\) be a real symmetric positive definite \(d\times d\) matrix, put \(L=A^{1/2}\), and let \(J=\det L=\sqrt{\det A}\). With \(\Delta\Gamma_d=\delta_0\), define \begin{equation}\label{eq:m:6.1}
G_A(x)=J^{-1}\Gamma_d(L^{-1}x),\qquad
K_A(x)=A\nabla G_A(x)=J^{-1}L K_d(L^{-1}x).
\end{equation} Then \(\operatorname{div}(A\nabla G_A)=\delta_0\) distributionally. For \(g^A_\mu=K_A*\mu\), define \(T_t^{A,\mu}=\operatorname{Id}-tg^A_\mu\). A direct change of variables gives \begin{equation}\label{eq:m:6.2}
\boxed{\displaystyle
(T_t^{A,\mu})_\#dx=dx+t\nu_t^A[\mu],
\qquad
\nu_t^A[\mu]=L_\#\nu_{t/J}[(L^{-1})_\#\mu].
}
\end{equation} Here a matrix in a pushforward denotes its associated linear map. Positivity, exact mass, joint weak continuity, and all nonnegative convex integral comparisons follow from the isotropic results, since invertible linear maps preserve convexity. On \(\mathcal P_1\) these are ordinary convex-order comparisons. The optimal universal convolution law is \begin{equation}\label{eq:m:6.3}
\kappa_t^A=L_\#\kappa_{t/J},
\qquad
\mu\le_{\rm cx}\nu_t^A[\mu]\le_{\rm cx}\mu*\kappa_t^A.
\end{equation} For every convex \(\ell\)-Lipschitz function in the Euclidean metric, \begin{equation}\label{eq:m:6.4}
\boxed{\displaystyle
0\le\int f\,d\nu_t^A[\mu]-\int f\,d\mu
\le\frac{2d\ell}{d+1}
\left(\frac t{s_d\sqrt{\det A}}\right)^{1/d}
\int_{S^{d-1}}|A^{1/2}\theta|\,d\bar\sigma(\theta).
}
\end{equation} This coefficient is exact: use \(\mu=\delta_0\) and \(f(x)=\ell|x|\). The factor depends only on the shape of \(A\), because replacing \(A\) by a positive scalar multiple leaves both \(K_A\) and \eqref{eq:m:6.4} unchanged. The analogous sharp \(q\)-moment increment is obtained by replacing the first-moment coefficient by \begin{equation}\label{eq:m:6.5}
C_{d,q}\left(\frac t{s_d\sqrt{\det A}}\right)^{q/d}
\int_{S^{d-1}}|A^{1/2}\theta|^q\,d\bar\sigma(\theta).
\end{equation} This extends the construction from the Laplacian to every constant uniformly elliptic operator in divergence form, with the flux \(A\nabla G_A\) as the displacement field.

The finite transport estimate also gives, for every probability source, \[
W_1(\nu_t^A[\mu],\mu)
\le \|A^{1/2}\|\,C_d
\left(\frac{t}{\sqrt{\det A}}\right)^{1/d}.
\] The inverse-time mixture inequality is preserved by the same change of variables. Every nonzero linear image of \(\nu_t^A[\mu]\) has infinite \(d\)-th moment.

\section{Examples and limitations of the comparisons}\label{sec:examples}

\subsection{A probability with finite Newtonian energy}\label{sec:ball-example}

Take \(d=3\) and let \(\mu\) be uniform on the unit ball. Then \[
g_\mu(x)=
\begin{cases}
x/(4\pi),&|x|\le1,\\
x/(4\pi|x|^3),&|x|>1.
\end{cases}
\] Direct radial integration gives \[
\int g_\mu g_\mu^T\,dx=\frac1{10\pi}I_3,
\qquad \operatorname{Cov}(\mu)=\frac15I_3.
\] The exact quadratic identity in Section~\ref{sec:quadratic} yields \begin{equation}\label{eq:e:4.1}
\boxed{\quad
\operatorname{Cov}(\nu_t[\mu])
=\left(\frac15+\frac t{10\pi}\right)I_3.
\quad}
\end{equation} In this example every positive-time excess law has a finite second moment, although the universal comparison kernel has an infinite second moment.

Put \(\tau=t/(4\pi)\). For \(f(x)=|x|\), the remainder integral can also be evaluated exactly: \begin{equation}\label{eq:e:4.2}
\int |x|\,\nu_t[\mu](dx)
=
\begin{cases}
3/4,&0\le\tau\le1,\\
(3/2)\tau^{1/3}-3/4,&\tau>1.
\end{cases}
\end{equation} Indeed, the remainder vanishes while the radial map preserves orientation, and for \(\tau>1\) its positive part contributes \[
\frac2\tau\left[
\int_0^1(\tau-1)r^3\,dr+
\int_1^{\tau^{1/3}}(\tau-r^3)\,dr
\right]
=\frac32(\tau^{1/3}-1).
\] At \(t=4\pi\), the entire unit ball is mapped to zero. Since its volume is \(4\pi/3\), the probability \(\nu_{4\pi}[\mu]\) has an atom of mass \(1/3\) at zero. Thus singular parts of the excess measure are essential even for an input probability with bounded density. The measure formulation of the theorem retains them.

\begin{corollary}[Composition changes the moment threshold]\label{cor:nonsemigroup}
Let \(d\ge3\), let \(\mu\) be uniform probability on \(B_1\), and put \(t_0=s_d\). For every \(s>0\),
\[
\nu_s[\nu_{t_0}[\mu]]\ne\nu_{s+t_0}[\mu].
\]
The iterated law has a finite \(q\)-th moment precisely for \(0<q<d/(d-1)\), while the single-step law has a finite \(q\)-th moment precisely for \(0<q<d\).
\end{corollary}
\begin{proof}
The ball field \eqref{eq:n:12.1} gives \(g_\mu(x)=x/s_d\) on \(B_1\). Thus \(T_{t_0}^\mu\) maps the entire ball to zero. Outside the ball, its radial function \(r-r^{1-d}\) vanishes only at \(r=1\), a null source set. The defining pushforward identity therefore gives
\[
\nu_{t_0}[\mu]\{0\}=\frac{|B_1|}{s_d}=\frac1d.
\]
Since \(\mu\) has a bounded compact density, its positive-time outputs have precisely the finite moment orders \(0<q<d\), by Theorem~\ref{thm:moments}. In particular, \(\nu_{t_0}[\mu]\) has every moment below \(\beta=d/(d-1)\). Moment preservation gives those moments for \(\nu_s[\nu_{t_0}[\mu]]\), and Corollary~\ref{cor:atomic-moments} excludes every order \(q\ge\beta\). The single-step output \(\nu_{s+t_0}[\mu]\) retains every order below \(d\). Since \(\beta<d\), the laws differ.
\end{proof}

\subsection{The source convex order is not preserved}\label{sec:source-obstruction}

The mixture inequality in the main theorem is a convexity statement about the source measure. The transformation does not preserve convex order between two sources. This has an exact radial example.

In dimension three, let \(\beta\) be uniform probability on the unit ball. Jensen's inequality gives \(\delta_0\le_{\rm cx}\beta\). At \(t=4\pi\), the point-source moment formula gives \[
\int |x|\,\nu_{4\pi}[\delta_0](dx)=\frac32.
\] The calculation in Section~\ref{sec:ball-example} gives \[
\int |x|\,\nu_{4\pi}[\beta](dx)=\frac34.
\] Therefore \(\nu_{4\pi}[\delta_0]\not\le_{\rm cx}\nu_{4\pi}[\beta]\). In particular, a lower comparison with the point-source kernel cannot be added solely from a condition on the source barycentre.

\subsection{The one-dimensional boundary}\label{sec:dimension-one}

The dimension restriction in the convex-order theorem is also genuine. In one dimension take \(\Gamma_1(x)=|x|/2\), and let \(\mu\) be uniform probability on \([-1,1]\). Then

\[
g(x)=\begin{cases}
-1/2,&x<-1,\\
x/2,&|x|\le1,\\
1/2,&x>1.
\end{cases}
\]

For \(0<t<2\), the excess measure has density

\[
\frac{t}{2-t}\,\mathbf1_{[-1+t/2,\,1-t/2]},
\]

and \(\nu_t\) is uniform on the shrinking interval \([-1+t/2,1-t/2]\). Its variance is \((1-t/2)^2/3\), which decreases with \(t\). Thus the increasing time comparison fails in dimension one. The linear-growth cutoff error has order one in this dimension.

\section{Weak evolution and an exact martingale criterion}\label{sec:weak-evolution-duality}

The compensated remainder gives a positive matrix-valued evolution for every source. It also reduces the full martingale displacement question to a scalar inequality for finite sources and piecewise affine tests. The two obstructions at the end of this section identify limitations of the convex-order sandwich and of differentiation with respect to an inserted source.

\subsection{Continuously differentiable weak evolution}

For a matrix-valued measure \(A=(A_{ij})\), write
\(A(D^2f)=\sum_{i,j}\int\partial_{ij}f\,dA_{ij}\).

\begin{theorem}[Weak evolution with a positive matrix flux]\label{thm:weak-evolution}
Let \(d\ge2\) and let \(\mu\) be any probability source. For \(t>0\), the formula
\begin{equation}\label{eq:positive-matrix-flux}
\mathsf A_t^\mu
=\frac1{t^2}\int_0^t s\,(T_s^\mu)_\#
\bigl(g_\mu g_\mu^T\,dx\bigr)\,ds
\end{equation}
defines a locally finite positive semidefinite matrix-valued measure. For every \(f\in C_c^2(\mathbb R^d)\), the function \(t\mapsto\nu_t[\mu](f)\) belongs to \(C^1((0,\infty))\), and
\begin{equation}\label{eq:weak-evolution-derivative}
\boxed{\qquad
\frac d{dt}\nu_t[\mu](f)=\mathsf A_t^\mu(D^2f).
\qquad}
\end{equation}
Equivalently,
\begin{equation}\label{eq:weak-evolution-pde}
\partial_t\nu_t[\mu]
=\operatorname{div}\operatorname{div}\mathsf A_t^\mu
\end{equation}
in distributions. No source moment or field-energy assumption is required.
\end{theorem}
\begin{proof}
The weak-\(L^\beta\) estimate \eqref{eq:n:1.1}, with \(\beta=d/(d-1)>1\), implies
\begin{equation}\label{eq:flux-field-tail}
\int_{\{|g_\mu|>\ell\}}|g_\mu|\,dx
\le \frac{\beta A_d}{\beta-1}\ell^{1-\beta},
\qquad \ell>0.
\end{equation}
We first prove that, for every \(R,T>0\),
\begin{equation}\label{eq:flux-time-integrability}
J_{R,T}:=\int_0^T\int
\mathbf1_{B_R}(x-sg_\mu(x))|g_\mu(x)|^2\,dx\,ds<\infty.
\end{equation}
Fix \(x\) with \(g_\mu(x)\ne0\). The times for which \(x-sg_\mu(x)\in B_R\) form an interval of length at most \(2R/|g_\mu(x)|\). On \(B_{2R}\), their contribution to \eqref{eq:flux-time-integrability} is therefore at most
\[
2R\int_{B_{2R}}|g_\mu(x)|\,dx<\infty.
\]
The contribution is zero where \(g_\mu=0\). Outside \(B_{2R}\), a nonempty time interval with \(s\le T\) requires
\[
|g_\mu(x)|\ge\frac{|x|-R}{T}.
\]
On the annulus \(R_k<|x|\le2R_k\), where \(R_k=2^{k+1}R\), the integrated contribution is consequently at most
\[
2R\int_{\{|g_\mu|\ge R_k/(2T)\}}|g_\mu|\,dx
\le C_d R\left(\frac{R_k}{T}\right)^{1-\beta}.
\]
These bounds are summable in \(k\), proving \eqref{eq:flux-time-integrability}. Since \(s\le t\), it follows that
\[
\operatorname{tr}\mathsf A_t^\mu(B_R)\le t^{-1}J_{R,t}<\infty.
\]
The integrand in \eqref{eq:positive-matrix-flux} is positive semidefinite, so the formula defines all matrix entries as locally finite measures and proves the asserted positivity.

Take \(f\in C_c^2\), with \(\operatorname{supp}D^2f\subset B_R\). Taylor's integral formula and \eqref{eq:flux-time-integrability} justify Fubini in
\[
R_t^\mu[f](x)=\int_0^t(t-s)
 g_\mu(x)^TD^2f(T_s^\mu(x))g_\mu(x)\,ds.
\]
The compact-test identity \eqref{eq:n:3.5} therefore gives
\begin{equation}\label{eq:time-integrated-remainder}
\nu_t[\mu](f)=\mu(f)+\frac1t\int_0^t(t-s)B_f(s)\,ds,
\qquad
B_f(s):=\int g_\mu(x)^TD^2f(T_s^\mu(x))g_\mu(x)\,dx.
\end{equation}
Here \(B_f\) is defined for almost every \(s\), and belongs to \(L^1(0,T)\) for every finite \(T\). Its primitive is continuous. Consequently \(\int_0^t(t-s)B_f(s)\,ds\) is continuously differentiable, and differentiating \eqref{eq:time-integrated-remainder} at every \(t>0\) gives
\[
\frac d{dt}\nu_t[\mu](f)
=\frac1{t^2}\int_0^t sB_f(s)\,ds
=\mathsf A_t^\mu(D^2f).
\]
The right side is continuous in \(t>0\). This proves all assertions.
\end{proof}

\subsection{Piecewise affine dual tests}

\begin{lemma}\label{lem:polyhedral-remainder}
Let \(\mu\) be a compactly supported probability source, and let \(f\) be a continuous piecewise affine function with finitely many affine pieces. Then
\begin{equation}\label{eq:polyhedral-remainder-integrable}
\int|R_t^\mu[f](x)|\,dx<\infty,
\qquad
\nu_t[\mu](f)=\mu(f)+\frac1t\int R_t^\mu[f](x)\,dx.
\end{equation}
\end{lemma}
\begin{proof}
The function \(f\) is globally Lipschitz. On every bounded set,
\[
|R_t^\mu[f](x)|\le2t\operatorname{Lip}(f)|g_\mu(x)|,
\]
which is integrable by local integrability of the field, including near source atoms. Compact support of \(\mu\) also gives, as \(r=|x|\to\infty\),
\begin{equation}\label{eq:compact-source-field-expansion}
g_\mu(x)=\frac{x}{s_dr^d}+O(r^{-d}),
\qquad |g_\mu(x)|=O(r^{1-d}).
\end{equation}
Refine the affine regions of \(f\) to an arrangement of finitely many hyperplanes. The remainder vanishes whenever the segment from \(x\) to \(x-tg_\mu(x)\) crosses none of those hyperplanes. For a crossed hyperplane \(H=\{x:n\cdot x=c\}\), with \(|n|=1\),
\[
|n\cdot x-c|\le t|n\cdot g_\mu(x)|.
\]
The coarse bound in \eqref{eq:compact-source-field-expansion} first gives \(n\cdot x=O(1)\). Its more precise expansion then implies
\[
|n\cdot g_\mu(x)|=O(r^{-d}),
\qquad\operatorname{dist}(x,H)=O(r^{-d}).
\]
Inside a sufficiently large dyadic annulus \(R<|x|<2R\), the possible crossings therefore lie in finitely many strips of total volume at most \(C/R\). The coarse remainder bound on that annulus is \(CR^{1-d}\), so its integral is at most \(CR^{-d}\). Summation over dyadic annuli proves absolute integrability.

Both \(\mu\) and \(\nu_t[\mu]\) belong to \(\mathcal P_1\). Apply the cutoff product identity \eqref{eq:n:5.1} to \(\theta_Rf\). The error bounds \eqref{eq:n:5.2}--\eqref{eq:n:5.5} use only the Lipschitz bound and linear growth of the test. They therefore apply to the present signed function. Absolute integrability of the remainder and the first moments permit dominated convergence in the compact-test identity, giving the second assertion of \eqref{eq:polyhedral-remainder-integrable}.
\end{proof}

For a finite source and a normalized convex polyhedral cost, write
\begin{equation}\label{eq:finite-dual-data}
\mu=\sum_{i=1}^n p_i\delta_{a_i},\qquad
p_i>0,\quad\sum_i p_i=1,\qquad
\Phi\ge0,\quad\Phi(0)=0.
\end{equation}
Here a finite convex polyhedral function means the maximum of finitely many affine functions. For arbitrary \(b_i\in\mathbb R\) and \(h_i\in\mathbb R^d\), set
\begin{equation}\label{eq:martingale-dual-test}
f_{b,h}(y)=\min_{1\le i\le n}
\{\Phi(y-a_i)-b_i-h_i\cdot(y-a_i)\}.
\end{equation}
This is a continuous piecewise affine function with finitely many pieces. Define
\begin{equation}\label{eq:martingale-dual-objective}
\mathcal D_t(\mu,\Phi;b,h)
=\sum_i p_i[b_i+f_{b,h}(a_i)]
+\frac1t\int R_t^\mu[f_{b,h}](x)\,dx.
\end{equation}
Lemma~\ref{lem:polyhedral-remainder} proves absolute convergence of the integral. The contact terms satisfy
\begin{equation}\label{eq:martingale-dual-contact}
b_i+f_{b,h}(a_i)\le\Phi(0)=0.
\end{equation}

\begin{theorem}[Exact finite-source criterion]\label{thm:martingale-dual-reduction}
Fix \(d\ge2\) and \(t>0\). The following assertions are equivalent.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item Every probability source \(\mu\) admits a coupling \(X\sim\mu\), \(Y\sim\nu_t[\mu]\) such that
\[
D=Y-X\in L^1,\qquad\mathbb E[D\mid X]=0,
\qquad\mathcal L(D)\le_{\rm cx}\kappa_t.
\]
\item For every finite source and cost in \eqref{eq:finite-dual-data}, and all parameters in \eqref{eq:martingale-dual-test},
\begin{equation}\label{eq:martingale-dual-criterion}
\boxed{\qquad
\mathcal D_t(\mu,\Phi;b,h)
\le\int\Phi(z)\,\kappa_t(dz).
\qquad}
\end{equation}
\end{enumerate}
It suffices to check \textup{(ii)} for rational positive weights and rational source locations. To obtain \textup{(i)} at every positive time, it suffices to establish \textup{(ii)} at one fixed positive time.
\end{theorem}
\begin{proof}
We prove the finite-source dual formula first. Set \(\nu=\nu_t[\mu]\), and let \(\mathcal M(\mu,\nu)\) denote its ordinary martingale couplings with \(\mu\). This set is nonempty by Theorem~\ref{thm:main} and Strassen's theorem \cite{Strassen1965}. Both marginals belong to \(\mathcal P_1\).

Every coupling with first marginal supported on the \(a_i\) and second marginal \(\nu\) is given by measurable allocations \(q_i(y)\ge0\), \(\sum_iq_i(y)=1\). Its marginal and martingale constraints are
\begin{equation}\label{eq:finite-dual-constraints}
\int q_i\,d\nu=p_i,
\qquad\int(y-a_i)q_i(y)\,\nu(dy)=0.
\end{equation}
The corresponding displacement cost is \(\sum_i\int q_i(y)\Phi(y-a_i)\,\nu(dy)\). We have the exact identity
\begin{equation}\label{eq:finite-martingale-duality}
\begin{split}
\inf_{\pi\in\mathcal M(\mu,\nu)}
\int\Phi(y-x)\,d\pi
&=\sup_{b,h}\left\{\sum_i p_i b_i+\nu(f_{b,h})\right\}\\
&=\sup_{b,h}\mathcal D_t(\mu,\Phi;b,h).
\end{split}
\end{equation}
For weak duality, multiply the inequality defining the minimum in \eqref{eq:martingale-dual-test} by \(q_i\), sum, and apply \eqref{eq:finite-dual-constraints}.

Strong duality follows from finite-dimensional separation. The set of all probability allocations is weak-star compact in a finite product of \(L^\infty(\nu)\). Its constraint coordinates and cost are continuous in that topology, because their integrands belong to \(L^1(\nu)\). Their joint image is therefore a compact convex set in a finite-dimensional space. Separate it strictly from a point with the required constraint coordinates and a cost below the primal infimum. The separating functional has a positive cost coefficient: a zero coefficient could not distinguish that point from a feasible allocation with the same constraint coordinates, and comparison with such an allocation fixes the sign. Normalize that coefficient to one. Minimizing the resulting Lagrangian over the probability simplex of allocations gives the pointwise minimum \eqref{eq:martingale-dual-test} and proves the first equality in \eqref{eq:finite-martingale-duality}. Lemma~\ref{lem:polyhedral-remainder} proves its second equality.

Assertion \textup{(i)} now implies \textup{(ii)}. For the converse, first retain a finite source. The set \(\mathcal M(\mu,\nu)\) is weakly compact: its marginals are fixed and tight, and their finite first moments make all increments uniformly integrable, so the martingale constraints are closed. Expectations of continuous costs with linear growth are continuous on this set.

Take finitely many normalized convex polyhedral costs \(\Phi_1,\ldots,\Phi_m\). Their attainable cost vectors form a compact convex subset of \(\mathbb R^m\). If this set does not meet the coordinatewise upper box with bounds \(\kappa_t(\Phi_j)\), separation supplies coefficients \(\lambda_j\ge0\), not all zero, such that
\[
\inf_{\pi\in\mathcal M(\mu,\nu)}
\sum_j\lambda_j\int\Phi_j(y-x)\,d\pi
>\sum_j\lambda_j\kappa_t(\Phi_j).
\]
The sum \(\sum_j\lambda_j\Phi_j\) is again a normalized convex polyhedral cost, contradicting \textup{(ii)} and \eqref{eq:finite-martingale-duality}. Thus every finite family has a common feasible martingale coupling. The finite intersection property in the compact set \(\mathcal M(\mu,\nu)\) supplies one coupling for all these costs.

Every finite nonnegative convex function vanishing at zero is the increasing limit of finite maxima of affine minorants, with zero included. Monotone convergence gives its cost bound under this same coupling. Subtracting an affine support, whose expected increment is zero, gives the full convex-order assertion. In particular, choose a fixed \(1<p<\beta\). The common coupling satisfies
\begin{equation}\label{eq:dual-uniform-increment-moment}
\mathbb E|D|^p\le\int|z|^p\,\kappa_t(dz)<\infty.
\end{equation}

For an arbitrary probability source, choose finitely supported probabilities \(\mu_j\Rightarrow\mu\). Joint weak continuity gives \(\nu_t[\mu_j]\Rightarrow\nu_t[\mu]\). The resulting couplings are tight, so a subsequence converges weakly to a coupling \(\pi\) of the desired marginals. Bound \eqref{eq:dual-uniform-increment-moment} and Portmanteau give the same finite \(p\)-moment bound for the limit increment. Moreover,
\[
\sup_j\mathbb E\bigl[|D_j|\mathbf1_{\{|D_j|>L\}}\bigr]
\le L^{1-p}\int|z|^p\,\kappa_t(dz).
\]
For every bounded continuous vector test \(v(x)\), truncate the increment continuously, pass to the weak limit, and remove the truncation using this estimate. This proves \(\mathbb E[v(X)\cdot D]=0\). Uniqueness of finite signed measures extends the identity to bounded Borel tests, giving \(\mathbb E[D\mid X]=0\). Portmanteau passes every nonnegative convex polyhedral cost bound to the limit, and increasing approximation gives \(\mathcal L(D)\le_{\rm cx}\kappa_t\).

The finite approximating sources may have rational positive weights and rational locations, proving that restriction. The spatial covariance \eqref{eq:n:9.4} transports the coupling conclusion from one positive time to every positive time. This completes the equivalence.
\end{proof}

\subsection{The point-source sandwich does not determine displacement costs}

The next obstruction uses the precise comparison kernel of this paper. Its target \(\gamma\) is an auxiliary probability; the proposition concerns what follows from the convex-order sandwich alone.

\begin{proposition}\label{prop:point-kernel-sandwich-obstruction}
Let \(d=2\), \(Z\sim\kappa_{2\pi}\), and set
\[
C=\mathbb E|Z_1|=\frac8{3\pi},\qquad
 a=2^{-42},\qquad b=\mathbb E|a+Z_1|.
\]
Define
\[
\alpha=\tfrac12(\delta_{-ae_1}+\delta_{ae_1}),
\qquad
\gamma=\tfrac12(\delta_{-be_1}+\delta_{be_1}).
\]
Then
\begin{equation}\label{eq:point-kernel-sandwich-obstruction}
\alpha\le_{\rm cx}\gamma\le_{\rm cx}\alpha*\kappa_{2\pi},
\end{equation}
but every martingale coupling of \(\alpha\) and \(\gamma\) satisfies
\begin{equation}\label{eq:point-kernel-cost-obstruction}
\mathbb E|Y_1-X_1|=b-\frac{a^2}{b}>C.
\end{equation}
Thus its increment law cannot be dominated in convex order by \(\kappa_{2\pi}\).
\end{proposition}
\begin{proof}
Let \(A\) take the values \(\pm a\) equally, independently of \(Z\), and set \(W=A+Z_1\). Its law is symmetric and \(\mathbb E|W|=b\). The function \(s\mapsto\mathbb E|W-s|\) is convex and even, so it is at least \(b\); Jensen's inequality also bounds it below by \(|s|\). Therefore
\[
\mathbb E|W-s|\ge\max\{b,|s|\}
=\tfrac12|b-s|+\tfrac12|-b-s|.
\]
The representation of scalar convex functions by affine functions and hinges gives
\(\tfrac12(\delta_{-b}+\delta_b)\le_{\rm cx}\mathcal L(W)\).
Reflection of the second coordinate of \(Z\), conditional on \(A+Z_1\), gives
\[
\mathbb E[Ae_1+Z\mid A+Z_1]=(A+Z_1)e_1.
\]
Conditional Jensen lifts the scalar comparison to the second inequality in \eqref{eq:point-kernel-sandwich-obstruction}. Also \(b\ge a\), by conditioning on \(A\), and \(b\ge C\), because \(r\mapsto\mathbb E|r+Z_1|\) is convex and even. The first of these bounds gives \(\alpha\le_{\rm cx}\gamma\).

By \eqref{eq:e:3.3}, the planar density of \(Z\) is
\[
\rho(r)=\frac1{2\pi}\left(\frac{r^2+2}{r\sqrt{r^2+4}}-1\right).
\]
For \(0<r\le1/2\),
\[
\rho(r)\ge\frac1{2\pi}\left(\frac4{5r}-1\right)
\ge\frac3{20\pi r}.
\]
Let \(q\) be the density of \(Z_1\). For \(0\le z\le a\), integrate this bound over transverse coordinates \(a\le|v|\le1/4\). In that range \(\sqrt{z^2+v^2}\le2|v|\) and \(\sqrt{z^2+v^2}<1/2\), so
\[
q(z)\ge\frac3{20\pi}\log\frac1{4a}.
\]
Symmetry gives
\[
b-C=2\int_0^a(a-z)q(z)\,dz
\ge\frac3{20\pi}\log\frac1{4a}\,a^2.
\]
Since \(a=2^{-42}\) and \(b\ge C\),
\[
\frac{b(b-C)}{a^2}
\ge\frac{16\log2}{\pi^2}>1,
\]
where \(\log2>2/3\) and \(\pi^2<10\) suffice for the strict inequality. Finally, the conditional means uniquely determine the transition probabilities for a martingale from \(\pm a\) to \(\pm b\). Its absolute increment has expectation \((b^2-a^2)/b\), proving \eqref{eq:point-kernel-cost-obstruction}. The convex test \(z\mapsto|z_1|\) excludes the claimed displacement domination.
\end{proof}

\subsection{Source insertion can have a negative derivative}

We use the finite-source notation \(Q_t[\rho]\) from \eqref{eq:n:15.2}. To distinguish vector laws from the radial laws \(Q_{r,m}\) in \eqref{fifth:radial-cdf}, write
\[
\widehat Q_{r,m}=\mathcal L(S_{r,m}\Theta),
\]
where \(S_{r,m}\) is the signed sampler \eqref{fifth:radial-signed} and \(\Theta\) is an independent uniform direction. The formula is valid for every \(m>0\).

\begin{proposition}\label{prop:source-insertion-obstruction}
Let \(\omega\) be uniform probability on the unit sphere in \(\mathbb R^d\), \(d\ge2\). The finite-source excess has the weak right derivative
\begin{equation}\label{eq:source-insertion-derivative}
\boxed{\quad
\left.\frac d{d\varepsilon}Q_{s_d}[\omega+\varepsilon\delta_0]
\right|_{\varepsilon=0+}
=\delta_0+\widehat Q_{1,1}-\omega.
\quad}
\end{equation}
This signed measure assigns the unit sphere mass \(-1\). In particular, the finite-source excess is not monotone in the usual order of positive measures, and differentiation with respect to an inserted source does not in general give a positive conditional kernel.
\end{proposition}
\begin{proof}
The shell telescoping proof of \eqref{fifth:radial-disintegration}, with the cumulative mass variable allowed to range over the full finite source mass, gives
\[
Q_{s_d}[\omega+\varepsilon\delta_0]
=\int_0^\varepsilon\widehat Q_{0,m}\,dm
+\int_\varepsilon^{1+\varepsilon}\widehat Q_{1,m}\,dm.
\]
Equivalently, this follows from \eqref{fifth:radial-A} and the finite-source mass scaling \eqref{eq:n:15.4}. The sampler shows that
\[
\widehat Q_{0,m}\Rightarrow\delta_0,
\qquad\widehat Q_{1,m}\Rightarrow\omega
\qquad(m\downarrow0),
\]
and that \(m\mapsto\widehat Q_{1,m}\) is weakly continuous at \(m=1\). Differentiation against bounded continuous tests proves \eqref{eq:source-insertion-derivative}.

At \(r=m=1\), the event \(V_1\le1\) has probability \(1/d\) and gives \(S_{1,1}=0\). On \(V_1>1\), the strictly increasing function \(h_1(V_1)\) has a continuous law. Thus \(\widehat Q_{1,1}\) gives the unit sphere zero mass, proving the stated negative mass. A nonnegative continuous test supported in a sufficiently thin annulus around that sphere has negative integral against the derivative. Its excess expectation therefore decreases under sufficiently small positive insertions, proving the failure of measure monotonicity.
\end{proof}

\section{The sharp unrestricted martingale comparison}\label{sec:question}

The radial theorem controls every convex displacement cost through one coupling, with no source moment assumption. It also resolves the sharp first transport constant within that class. For arbitrary sources, the optimal universal constant
\[
C_d^{\mathrm{opt}}
:=\sup_{\mu\in\mathcal P(\mathbb R^d),\ t>0}
t^{-1/d}W_1(\nu_t[\mu],\mu)
\]
is finite by Theorem~\ref{thm:transport}. Scaling permits the equivalent supremum over \(t=1\), and the established bounds remain
\[
\frac{2d}{d+1}s_d^{-1/d}
\le C_d^{\mathrm{opt}}\le C_d^{\mathrm{ball}},
\]
with the smaller upper bound \(C_d^{\mathrm{test}}\) also available for \(d\ge3\). The point-source lower bound is the large-time transport constant for every radial source, by Corollary~\ref{fifth:radial-asymptotic}.

\begin{question}\label{question:sharp-transport}
For every \(d\ge2\), every probability source \(\mu\) on \(\mathbb R^d\), and every \(t>0\), does there exist a coupling \(X\sim\mu\), \(Y\sim\nu_t[\mu]\) such that
\[
Y-X\in L^1,\qquad
\mathbb E[Y-X\mid X]=0,\qquad
\mathcal L(Y-X)\le_{\rm cx}\kappa_t?
\]
Equivalently, does the scalar inequality \eqref{eq:martingale-dual-criterion} hold for every finite source, every normalized convex polyhedral cost, and all dual parameters?
\end{question}

For \(d\ge3\), Corollary~\ref{tenth:nt:newtonian-alltime} realizes all times through one
purely discontinuous displacement martingale, with maximal control on
every interval and the quadratic energy of the jumps in
Corollary~\ref{tenth:nt:exact-jump-energy}.
For $d\ge3$ and a fixed endpoint, Theorem~\ref{ninth:nt:universal}
gives a smaller dilation of the point-source law for every source.
The radial theorem gives factor one in every dimension. An affirmative answer would give one coupling with the optimal point-source bound for every convex displacement cost. In particular, it would determine \(C_d^{\mathrm{opt}}=(2d/(d+1))s_d^{-1/d}\) and extend all bounds \eqref{fifth:radial-wp} to arbitrary sources. With a finite source first moment, the requested coupling is an ordinary martingale coupling; without that moment the condition concerns its integrable increment.

The radial proof labels source mass by a radius quantile and obtains a positive output disintegration whose signed conditional laws are centred lower truncations. Theorem~\ref{thm:martingale-dual-reduction} identifies the exact all-source problem as \eqref{eq:martingale-dual-criterion}. Proposition~\ref{prop:point-kernel-sandwich-obstruction} shows that the established convex-order sandwich, even with its precise point-source kernel, is insufficient to imply that inequality. Proposition~\ref{prop:source-insertion-obstruction} shows that direct source differentiation need not produce a positive kernel. The required estimate must use additional structure of the Newtonian remainder. Once it is established for finite sources and polyhedral costs, the dual criterion gives both simultaneous control of all convex costs and passage to every probability source without moment assumptions.


\begin{thebibliography}{9}
\bibitem{CabreRosOtonSerra}
X.~Cabr\'e, X.~Ros-Oton and J.~Serra,
\emph{Sharp isoperimetric inequalities via the ABP method},
J. Eur. Math. Soc. \textbf{18} (2016), 2971--2998.
\href{https://doi.org/10.4171/JEMS/659}{doi:10.4171/JEMS/659}.

\bibitem{Kellerer1972}
H.~G. Kellerer, \emph{Markov-Komposition und eine Anwendung auf
Martingale}, Math. Ann. \textbf{198} (1972), 99--122.
\href{https://doi.org/10.1007/BF01432281}{doi:10.1007/BF01432281}.

\bibitem{Strassen1965}
V.~Strassen, \emph{The existence of probability measures with given marginals},
Ann. Math. Statist. \textbf{36} (1965), 423--439.
\href{https://doi.org/10.1214/aoms/1177700153}{doi:10.1214/aoms/1177700153}.

\bibitem{Wucknitz}
O.~Wucknitz, \emph{From planes to spheres: about gravitational lens magnifications},
Mon. Not. R. Astron. Soc. \textbf{386} (2008), 230--244.
\href{https://doi.org/10.1111/j.1365-2966.2008.13017.x}{doi:10.1111/j.1365-2966.2008.13017.x}.

\bibitem{ninthBHP26}
M. Beiglb\"ock, M. Hasenbichler, and G. Pammer,
\emph{Bass martingales need not stretch}, 2026.
\href{https://arxiv.org/abs/2611.06758}{arXiv:2611.06758}.
\bibitem{ninthLieb83}
E. H. Lieb, \emph{Sharp constants in the Hardy--Littlewood--Sobolev and
related inequalities}, Ann. of Math. (2) \textbf{118} (1983), 349--374.
\href{https://doi.org/10.2307/2007032}{doi:10.2307/2007032}.

\bibitem{eleventhHirschRoynette2013}
F.~Hirsch and B.~Roynette, \emph{On $\mathbb R^d$-valued peacocks},
ESAIM Probab. Stat. \textbf{17} (2013), 444--454.
\href{https://doi.org/10.1051/ps/2012009}{doi:10.1051/ps/2012009}.


\bibitem{twelfthJourdainShao2023}
B.~Jourdain and K.~Shao,
\emph{Maximal Martingale Wasserstein Inequality},
arXiv:2310.08492, 2023.
\href{https://arxiv.org/abs/2310.08492}{arXiv:2310.08492}.


\end{thebibliography}
\end{document}